\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage[a4paper,textwidth=158mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{ink}{RGB}{10,72,86}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,
 pdftitle={Joint Frobenius distributions for elliptic curves over Q and the strong Tate conjecture},
 pdfauthor={Wenxuan Chen},pdfsubject={Number theory and arithmetic geometry},
 pdfkeywords={Joint Sato-Tate distribution, symmetric powers, Rankin-Selberg L-functions, generalized Riemann hypothesis, strong Tate conjecture}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\ve}{\varepsilon}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Pin}{Pin}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\CH}{CH}

\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\gr}{gr}

\newcommand{\oaurl}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/build/main.tex}
\newcommand{\oapdf}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}
\newcommand{\oalines}[4]{\href{\oapdf\#page=#3}{%
  \ifnum#3=#4\relax p.~#3\else pp.~#3--#4\fi, lines #1--#2}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip10pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip9pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Joint Frobenius distributions and the strong Tate conjecture]{%
Joint Frobenius distributions for elliptic curves\\
over $\Q$ and the strong Tate conjecture}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{20 December 2026}
\begin{document}
\begin{abstract}
\normalsize
We estimate products of symmetric power traces of elliptic curves
over $\Q$ at the same prime in a prescribed Frobenius class.
Using the arithmetic intersection theory of OpenAI, we construct
simultaneous phase projections. After removing invariants, we obtain
a prime sum of size $O(\sqrt{x}\log(2x))$ for each fixed character
and a nonnegative order from the right at every point of the
critical line. For two geometrically nonisogenous curves without
complex multiplication we deduce the generalized Riemann hypothesis
for all mixed symmetric power Rankin--Selberg $L$-functions and
their Dirichlet twists. For a fixed pair the joint Sato--Tate
count has error $O(x^{3/4}\sqrt{\log x})$ uniformly over all angle
rectangles. We prove the strong Tate conjecture in every codimension
for abelian varieties over any number field geometrically isogenous
to products of elliptic curves defined over $\Q$. The result extends
to products of generalized Kummer varieties associated to such
abelian surfaces.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

Let $E_1,E_2,E_3$ be elliptic curves over $\Q$ without complex
multiplication, pairwise nonisogenous over $\Qbar$. At a prime of good
reduction put $a_{i,p}=p+1-\#E_i(\F_p)$. Summing over primes of good reduction, consider
\begin{equation}\label{eq:222}
  \sum_{p\le x}\,\prod_{i=1}^3\left(\frac{a_{i,p}^2}{p}-1\right).
\end{equation}
Each factor is the trace of a normalized symmetric square. The three
factors are evaluated at the \emph{same} prime. Our bound for
\eqref{eq:222} is $O(\sqrt{x}\log(2x))$. It holds also on restricting
the primes to any fixed Frobenius class of a finite Galois extension
of $\Q$.

There are two reasons for starting with this particular sum.
First, Harris \cite[p.~2]{Harris} asked about independence of the
Frobenius angles for an arbitrary number of elliptic curves and
singled out the difficulty that starts with three. The distribution
of every pair leaves \eqref{eq:222} undetermined. Indeed, with
$z_i=a_{i,p}/\sqrt p$ and $P(z)=z^2-1$, multiply the product of
three semicircle measures on $[-2,2]$ by
$1+\eta P(z_1)P(z_2)P(z_3)$, where $0<|\eta|<1/27$.
This is a probability density relative to the product measure.
Each pair has the original law, while the integral of the triple
product is now $\eta$, by orthogonality. This test appears in
Goel \cite[Question~5.1]{GoelPairs}.

Second, the same product occurs as the trace of a $27$-dimensional
summand in the middle cohomology of $E_1^2\times E_2^2\times E_3^2$.
Over $\Q$ the pole of order $45$ for this product of curves already
follows from \cite[Theorem~1.4(iii)]{LZ}, by taking the fourth
curve there equal to the third. Our estimate for \eqref{eq:222}
controls the associated $L$-function throughout a half-plane, even
with a finite twist. To see the effect of a fourth independent
curve, take $X=\prod_{i=1}^4 E_i^2$. In $H^8(X)(4)$ all but one
summand can be treated by the same lemmas of Li and Zhang, allowing
repeated curves. The remaining term is the tensor product of four
symmetric squares. It has dimension $81$. We give the decomposition
and the resulting pole of order $195$ in Section~\ref{sec:examples}.

\subsection{Main results}
Throughout, finite lists and fields are fixed. A number field is
viewed inside $\Qbar$. At a good prime write
$\cos\theta_{i,p}=a_{i,p}/(2\sqrt p)$ with $0\le\theta_{i,p}\le\pi$.
We use $U_m(\cos\theta)=\sin((m+1)\theta)/\sin\theta$,
with its continuous values at the endpoints.

\begin{theorem}\label{thm:joint}
Let $E_1,\dots,E_r$ be pairwise geometrically nonisogenous
elliptic curves over $\Q$ without complex multiplication.
Let $F/\Q$ be a finite Galois extension, $\Sigma=\Gal(F/\Q)$ and
$C$ a conjugacy class in $\Sigma$. For any nonnegative integers
$m_1,\ldots,m_r$, at least one positive, we have
\begin{equation}\label{eq:cheb}
 \sum_{\substack{p\le x,\ p\notin S\\ \Frob_p\in C}}
      \prod_{i=1}^r U_{m_i}(\cos\theta_{i,p})
        \ll_{E_1,\ldots,E_r,F,\boldsymbol m,S} \sqrt{x}\log(2x).
\end{equation}
Here $S$ is a fixed finite set containing every bad prime and
every prime ramified in $F$, and $\Frob_p$ is arithmetic Frobenius.
In particular, on these primes the joint limiting law of the angles is
$\prod_{i=1}^r(2/\pi)\sin^2\theta_i\,d\theta_i$.
\end{theorem}

We also allow complex multiplication (CM). In that case the
coordinates recording splitting in the CM fields must agree with
the finite coordinate. Theorem~\ref{thm:compact} describes this law,
and Theorem~\ref{thm:analytic} gives the estimate for each fixed
unitary representation of the joint group, with its invariant
part removed. These estimates concern \emph{fixed} characters.
Theorem~\ref{thm:boxes} below treats variable angle intervals.

For an abelian variety $A$ over a number field $D$, let $H^d(A)$
denote $H^d_{\mathrm{\acute et}}(A_{\overline D},\Q_\ell)$ and
let $\Gamma_D=\Gal(\overline D/D)$. We write $\CH^r_{\rm hom}(A/D)$
for codimension $r$ cycles defined over $D$, modulo homological
equivalence. Ranks are taken over $\Q$. With the usual geometric
Frobenius convention on cohomology, let
\[
 L^S(H^d(A),s)=\prod_{v\notin S}
 \det\bigl(1-(\mathrm N v)^{-s}\Frob^{\rm geom}_v\mid H^d(A)\bigr)^{-1}.
\]
Here $S$ is a sufficiently large finite set of finite places of $D$.
We include all bad places and all places above $\ell$.
A superscript $S$ on a zeta function omits the same factors.

\begin{theorem}\label{thm:tate}
Suppose that $A/D$ admits a geometric isogeny
\begin{equation}\label{eq:isog}
 A_{\Qbar}\ \sim\ \prod_{i=1}^s (E_i)_{\Qbar}^{\,n_i},
                 \qquad E_i/\Q .
\end{equation}
The $E_i$ may have CM. Set $e_{2r+1}=0$ and
\[
 e_{2r}=\dim_{\Q_\ell}H^{2r}(A)(r)^{\Gamma_D}
            =\rank\CH^r_{\rm hom}(A/D).
\]
For every $0\le d\le 2\dim A$, the quotient
\begin{equation}\label{eq:quotient}
            \frac{L^S(H^d(A),s+d/2)}{\zeta_D^S(s)^{e_d}}
\end{equation}
extends to a holomorphic, nowhere vanishing function on $\Re s>1/2$.
In particular, in every codimension the strong Tate formula holds:
\begin{equation}\label{eq:pole}
 -\ord_{s=1} L^S(H^{2r}(A)(r),s)
                       =\rank\CH^r_{\rm hom}(A/D).
\end{equation}
\end{theorem}

The isogeny need not descend to $D$. Both the base field and the
multiplicities are unrestricted. The field-of-definition condition on
the representatives $E_i$ is essential to the construction given here.
For instance, \eqref{eq:isog} excludes a geometrically simple abelian
surface. The point in \eqref{eq:pole} is $r+1$ before twisting.
The quotient theorem requires no continuation across $\Re s=1/2$.
In Theorem~\ref{thm:subquotient} we pass to subquotients of tensors
of elliptic cohomology after finite extension. For the pole formula
it suffices that algebraic correspondences over such an extension
surject onto the required cohomology. In
Section~\ref{sec:examples} this gives, for a product of two
generalized Kummer fourfolds, a pole whose order changes from
$120$ over $\Q$ to $7589$ over a field of definition of the
three-torsion.

\subsection{Mixed symmetric powers and joint angle counts}

There is a second application of the prime estimates. Write
$\Lambda_{m,n}(s,\chi)$ for the completed $L$-function of
$\Sym^m E_1\otimes\Sym^n E_2$ twisted by a primitive Dirichlet
character $\chi$, including the character of conductor one. The
argument $s$ is in unitary normalization. At a good prime away
from the conductor, the $(m+1)(n+1)$ reciprocal roots are
\[
   \chi(p)\exp\big(i((m-2a)\theta_{1,p}+(n-2b)\theta_{2,p})\big),
   \qquad 0\le a\le m,\quad 0\le b\le n .
\]

\begin{theorem}[Mixed symmetric power GRH]\label{thm:pair}
Let $E_1,E_2/\Q$ be geometrically nonisogenous elliptic curves
without complex multiplication. For every $m,n\ge0$ and every
$\chi$ as above, except for $(m,n,\chi)=(0,0,\one)$,
$\Lambda_{m,n}(s,\chi)$ is entire and all its zeros lie on
$\Re s=1/2$. In the arithmetic normalization the line is
$\Re s=(m+n+1)/2$.
\end{theorem}

For $m,n>0$ these are Rankin--Selberg convolutions of the two
symmetric power lifts. The continuation and functional equation
are inputs from automorphic theory. The location of the zeros
follows from the joint estimate. Section~\ref{sec:completion}
also treats products with three and four independent non-CM
factors in specified degrees, arbitrarily many CM factors and
certain finite Galois twists. In particular, the $27$-dimensional
factor in \eqref{eq:222} satisfies the same critical line conclusion.
Corollary~\ref{cor:allpowers} gives this assertion for the completed
quotients in every degree of $E_1^2\times E_2^2\times E_3^2$ over
any totally real or CM field. For the $81$-dimensional factor
above we prove the assertion on the right half-plane and obtain
orders from the right on its boundary.

Put $N=N_1N_2$, where $N_i$ is the conductor of $E_i$, and set
$\mu(I)=(2/\pi)\int_I\sin^2\theta\,d\theta$.

\begin{theorem}[Two angle intervals]\label{thm:boxes}
Under the hypotheses of Theorem~\ref{thm:pair}, for $x\ge3$ and
arbitrary intervals $I,J\subseteq[0,\pi]$,
\begin{align*}
 \#\{p\le x:\ p\nmid N,\ \theta_{1,p}\in I,\ \theta_{2,p}\in J\}
   &=\mu(I)\mu(J)\pi(x)\\
   &\quad+O\big(x^{3/4}\sqrt{\log(2Nx)}\big).
\end{align*}
The implied constant is absolute.
\end{theorem}

Bucur and Kedlaya \cite[Theorem~4.1]{BK} obtained the exponent
$5/6$ for elliptic curves under the analytic conjectures for all
mixed powers, including degree zero. Thorner
\cite[Theorem~1.4]{Thorner} gives the conditional bound
$O(x^{5/6}\log^{1/3}(4Nx))$ on specializing his result for newforms
to these curves. See also the zero-free regions of
\cite{ThornerZeros}. We first use Theorem~\ref{thm:pair}
to control the dependence of the prime estimates on both degrees.
A difference of angular approximations at consecutive scales is
supported near the interval endpoints. This allows us to refine
one angle while using a coarser scale in the other. In
Theorem~\ref{thm:short} we treat short intervals of primes, certain
Frobenius classes and additional CM angles. Corollary~\ref{cor:signs}
gives a least prime bound for prescribed signs of two symmetric
power traces in a reduced residue class.

\subsection{Previous work and the method}

For two independent forms we use Thorner's effective joint theorem
\cite[Theorem~1.2]{Thorner}. We need only a separation consequence
in Lemma~\ref{lem:generate}. Wong \cite[Theorem~1.1]{Wong} treats
a pair of Hilbert modular forms together with an Artin symbol under
hypotheses on the totally real extension. Recent results of Goel
\cite{GoelPairs,GoelJoint} concern pairs and more general
two-dimensional constituents in number field towers.
In particular, \cite[Theorem~H and Open Question~14.3]{GoelJoint}
distinguishes the number of independent constituents from their
multiplicities. We allow arbitrarily many independent elliptic
constituents coming from $\Q$. Our argument yields estimates for
their tensor products without constructing automorphic transfers
for these products.

For cycles, we follow the formulation of Tate
\cite[Conjecture~2]{Tate} used by Li and Zhang
\cite[Conjecture~1.2]{LZ}. Their Theorem~1.3 supplies the algebraic
input after finite extension. Their Theorem~1.4 treats, in particular,
arbitrary powers of two elliptic curves and certain products involving
three or four curves over a totally real or CM field. In those results
the elliptic curves can be defined over the base field itself.
See also the pole formulas of Goel \cite[Theorem~C]{GoelTate}
for pairs of abelian surfaces and of Pineda Montoya
\cite[Corollary~8.1]{Pineda} for mixed products. These results
include geometric factors outside \eqref{eq:isog}.

Our starting point is the arithmetic intersection construction of
OpenAI \cite{OA} for a single elliptic curve, in the version dated
19 December 2026. We rely on the results and constructions in that
work, including its arithmetic systems, marked restrictions, phase
measurements, and the scalar rectangle estimate. Section~\ref{sec:framework}
specifies these inputs. In \cite{Chen} the two signs of a test
function on a finite Galois group served to isolate a Frobenius
correlation. Here the test has an additional variable on a compact
group for each elliptic curve. For this purpose we need the
restrictions for different curves to have a common scalar parameter.
Taking a tensor product of the finished one-curve systems would
introduce a separate parameter for each curve.

Sections~\ref{sec:restrictions}--\ref{sec:projectors} construct
simultaneous restrictions and commuting projections. At this point
even a joint law with all the correct marginals could give the wrong
value in \eqref{eq:222}. Section~\ref{sec:distribution} uses a common
limit along all pairwise gaps of a sequence of distant intervals.
The subgroup generated by one support fibre propagates an excess
of local vanishing to the entire group. This identifies the joint
law and proves interpolation.

In Section~\ref{sec:estimates} we apply the degree inequality at the
interpolation threshold. On each short interval we choose two
opposite displacements of a test and average the resulting
inequalities. A frequency gap around zero then turns a one-sided
trigonometric estimate into a bound on sharp sums over prime powers.
This part uses no continuation of the mixed Euler products.
Sections~\ref{sec:arithmetic} and~\ref{sec:cycles} match the local
factors and identify the pole over the actual field of definition.

\medskip
\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Arithmetic inputs and conventions}\label{sec:framework}

We recall the part of \cite{OA} used below. All references to its
numbered results follow the typeset paper in the fixed version
listed in the bibliography. Source line numbers refer to the
accompanying \texttt{build/main.tex}. Each range is paired with the
pages of the same PDF. We use the arithmetic theory
of Chapters~4--8 there as input. The construction with several
curve types and the passage from separate to simultaneous
measurements require additional arguments. We give them in
Sections~\ref{sec:restrictions}--\ref{sec:projectors}. Our use of
Chapter~9 is detailed in those sections and
Section~\ref{sec:distribution}. From the last two chapters we need
only the scalar estimate \cite[(11.8)]{OA}, which uses the ordinary
Riemann hypothesis as established in the work cited there.

\subsection{Ranks and arithmetic degrees}
A rank category here is an abelian linear category with an additive
nonnegative real length, zero only on the zero object. The rank of
an arrow is the length of its image. We use sums and intersections of
subobjects and the distance
\[
  d_{\rm rk}(U,V)=|U|+|V|-2|U\cap V|.
\]
A rank ultraproduct retains objects of bounded length and kills
objects of limiting length zero. For example, a relation in a direct
sum becomes the graph of an arrow if the kernel and cokernel of its
projection to the source have lengths tending to zero.

In the arithmetic categories of \cite[Chapters~5 and~6]{OA} a
\emph{cut} is a subobject on the generic fibre. A rational cut has
a saturated representative and a degree. Degrees are additive for
saturated exact sequences, supermodular on cuts and upper
semicontinuous in rank distance. A neutral bundle is semistable of
slope zero. Every cut of it has nonpositive degree. For a cut $Y$
in the dual of a bundle $S$, with primal annihilator $D$, we use the
cost $f(Y)=d(S)-d(D)$, allowing $+\infty$ for an irrational cut.
This cost is submodular and lower semicontinuous.
The dual convention reverses the arrows and exchanges prefixes
and suffixes of local intervals.

Two further rules will be used. First, for a generically surjective
integral map $A\to B$, the loss
\[
             d(B)-d(A)+d(\ker(A\to B))
\]
bounds the sum over any finite set of primes of the lengths of the
local cokernels on prescribed intervals. At $p$ the length is the
integral of evaluated lengths on a probability space
$(\Omega_p,\mathbb P_p)$. A specialized cut of rank $a$ has
evaluated length $aD$ on an interval of duration $D$. In
particular, transporting an inclusion by specialization does not
by itself identify the specialization of a kernel with a local
kernel. Second, the trimmed extensions of \cite[\S5.9]{OA}
transport the arithmetic operations and the local evaluations.
For passage to a limit of rational cuts one uses the uniform degree
bound and degree relaxation of \cite[Theorem~5.62]{OA}. We use
the local evaluation theorem \cite[Theorem~6.66]{OA} throughout.

\subsection{One frequency and one thickness}

For a fixed bandwidth $L\le0.54$ a box is a pair $B=(I,H)$ consisting
of an open interval of log frequencies and a thickness $H>0$.
Write
\[
 \ell=|I|\le L,\quad N=\inf_{t\in I}e^t,\quad
 m_B=H\ell,\quad M_B=H\int_I e^t\,dt.
\]
Thickness is measured from zero by a coordinate $u$, called age.
A restriction family of multiplier $\rho$ has a neutral source
$T(w)$ of rank $\rho w$ at each scalar width $w\ge0$ and an
evaluation target $S_B(w)$ of rank $\rho m_B$, defined for all real
$w$. We follow \cite[Definition~6.25]{OA} in calling the source the
tape and the target a slot. Evaluation for disjoint intervals has
generic rank $\rho\min(w,\sum_B m_B)$. For a fixed box one has
\begin{align}
 d(S_B(w)) &\le \rho M_B\big(w+C H\log(2/\ell)\big),
                                     \label{eq:slot-up}\\
 d(S_B(w))+ d\big(\ker(T(w)\to S_B(w))\big)&\longrightarrow0
                    \quad (w\to+\infty). \label{eq:fullness}
\end{align}
The second assertion is called fullness. At $w=m_B$ evaluation is
generically an isomorphism. Therefore all dual cuts of this slot
have nonnegative cost, by the degree inequality for the quotient
of a neutral source.

A radix at $p$ increases the width by $s\ge0$ and gives an isogeny
of slots, locally invertible away from $p$. Its upper depth at $p$
is $(s+H\log p)Ne^\ell$. In particular this number times the rank
bounds the change of degree on a transported saturated subquotient.
For two boxes whose intervals differ by $j\log p$, a crossing maps
the thicker slot to the thinner one on local intervals of duration
at most
\begin{equation}\label{eq:duration}
 (\log p)\min(N_1,N_2)|H_1-H_2|.
\end{equation}
It commutes with evaluation. We use the full restriction rules,
including the compatibility of paths, local surjectivity, the
affine variation of degrees and restrictions to smaller boxes
\cite[Lemma~6.55]{OA}. We also use the exact evaluation functors of
\cite[Theorem~6.58]{OA}, including evaluation on a local interval.

\subsection{Elliptic variables}

Besides $w$ there is a matrix width on any finite set of elliptic
variables, called axes. Changing the matrix width changes the
multiplier. In the model on a power of an elliptic curve a primitive
column $v$ specifies a map $y\mapsto v^ty$ to that curve. A wall
map represents multiplication by a section vanishing on one
labelled fibre. It adds $s[v]=s vv^t$ to the matrix width. A point
packet in a dual slot records the conditions of vanishing to a given
depth at a torsion point along such a column. The distinction between
wall labels and torsion point labels matters in the direct sum
rule \cite[(6.6)]{OA}.

We keep one block of axes for each curve. A column, its labels
and its wall always belong to the same block. Restrictions in
different blocks share $T(w)$, the slot indices and the arithmetic
system. Within a block the full set of columns, including sums and
differences of signed coordinate axes for the point packets, is
available. Across blocks we use rectangular intersections and
commuting maps. No homomorphism between two different elliptic
curves is required. All uniformity in the number of axes below is
for a fixed finite list of curve types.

\section{A common restriction family for several curves}\label{sec:restrictions}

We use the arithmetic systems of \cite[Chs.~4--6]{OA}. In this
section all numbered formulas prefixed by OA and all references
to its lemmas and propositions use the printed numbering of that
paper. We need a variant of \cite[Theorem~6.50]{OA} in which different
sets of axes may carry different elliptic curves. The scalar width
must occur just once. For instance, at width $w$ and matrix widths
$A_1,A_2>0$, we need rank $w\det A_1\det A_2$. Taking the tensor
product of the two tapes at width $w$ would give an extra factor $w$.

Fix a finite list $E_1,\ldots,E_s$ over $\Q$, allowing repetitions.
Give each axis $\alpha$ a type $i(\alpha)\in\{1,\ldots,s\}$. On
finitely many axes, write
\[
 A=\bigoplus_{i=1}^s A_i,\qquad
 \rho(A)=\prod_{i=1}^s\Delta(A_i),\qquad
 \Delta(B)=
 \begin{cases}
   \det B & B\text{ positive definite},\\
   0 & \text{otherwise}.
 \end{cases}
\]
The blocks are rational symmetric matrices, with the empty determinant
equal to one. On countably many axes we extend by the identity outside
a finite set. Write $[v]=vv^t$. A wall column is a primitive integral
column supported in a single block. A point column is a signed
coordinate column or the sum of two such columns on distinct axes
of the same type. In the proposition, point packets have labels in
$E_{i(\alpha)}[2^\infty]$ as in \cite[\S6.3]{OA}. The proof also
uses auxiliary jet tests at arbitrary algebraic points.

\begin{proposition}\label{prop:blocks}
There is a trimmed dense arithmetic system with the neutral data of
\cite[Theorem~6.50]{OA} and countably many axes of each type, with the
following properties.
\begin{enumerate}
\item At $A$ there is a restriction family in the sense of
\cite[\S6.1]{OA}, of multiplier $\rho(A)$. The tape at $w\geq 0$
has rank $w\rho(A)$ and the slot on a box $(I,h)$ has rank
$h|I|\rho(A)$. All types use the same band, age, good primes, places,
sector decompositions and scalar radix maps.
\item Fixing positive definite widths on the other blocks gives the
full unmarked system of \cite[\S\S6.2--6.3]{OA} for each $E_i$, with
multiplier scaled by the product of the other determinants. This
includes the triangle condition and the diagonal estimate
\textup{(OA 6.8)} against the ordinary horizontal system for $E_i$.
Walls in different blocks commute. Their duals preserve the point
packets of the other blocks.
\item At diagonal widths, point packets on distinct coordinate axes,
including axes of different types, have intersections of the
product rank fraction, specializing exactly at good primes. The
grid bound \textup{(OA 6.7)} holds on such mixed grids. The constants
in the slot and grid bounds are independent of the number of axes.
They may depend on the fixed list of curves.
\end{enumerate}
\end{proposition}

\begin{proof}
We give the changes to the construction of
\cite[\S\S6.12--6.40]{OA}. We use its results on the two ambient
rank lattices and the lift of flags. The parts of the argument
depending on a curve are the realization of the finite diagrams by
jets and the choice of comparison points in the common restriction.
We verify both before applying the assembly argument. We work in
the dual convention of that construction, in which imposing
vanishing conditions enlarges a cut. Here a cut is a generic
subobject. A packet of depth $d$ represents the first $d$ units of
jet order in one direction.

\subsection*{The finite diagram and its coefficient space}

Fix the numbers $g_i$ of axes, $g=\sum_i g_i\geq 1$, and the
initial positive integer widths $R,W$ of \cite[\S6.14]{OA}. The
indices consist of wall entries $t_{v,j}\in\Q_{\geq 0}$ with integer
labels $j$ and prime entries $s_p\geq 0$, both of finite support.
The remaining widths are
\[
 A=R I_g-\sum_{v,j} t_{v,j}[v],\qquad w=W-\sum_p s_p .
\]
A frame can be empty, consist of a single point column, or consist
of signed coordinate columns on distinct axes orthogonal for
$A^{-1}$. The last condition is imposed when $A>0$ and means
pairwise orthogonality of the chosen columns. In particular a
diagonal block can be tested while the other blocks have arbitrary
positive definite widths. Point addition and the three walls of
\textup{(OA 6.53)} are used only within a block.

For each curve choose a short integral equation and its rigidified
origin line $\Theta_i$ with the metric of \cite[\S6.6]{OA}. Take
the common good primes, excluding $2,3$ and primes of bad model
for any curve. Over the coefficient field $K_0$ of the construction
start with
\[
 X=\prod_i E_i^{g_i},\qquad
 \mathcal L_B=\boxtimes_i\Theta_{i,B_i},\qquad
 H^0(X,\mathcal L_{nRI_g})
   =\bigotimes_{\alpha=1}^g
       H^0(E_{i(\alpha)},nR\Theta_{i(\alpha)}).
\]
Here $\Theta_{i,B_i}$ denotes the line of integral matrix width
$B_i$ on the indicated power of $E_i$. Take $n$ in the internal
limit, divisible by every fixed denominator. The tensor product in
this display is taken over $K_0$ before applying
\cite[Proposition~6.111]{OA}. Apply that proposition once, with
$M_n=(nR)^g$, to the product basis. As in \cite[\S6.23]{OA},
multiply total units by $R^g/[K_0:\Q]$. A coefficient space of
dimension $m_n$ then has multiplier $\lim_n m_n/n^g$. On a box
there is one log frequency and one scalar age $u$. The unselected
coordinates are auxiliary multiplicities. The prime entries are
the scalar projections of \cite[\S6.23]{OA}. Their kernels form
the prescribed joins by the two-prime isomorphism there.

\subsection*{Residual sections and the walls}

For $A>0$ complete the chosen columns in each block to an
$A_i^{-1}$-orthogonal basis by rational orthogonalization followed
by clearing denominators and taking primitive columns. Let $V_i$
have these columns and denote the combined list by $v_\alpha$ in
block order. Put $a_\alpha=(v_\alpha^t A^{-1}v_\alpha)^{-1}$. Then
\[
 \phi=\prod_i V_i^t:X\longrightarrow X,\qquad
 b=\deg\phi=\prod_i(\det V_i)^2,\qquad
 A=\sum_\alpha a_\alpha[v_\alpha],\quad
 b\prod_\alpha a_\alpha=\rho(A).
\]
In particular the change of coordinates uses homomorphisms within
each power of a single curve. Choose $b$ sections of
$\phi^*\mathcal L_{m_0 I_g}$ which form a basis on the generic
fibre of $\phi$, for a fixed sufficiently large integer $m_0$.
They exist by the argument of \cite[\S6.24]{OA} on each block,
taking exterior products. Pullback and multiplication by these
sections inject $b$ copies of the product space of degrees
$na_\alpha-m_0$ into $H^0(X,\mathcal L_{nA})$. Its normalized
source dimension tends to $\rho(A)$. The dimension and higher
cohomology assertions for positive integral widths follow from
\cite[Lemma~6.62 and \S6.6]{OA} on each block and the
K\"unneth formula.

For an auxiliary prime $L$ and an integer $k=k(L)$ choose a point
$T_{i,k}$ of exact order $k$ on each $E_i$. In the $i$th block the
divisor of a wall $\lambda=(v,j)$ is
\[
 D_\lambda:\quad [L]v^t y_i=jT_{i,k}.
\]
Use the same $T_{i,k}$ for all walls of that block. Pull back a
section of $k\Theta_i$ with divisor $k[jT_{i,k}]$ and raise it to
the power $nt_\lambda/(kL^2)$. This restores the matrix width
$nt_\lambda[v]$ and vanishes to order $nt_\lambda/L^2$ on each
of the $L^2$ geometric components. Distinct walls in a fixed list
have no common component for all large $L$, identifying
$(v,j)$ with $(-v,-j)$. Within a block this follows from
primitivity and the growing order of $T_{i,k}$, and between
blocks the divisors come from different factors.

For fixed $k$, the logarithmic size of the resulting injection,
including the clearing of denominators, is
$O_k(n/L^2)+o_n(n)$ as in \textup{(OA 6.88)} (\oalines{38342}{38352}{668}{669}). Indeed the
pullbacks preserve the rigidified metrics and log sizes of the
block matrices add. The number of blocks and the finite diagram
are fixed here. The coordinate distortions in Lemma~6.62 are
$o_n(n)$ and at finite places only a fixed exceptional set costs
anything for each fixed choice of the sections. For the local
test at a specified good $p$ one can separately normalize the
one-variable wall sections to have nonzero reductions at all
places above $p$, clearing the remaining denominators away from
$p$. The finite rational wall lists, completions, and individual
prime requirements together form a countable set. For the first
$k$ requirements take $L$ sufficiently large that the limiting
size divided by $n$ is at most $1/k$. Increasing the thresholds
gives one choice $k(L)\to\infty$ for the whole list.
The vanishing excess in scalar width is absorbed by the identity
projection of \cite[\S6.23]{OA}. In particular the dual
projections compose in both the generic and local diagrams and
their kernels have height zero.

\subsection*{Identifying the kernels}

We detail the dimension test, since the same cut must describe a
kernel in every residual basis. The grid argument of
\cite[Lemma~6.125]{OA} works for a locus obtained by fixing
coordinates after a unimodular change in each block. Enlarge the
line in these coordinates to one of width $nc I_g$ by multiplying
by a section nonzero at the generic point of the locus. This is
possible for all sufficiently large $n$ since $c$ can be chosen
with positive definite difference in each block. For
$\epsilon>0$ choose more than $2gc/\epsilon$ distinct algebraic
points on each free coordinate. The jets of length
$\lfloor\epsilon n/g\rfloor$ at these points are injective
collectively on sections of degree $nc$, by the degree bound.
Their tensor product detects any nonzero coefficient of first
normal order on the locus. Thus vanishing to order $l$ on the
grid implies order at least $l-\epsilon n$ along the locus.

Use these grids with $\epsilon=L^{-3}$ for component orders
$nd_S/L^2$, with $d_S$ bounded independently of $L$. As in
\cite[\S6.25]{OA}, split a band of length $1/2$ into $L^2$
equal pieces with box thickness $L$. The test at a grid point is
\[
       \left(d_S(1-u/L)-L^2\sum_{\alpha=1}^g y_\alpha\right)_+ ,
\]
where $y_\alpha$ is the normalized jet index. Let $H(w)$ be the
strict positive support of the limiting join of these tests. A
section satisfying the prescribed orders is killed by the tested
rows at every fixed positive level for large $n$. Conversely on
the prefixes $u\leq 2w$ and at a positive continuity level at
most $\eta/2$, the loss in order in units of $n/L^2$ is at most
\[
        \eta/2+2w d_S/L+1/L+o_n(1).
\]
The four terms account for the level, the single scalar age,
the grid, and the rounding of jet indices. For large $L$ and
then large $n$ the loss is below $\eta$. Those prefixes exhaust
the width $w$ by joint evaluation in Proposition~6.111.
Consequently, if $Q_{n,L}$ is the space of sections with orders
at least $n(d_S-\eta)_+/L^2$ along all the listed loci, we have
\[
      \operatorname{codim}H(w)\leq
        w\lim_L\lim_n n^{-g}\dim Q_{n,L}.
\]
Here and below the limit in $L$ includes the coefficient field limit
at each $L$, as specified below.

For all the wall components with their prescribed thicknesses,
$H(w)$ is contained in the residual kernel. Thin each positive
thickness by a small rational amount larger than $\eta$. Dividing
out the thinned walls embeds $Q_{n,L}$ into sections at the
new width $nA'$, so the upper bound is at most $w\rho(A')$.
Letting $A'$ tend to $A$ and using the residual rank proves equality
with the kernel. If a block fails to be positive definite, approaching the
first singularity along the segment from $RI_g$ gives codimension
zero by monotonicity. Using the same grid on each recurring
component shows that a componentwise maximum of indices gives
a join. Including the prime entries now gives rank $\rho(A)w_+$.

For the triangle condition only two independent wall columns in
one block are involved. Their intersection is a disjoint union
of loci of the kind just used, by Smith normal form in that
block. The common point $T_{i,k}$ makes the sum wall contain
each locus. The argument of \cite[\S6.26]{OA} applies with mixed
coefficient $c$ of $st$ in $\det(A-s[v]-t[v'])$ equal to the
coefficient in the active block times all other determinants.
In detail, assign to each intersection component the old
thicknesses through it plus $T$ as in \textup{(OA 6.53)}. The
resulting cut on the quotient lies under every join of the two
wall cuts of depths $s,T-s$ and under the sum wall at depth $T$.
The two-chain area calculation bounds its rank by $wcT^2/2$.
Conversely, after thinning the old walls, vanishing along the
intersection through $T'<T$ forces membership in the sum of
the two vanishing spaces for every pair of rational depths
$a,b'>0$ with $a+b'\le T'$. Locally this follows by expanding
in the two divisor equations. The kernel of addition of the two
line subsheaves has width $n(A'-a[v]-b'[v'])$ and zero $H^1$
by positivity on every block. Thus the same condition holds on
global sections. Splitting the two flags on a finite mesh excludes
rectangles of normalized area coefficient $c'$ for $A'$.
Their union tends to the triangle of area $(T')^2/2$. Taking
$A'\to A$, $T'\to T$ gives the matching lower bound.

\subsection*{Jets on the quotients}

Select a frame in the residual coordinates. On its $\alpha$th
axis take the jet matrix of \cite[Lemma~6.62]{OA} for the
corresponding curve. Tensor these matrices with the identity on
all unused axes and on the $b$ copies. With the same conventions
as \cite[\S6.20]{OA}, a vertical label uses the same point in
every embedding. A horizontal tuple $(P_\alpha)$ on the colour
$\sigma$ uses the vertical tuple $(\sigma^{-1}P_\alpha)$.
All refinements of a fixed finite Galois field act on the
whole tuple.

The proofs of \cite[Lemmas~6.116 and 6.118]{OA} give the
following statements with these matrices.
\begin{enumerate}
\item On a box $B=(I,h)$ the rank fractions of downward closed
sets in the coordinates $(u,(y_\alpha))$ are the uniform
volume fractions in $(0,h)\times\prod_\alpha(0,a_\alpha)$.
They are multiplied by $1/[F:\Q]$ on a fixed colour of a
finite Galois field $F$ containing the labels. Indeed
the lower rectangles are spanned on each age step by the
corresponding subsets of the tensor basis of rows, and
\textup{(OA 6.76)} computes their ranks. Passing to finer
grids gives the assertion for down sets.
\item On one axis, distinct labels give independent prefixes
up to total depth $a_\alpha$. This follows from genus one
Riemann--Roch strictly below the degree and then by continuity
at the endpoint. For two distinct labels, prefixes of depths
$d,e\le a_\alpha$ have intersection fraction
$(d+e-a_\alpha)_+/a_\alpha$. A simultaneous splitting of the
two flags therefore realizes the two age variables as
$y_\alpha,a_\alpha-y_\alpha$. Taking tensor products of the
splittings proves the common volume rule when one or two
points on each axis are used. These splittings serve only
to compute ranks.
\item Write $\ell=|I|$,
$\bar\nu=\ell^{-1}\int_I e^x\,dx$ and
$R_F=[F:\Q]^{-1}\log|\Delta_F|$ for the log root
discriminant. For a cut given on one colour by a down set of
positive volume contained in $u<b_0$ and $y_\alpha<d_\alpha$
for every selected axis, the height per unit rank is at most
\begin{equation}\label{eq:blockheight}
\bar\nu\left[
 w+\sum_\alpha a_\alpha\widehat h_{i(\alpha)}(P_\alpha)
 + C_0\left\{
 b_0\big(\log(2/\ell)+R_F\big)
 +\sum_\alpha d_\alpha\log(ea_\alpha/d_\alpha)
 \right\}\right].
\end{equation}
Here $0<b_0\le h$ and $0<d_\alpha\le a_\alpha$.
For each common age cutoff the logarithms of the selected row
bounds add under tensor product. Thus in \textup{(OA 6.77)}
we take the maximum of the one-variable constants in
\textup{(OA 6.18)} over the fixed list of types. The
unselected axes contribute identity matrices and no shift.
The slot estimate \textup{(OA 6.65)} on the colour uses
$R_F$ even if $K_0$ is larger. This gives
\eqref{eq:blockheight} with $C_0$ independent of all the $g_i$,
of $R,W$ and of the index.
\item At a good prime on unramified subfield colours the
integral prefix calculations hold on the local intervals.
For displacement $j\log p$, both the colour and every
horizontal label change on the left by
$\sigma_p^{-j}$, where $\sigma_p$ is the arithmetic Frobenius
selected by the place. The row points agree since
$(\sigma_p^{-j}\sigma)^{-1}\sigma_p^{-j}P_\alpha
=\sigma^{-1}P_\alpha$. For contact of two labels on one
axis, the change of rows acts only on that axis. If their
congruence has depth $k$ in powers of $p$, the entry from
row $l$ to column $j>l$ is divisible by $p^{k(j-l)}$.
Indeed, a section vanishing to order $j$ at the second point
has this divisibility in the first $l+1$ Taylor coefficients
at the first. Thus both cases of Lemma~6.118 apply, with a
single Frobenius choice for all axes. The digit comparison
\textup{(OA 6.80)} only uses the scalar direction.
\end{enumerate}

The additivity of integrated relaxed heights in
\textup{(OA 6.58)} is needed uniformly as the number of unused
axes grows. To apply the proof of \cite[Proposition~6.121]{OA}
keep the selected spans, labels, colour field and box fixed.
On that colour the selected points are fixed vertical points.
The splitting of a scalar radix on a grid in \cite[\S6.22]{OA}
requires small integral spanning columns for the annihilators
of the selected prefixes. Its one-variable construction uses
the pencil of degree two after taking out the prescribed point
divisor, so it works separately on each selected curve. Tensoring
the columns adds just the bounds from these axes. The remaining
coordinates use standard basis vectors, with size independent of
their number. Thus the width thresholds in the splitting argument
are independent of $K_0$ and of the auxiliary dimension. The
comparison of relaxed costs by the two radices in that proof now
gives the required $o(\rho(A))$ error, after undoing the
normalization to multiplier one.

We record why these cuts on residual coordinates come from
specified tests on the initial space. For the support
\[
                   u+\sum_\alpha\beta_\alpha y_\alpha<t,
                  \qquad 0<t\le h,\quad \beta_\alpha\ge0 ,
\]
omit zero coefficients. For coordinate columns take the same
inequality on the original signed coordinates. A noncoordinate
column occurs alone. Use a grid of accuracy $1/L$ on the fibre
$v^t y_i=P$ and test the total order at each grid point with the
common coefficient $\beta$. This costs at most $\beta n/L$ in
the order comparison. In both cases at fixed age the annihilator
of the selected rows is described, up to $O(1)$ in the threshold,
by the weighted Taylor order with weights $\beta_\alpha$.
Indeed the row numbers differ from the vanishing orders by at
most one on each factor.

As in \cite[\S6.27]{OA}, the comparison survives projection.
At the generic point of the prescribed fibre the finite
\'etale map $\phi$ preserves the order test by the monomial
ideals in the normal parameters. In a local basis of its
pushforward the auxiliary sections give a fixed matrix $M$
with nonzero determinant. If $\operatorname{ord}$ denotes
the minimum weighted order of the entries, then
\[
 \operatorname{ord} z\le\operatorname{ord}(Mz)
      \le\operatorname{ord} z+\operatorname{ord}(\det M).
\]
For the second inequality apply the adjugate and use
multiplicativity of the initial forms. A smooth wall through the
generic point has order bounded by the largest weight, so all
the wall factors together change the order by $O(n/L^2)$.
The two row tests therefore bound one another after shifts
tending to zero in normalized order. Their positive levels
have continuous ranks by integration in $u$. This identifies
the projected profiles independently of the completion and
gives compatibility under further increments. For two axes of
one type the joint fibre is contained in the sum fibre, giving
the required support inclusion by the same comparison.

For clarity, a mixed list of walls and points on a single
column requires an additional local check. Suppose the walls
remove total depth $d$ from span $a$, with $d<a$. In the same
residual basis the new span is $a-d$, and the multiplier
changes by $(a-d)/a$. Hence the rank of every point support
of depth at most $a-d$ is unchanged by projection. The wall
cuts themselves are independent through total depth $a$ by the
affine determinant formula, also locally by their zero heights
and \textup{(OA 4.13)}. To pass the rank calculation through
the local projection, use the normalization at $p$ above.
For $L\ne p$ the pullback by $[L]$ is \'etale at that prime,
so the additional multiplier has order at most $nd/L^2$
at any residue point, even if several walls coincide there.
At distinct residue points of total jet depth $B'\le a-d$,
the jet map in the new degree $n(a-d)-m_0$ misses at most
$O(1)$ dimensions. Multiplication on each truncated local
ring loses at most the order of the multiplier. A unit minor
of size at least $nB'-O(n/L^2+1)$ results on this axis.
Tensoring with the remaining coordinates preserves the
relative loss $O(L^{-2}+n^{-1})$. The local length estimate
\textup{(OA 6.73)} then gives zero limiting loss on each
fixed interval. This proves independence after reduction
as in \cite[\S6.28]{OA}. The period and prime cut tests there
use only the common scalar projection.

\subsection*{One Gaussian restriction}

We now justify the use of \cite[Proposition~6.128]{OA} for the
mixed first diagram (\oalines{38656}{38746}{679}{682}). We specify the inputs to its proof since
separate applications to individual curves would not identify any
of the resulting cuts.

Fix $g,R,W$ as above. Put $D=g+1$, $T=N^{100D}$ and take
$k_N$ a power of two with $k_N^2\asymp NT^2$. For every power of
two $q\ge2$ put
\[
 L_q=\Q\big(E_1[q],\ldots,E_s[q]\big).
\]
The actions on the pairs of torsion generators give
$[L_q:\Q]\le q^{4s}$. Ramification is confined to the fixed
exceptional primes. At such a prime of ramification index $e$,
the different bound in \cite[\S6.9]{OA} gives a contribution at
most $\log p+\log e$ to $R_{L_q}$. Thus
\begin{equation}\label{eq:blockdisc}
            R_{L_q}\ll_{E_1,\ldots,E_s}\log q .
\end{equation}
This count includes each type only once, independently of $g_i$.
The same argument after adjoining a fixed Galois field gives
$O(\log N)$ for $q=k_N$, now with constants depending on the
fixed field and on $g$. Choose a Galois exhaustion sufficiently
slowly so that adjoining $L_{k_N}$ to its current field $F_*$
gives a field $K_0=K_0(N)$ with
\[
       [F_*:\Q]\le\log N,\qquad R_{K_0}\le N
\]
for large $N$. Both fields eventually contain each fixed number
field. In particular we can fix a nontorsion algebraic point on
each curve and have all of them available for large $N$.

Divide the original tape units by $W[K_0:\Q]$ to give mass one.
Apply the Gaussian lift of \cite[\S4.4]{OA} to this one tape.
The small simplex flags have scores
\[
        \left(1-u/h-\sum_{\alpha=1}^g y_\alpha/B_\alpha\right)_+
\]
on their boxes, allowing infinite apertures. The laws used in
\cite[\S6.30]{OA} at fixed labels depend only on the volume
fractions proved above. For example, varying the band centre
preserves the dependence on the age variables on the overlap, so
the covariance of standardized scores is the overlap length
divided by the common band length. The height estimate
\textup{(OA 6.99)} follows by integrating \eqref{eq:blockheight}
on the colours of $K_0$ with $a_\alpha=R$.
For the two comparisons in \textup{(OA 6.100)}, the duration
parameters are $h(\inf_I e^t)\log p$ for a shift up by $\log p$
and $B_\alpha k(\inf_I e^t)\log p$ for a change of point of
depth $k$, with $h\le B_\alpha<\infty$ in the latter case.
The local jet calculation gives a distance bounded by a constant
times the square root of the parameter, uniformly in the replacement
point at fixed initial data and $N$. The lift preserves the distance,
as required in \cite[\S6.29]{OA}.

Here are the details of the two uses of the point lists in the
proof of Proposition~6.128.

\smallskip
\noindent\emph{Moving the lists.}
In \cite[\S\S6.30--6.34]{OA} the list of centres and the point
lists now index the product
\[
      \mathcal X_N \times
          \prod_{\alpha=1}^g E_{i(\alpha)}[k_N],
      \qquad |\mathcal X_N|=T^2N^4 .
\]
Each positive axis has $k_N^2$ choices of height zero. In the
comparison at a translated band, the condition is on one
Frobenius element on $F_*$ or on the fixed test field. The same
element upstairs acts on the entire tuple and carries the
product of lists onto itself. There is no prescribed action on
each torsion field separately. Thus, at fixed $N$ and fixed
scales, the weighted Chebotarev count giving \textup{(OA 6.113)}
is unchanged. In particular the argument uses no disjointness
of the torsion fields.

Next replace the list on axis $\alpha$ by one point $P'$ on
$E_{i(\alpha)}$. The other coordinates and all the points $P$
to which $P'$ is to be compared are fixed at this step. Take
a sequence of multiples of the chosen nontorsion point converging
at all the finitely many omitted places, including the infinite
ones. Translating the sequence by a fixed multiple makes its
limits distinct from all the comparison points there. Each
forbidden equality excludes at most one translate. With
$n_v=[(K_0)_v:\Q_p]/[K_0:\Q]$ and $j_v$ the local congruence
depth, zero for distinct reductions, we get
\[
 \sum_{v\ {\rm retained}} n_v j_v\log p_v
   =\widehat h_{i(\alpha)}(P'-P)+O(1)
   =(1+o(1))\widehat h_{i(\alpha)}(P') .
\]
Here $p_v$ is the prime below $v$.
The first equality uses the double pole of the abscissa and the
bounded omitted contributions. The second follows by the height
pairing. The error is simultaneous for the finite set at this
step. With $x$ the new band centre the comparison parameter is
$e^xR\widehat h_{i(\alpha)}(P')$. Choose $x$ first and then
the heights successively, each new height large enough for the
preceding terms in the bracket of \textup{(OA 6.99)} to be at
most $R\widehat h_{i(\alpha)}(P')/N$. This gives the parameter
ratios and inequalities of \cite[\S6.31]{OA}. The auxiliary
comparison there uses one torsion point and $P'$ on this same
axis, with the reverse age coupling already established. The
subsequent rank comparisons, integration of the tail bounds and
recovery of pair laws in \cite[\S\S6.32--6.34]{OA} use only
these comparisons, the generator laws and the common lift.

\smallskip
\noindent\emph{The lower bound for the join.}
For \cite[Lemma~6.132, \S\S6.35--6.39]{OA} it matters that one
can choose the labels successively. On axis zero the initial
cuts are independent through total mass one for disjoint bands
and a fixed colour, by Proposition~6.111. For a positive axis
the prefixes at distinct points are independent up to total
depth $R$. This assertion still holds after grading by earlier
cells. To see this, enlarge the prefixes to total depth $R$.
They split the box. Their intersections with either endpoint
of the earlier grade are independent and sum in rank to the
rank of that endpoint, by applying the volume formula to each
label separately. Thus they split both endpoints and the
induced decomposition splits the grade. Iterate and shorten
the prefixes. The volume formula for two points on each
remaining axis also persists, since grading fixes earlier cells
in that calculation. In particular a reserved nontorsion
point on each axis provides the reverse order of the age cells
for every subsequent candidate on that axis.

These facts give the chain refinements of \cite[\S6.36]{OA}.
The choice and probability calculations of
\cite[\S\S6.37--6.38]{OA} use the same cell masses and list sizes.
Along any fixed branch the Gaussian increments have the same
covariances, including any reused increment. Finally the
averaging of trace increments in \cite[\S6.39]{OA} permutes the
labels \emph{within} each list. One samples distinct labels
without replacement on that axis and uses the preceding prefix
independence. This is a permutation of candidates in the
search, with no assertion that the permutations come from
Galois actions. The lower bound \textup{(OA 6.110)} therefore
holds with the same parameters. Together with the moving
comparisons this proves the mixed instance of
Proposition~6.128.

\subsection*{Order of limits and assembly}

For fixed outer $L$ take the inner filter in $N$ and the
auxiliary scales from Proposition~6.128. Use the combined filter
of \cite[\S6.40]{OA} for both the diagrams and the relaxed
heights. The initial tape depends on $N$ and is independent of
the scales. Each specified test at fixed $L$ involves only a
finite expression in the generators, even when the grids and
fields grow with $L$. The restriction cut $C$ and scale
$\Lambda$ are the same for all these tests. In the original
probability units their scales are
\[
   |C|=\exp(-T^2/2+O(\log N)),\qquad
   \Lambda=T N^{-2-g/2+o(1)}.
\]
Restore total rank
$WR^g$ on the first side and multiply the register units on the
second side by $WR^g/|C|$ after dividing distances by $\Lambda$.
The height of $C$ in the new units tends to zero by
\textup{(OA 6.101)}.

For the transfer of heights and local charges the bounded tests
also include the minimizers of \cite[Proposition~6.87]{OA}.
As in \cite[\S6.40]{OA}, for reference bounds $A_0,B_0$ and
a sector of weight $\omega$, their scores are bounded by
$A_0+\omega B_0$ in absolute value. Only the reference flags
and places on the first side enter the minimization. Hence the
minimizer depends on $L,N$ alone, and the first part of
Proposition~6.128 applies (\oalines{39708}{39724}{712}{713}). The second part gives the agreeing
laws on specified tests. Lemmas~6.85, 6.96 and 6.101 of
\cite{OA} thus apply on all sectors with the same restriction.
In particular the separating data and the places pass to the
common realization.

We finish by describing the changes to
\cite[Proposition~6.100, \S\S6.15--6.16]{OA}. For a finite list
of states $X=(A,w)$ choose signed indices $S(X)$ of degree $X$.
The squares of the coordinate forms and of pair sums within a
block span its rational symmetric matrices, and one prime
suffices for $w$. For an increment $e:X\to X'$ subtracting
its degree, the discrepancy $e+S(X')-S(X)$ has degree zero.
The finitely many discrepancies generate a free abelian group
of finite rank. Average over a finite cube in it with relative
boundary tending to zero under these translations. To dominate
all indices needed for the average by an index of degree
$(RI_g,W)$, cancel off-diagonal entries within each block by
adding pair sums or differences, then raise the diagonal entries
to a common integer and the scalar width to $W$. The discrepancy
translations add under composition. The unmatched summands have
vanishing rank fraction, so the limiting arrows commute, also
for increments in different blocks. Exhaust the axes of every
type, adjoining identity widths on unused axes. The passage
from the tapes to slots at all widths in the proof of
Proposition~6.100 uses the common scalar arrows and the
empty-frame cuts. It gives the asserted restriction families.

In the dual slots, the supports $u+\beta y_\alpha<\beta d_\alpha$
on a fixed age prefix tend in rank distance to
$y_\alpha<d_\alpha$ as $\beta\to\infty$. Their common
representatives above give preservation by all walls, including
those on other blocks. For the height bound on intersections
one uses the common threshold of \textup{(OA 6.59), (6.62)}
on the age prefix and all the column tests. The uniform
additivity proved above permits averaging over the indices first.
At an auxiliary large scalar width $w'$ the intersection
cost is bounded by its rank times \eqref{eq:blockheight}
with $b_0=h$ and $w'$ in place of $w$, up to $o(1)$ for the
fixed frame. Transport to $w$ subtracts exactly the rank times
$\bar\nu(w'-w)$ by \cite[Lemma~6.55]{OA}. Let $w'$ be large
enough at each step as the threshold interval shrinks and
$\beta$ grows. Lower semicontinuity gives \textup{(OA 6.28)}
with the indicated individual canonical heights. In this
calculation the scalar width has coefficient one regardless
of the number of selected columns.

The independence, contact and crossing arguments of
\cite[\S6.16]{OA} now apply in each column. At a fixed prime
take a large enough width for the active box and transport back
by a radix at a different prime. The inclusion for sums of point
labels uses two axes of a single type. For distinct axes in any
blocks the volume calculation gives the product rank fractions.
To see exact specialization complete each selected packet to a
partition on its axis. On reduction the intersections contain
the respective specialized cells and their sum is direct by
the separate partitions. The lengths of the specialized cells
already exhaust the slot. The argument applies on each good
interval. For a mixed torsion grid use \eqref{eq:blockdisc}
with $q=k_0$ in \textup{(OA 6.28)}. At $w=h\ell$ all dual
cut costs are nonnegative, hence the cost of any join is
bounded by the sum over the cells. Their rank fractions sum
to one and their canonical heights vanish. This proves
\textup{(OA 6.7)} uniformly in the number of axes. Finally
\cite[Proposition~6.73]{OA} gives \textup{(OA 6.8)} for each
column with its own horizontal curve, since its contact and
height hypotheses involve only that curve. This completes
the construction.
\end{proof}

\section{Simultaneous marker actions}\label{sec:markers}

The section algebra of an elliptic curve acts on a block of variables
of its own type. A choice of this action may change the restriction
families, since the construction uses filtrations and takes the sum of
their successive quotients. We show that the same filtration can be used
at every width of the other types, and that their section maps retain
the pencil cover property on the quotients.

We use the division tower and its section algebra over
$k=\overline{\Q}$ as in \cite[Definitions 6.32--6.34]{OA}.
A section of grade $H$ sends the object at matrix width $A$ to the
one at $A+H$. A pencil consists of two sections with no common zero
of the same positive rank one grade $H$. The cover property means that
the row of the two maps to $A$ is epic whenever $A-2H>0$.
All these arrows are morphisms of restriction families. In particular
they leave the scalar width unchanged.

\begin{proposition}\label{prop:markers}
In a common trimmed dense strong extension, the systems of
Proposition~\ref{prop:blocks} give a system of factor one with countably
many axes of each type, with the following additional properties.
For each $i$ the section algebra of $E_i$ acts on its block, with the
pencil cover property. These actions commute with the walls and with
one another. Their duals preserve the point packets of every type,
generically and on every good local interval. The triangle conditions,
the packet rules, the uniform grid estimate and the diagonal bounds
hold with the original constants. In the same system each type has
the quaternionic tests of \cite[Theorem 8.2(1)]{OA}.
\end{proposition}

\begin{proof}
We use \cite[Proposition 8.18]{OA} for the construction of the
section graphs and the diagonal transfer in \cite[\S8.3]{OA}.
We give the details of the additional naturality and exactness
needed to iterate \cite[Proposition 8.40]{OA}.

\subsection*{Preparations}
For each type freeze the other types at identity widths. This gives
the data of \cite[Theorem~6.50]{OA} for that curve. Apply
\cite[Theorem~8.2(1)]{OA} successively. Its persistence
assertion transports the tests already obtained, including their Euler
polynomials and the prescribed normalization for complex multiplication.
Here the auxiliary curve $y^2=x^3-x$ carries a separate mark in each
construction, even if it is isomorphic to a curve in the list. Only
the test identities within each type are used. Restriction families
and their diagrams pass through these extensions by
\cite[Theorem 6.58]{OA}. We also adjoin neutral bundles of every
positive rank as in \cite[\S5.9]{OA}.

Write $\mathcal R$ for the abelian rank category of restriction
families with the fixed bandwidth and good primes. Its length is
the multiplier. Evaluation on a slot, also on reduction, is exact,
and tensoring with neutral bundles is biexact
\cite[Theorem 6.58]{OA}. Tensoring by one of rank $c$ scales ranks
and degrees by $c$. We use this operation to normalize finite sums.

We may arrange symmetry under permutations within each type.
On finite lists take the direct sum of all reindexings by the product
of the permutation groups, divide lengths by the order of the group
and pass to a trimmed ultrapower as all the list lengths tend to
infinity. Reindexing permutes summands, carrying the packet labels
with the axes. Unused axes are padded by identity widths. Thus on the
same ambient objects every fixed permutation acts for all sufficiently
large lists, and extension of a permutation by the identity agrees with
padding. These statements hold also for a diagram with sections
already present, by transporting the sections in each summand.

\subsection*{Varying all the other widths}
Fix the type $i$ to be marked next. Write $A$ for its matrix width
and $B=(B_j)_{j\ne i}$ for the remaining matrix widths, and let
$W(A,B)$ be the restriction family there. Put
\[
 b(B)=\prod_{j\ne i}\Delta(B_j),\qquad
 M(A,B;U)=W(A,B)\otimes U ,
\]
where $U$ belongs to the tensor rank category $\mathcal N$ of neutral
bundles. Thus $|M(A,B;U)|=\Delta(A)b(B)|U|$.
A passive arrow will mean a wall or reindexing on another block,
or a section on a block already marked. We assume inductively that
these arrows commute with the $i$-walls and reindexings, and transport
the packets as asserted. This holds at the start by
Proposition~\ref{prop:blocks} and the symmetrization just described.

First omit $B$. In each arity use the diagram on $M(A,\varnothing;U)$
with walls, reindexings and coefficient arrows. The rank of every
matrix of linear combinations of paths is unchanged on adjoining
identity axes and scales by $|V|$ on tensoring all coefficients by $V$.
These are the two rank conditions of \cite[\S8.3]{OA}. The separating
flags persist in $\mathcal N$, so \cite[Theorem 7.2]{OA} applies under
each map out of $\mathcal N$ as required in Proposition~8.18 there.

Let $\mathcal P$ denote, in the arity in use, the category of
positive primitive intervals of this diagram
\cite[Definitions 8.15--8.17]{OA} (\oalines{43132}{43154}{832}{833}).
A positive primitive cut is a coordinate projection of
the kernel of a matrix as above. Objects are quotients of two nested
cuts, and a morphism is specified by such a cut lifting its graph.
Adjoining $B$ gives an exact functor
\begin{equation}\label{eq:marker-extension}
 F_B:\mathcal P\longrightarrow\mathcal R,\qquad
 M(A,\varnothing;U)\longmapsto M(A,B;U),\qquad
 |F_B X|=b(B)|X|.
\end{equation}
Indeed if any $B_j$ fails to be positive definite the functor is zero.
For positive definite rational $B_j$, the last assertion of
\cite[Lemma 6.36]{OA} compares a finite sum of copies at $B_j$
with a finite sum at identity width. The comparison uses monomials
in walls on this block. Their isomorphisms and inverses intertwine
all arrows of the displayed active diagram, including coefficient
maps. The copy ratio is determined by the lengths of the generators.
Doing this for each $j$ multiplies the ranks of \emph{all} matrices
by $b(B)$. For example, the length of the projection of $\ker(D,E)$
to the first coordinate is $|\ker(D,E)|-|\ker E|$. This and the same
calculation on intersections preserve inclusions, graph conditions,
and exact sequences of intervals, giving \eqref{eq:marker-extension}.

A passive arrow $B\to B'$ induces $F_B\to F_{B'}$ on generators.
The resulting maps on sums preserve the solution spaces of the
equations and their coordinate projections. Hence they descend
to every interval, preserving the graphs of its morphisms. This
proves naturality and preserves all identities between composites
of passive arrows.

\subsection*{One filtration for all passive blocks}
Fix two ordered lists $L,R$ of $n$ axes of type $i$. For the diagram
with $B$ omitted, \cite[Proposition 8.18]{OA} provides the following
data for any finite request with arbitrarily small error. There is a
generator $S$ on separate axes of type $i$, of identity width with a
neutral coefficient, with $|S|>0$, and a filtration
$0=S_0\subseteq\cdots\subseteq S_d=S$ by positive primitive cuts.
Adjoin the main generator on $L,R$ to this filtration, using block
sum and tensoring coefficients as in \cite[Definition 8.17]{OA}.
Write $X_j(A)$ for the successive intervals so obtained at main
width $A$ and unit main coefficient. The resulting objects used at
widths $(A,B)$ are
\[
 \left(\bigoplus_{j=1}^d F_B X_j(A)\right)\otimes N_S,
 \qquad |N_S|=|S|^{-1},\quad N_S\in\mathcal N.
\]
The functor $F_B$ here is taken in the arity including the spectator
axes of $S$. In particular $|X_j(A)|=\Delta(A)|S_j/S_{j-1}|$
by adjoining a generator. The total normalized length is
$\Delta(A)b(B)$.

The finite tests in the proof of \cite[Proposition~8.18]{OA}
give positive primitive relations for the proposed section graphs
on the successive intervals before adjoining $B$. This applies also
at nonsplit widths. The proof takes the direct sum of the chosen
relations on the successful steps and zero on the remaining steps
of vanishing total weight. At widths split between $L$ and $R$ the
relations can be represented before adjoining $R$ as well. Transport the relations
and the whole filtration by \eqref{eq:marker-extension}. The errors
in the graph tests, composition identities and covers are lengths
of kernels and cokernels or rank distances of relations. They all
scale by $b(B)$, so the same sequence of requests works for each fixed
$B$. Each passive arrow preserves the paired relations at their two
ends. Once the relations are graphs this gives commutation with the
corresponding maps.

The filtration must preserve the covers for all previously added
sections. Let $\alpha,\beta$ be a passive pencil
of grade $H$, with $B-2H$ positive definite in all blocks.
There is a sequence of natural transformations
\begin{equation}\label{eq:marker-koszul}
 0\longrightarrow F_{B-2H}
 \xrightarrow{(\alpha,\beta)^t} F_{B-H}^{\oplus 2}
 \xrightarrow{(-\beta,\alpha)} F_B\longrightarrow0.
\end{equation}
On generators this sequence is exact by the pencil cover and the
intersection formula in \cite[Lemma 6.36]{OA}.
On the kernel of a matrix the sequence is left exact, by taking
kernels in the diagram of the two sequences on sums of generators.
The length multipliers satisfy
\[
 b(B-2H)+b(B)=2b(B-H)
\]
by affinity of the determinant along a rank one ray. Thus the final
cokernel on the kernel of the matrix has length zero.
A projected kernel is the quotient of that kernel by the kernel with
the projected coordinates required to vanish. Taking the quotient
of these two exact sequences proves exactness on a cut. Taking
quotients once more proves it on every interval. For distinct labels
on a passive column $v$, the two wall increments $H_1=s[v]$ and
$H_2=t[v]$ give the same calculation with initial width $B-H_1-H_2$
and middle widths $B-H_1,B-H_2$. The equality of multipliers again
holds when $B-H_1-H_2>0$.

Before normalization a positive step at $(A,B)$ has length $|S_j/S_{j-1}|\Delta(A)b(B)$. Thus at fixed
other blocks this is the required determinant law on any passive
block. The passive walls satisfy the cover property just proved,
so they are monic by \cite[Lemma 6.36]{OA}. The active walls satisfy
their rules on each step by the conditioning argument of
\cite[Proposition 8.18]{OA}
and exactness of $F_B$. The triangle inclusions for the passive
walls also survive. Indeed, for either inclusion in \cite[(6.5)]{OA}
the two wall images on the right have intersection the product
image before and after grading. Their sum therefore has the same
total length after grading. The corresponding sum of the two graded
images lies in the grade of the original sum, hence equals it.
Taking the grade of the original inclusion now gives the assertion.
The same argument applies to the active triangles.

\subsection*{Packet partitions and reduction}
Work on a generic dual slot and on its reductions on arbitrary good
intervals. Take the dual filtration in reverse order. Fix a main
column of any type, of span $a$, and a partition by packets with
distinct labels and total depth $a$, allowing wall packets.
The spectator axes are split off, so adjoining them leaves $a$
unchanged wherever the ambient object is nonzero. The duals of the spectator
walls take each main point packet into its counterpart and preserve the
wall packets by commutation. Spectator reindexings and coefficient
maps have the same property. Consequently all these arrows
intertwine the corresponding partition projectors. On the primal
objects the dual projectors preserve solutions of the spectator
equations, projections of solutions and every filtration endpoint.
Here evaluating the formulas and then taking a slot or its reduction
agrees with evaluating the formulas there, by exactness. The
statement on the dual filtration follows by annihilators.

At adjacent dual endpoints $U_0\subseteq U_1$ use the packet
\[
 \operatorname{gr}_{U_1/U_0}Y=((Y\cap U_1)+U_0)/U_0 .
\]
Write $\operatorname{sp}$ for specialization on an interval of duration
$D$. For $j=0,1$ we have
\[
 \operatorname{sp}(Y\cap U_j)\subseteq
 \operatorname{sp}(Y)\cap\operatorname{sp}(U_j).
\]
Summing over the packets of the partition gives total length
$D|U_j|$ on both sides, since the endpoints split under the
projectors on both sides. Every inclusion is equality. Taking the
difference of the two lengths at $j=1,0$ gives equality for the
specialization of the packet on the quotient as well. The partition
argument of \cite[Lemma 6.52]{OA} gives (6.6) there. For a wall
the graded image is contained in the grade of its image, and the
two have equal length by monicity. This identifies the graded wall
packets. The restriction, radix and crossing arrows are natural
on the filtration. Their packet inclusions therefore descend to the
quotients, with the same sector permutations on reduction. The
passive sections also preserve the graded packets, since they
preserve both the filtration and the packets. This last argument
allows the packet span to change under a section.

For point packets on distinct coordinate axes at diagonal widths, we
have $\gr(Y\cap Y')\subseteq\gr Y\cap\gr Y'$, where $\gr$
sums all steps. The left side already has the product fraction of
the total length. Decompose along the first axis and intersect each
summand with $\gr Y'$. These intersections are
independent, and their lower bounds sum to the length of the graded
$Y'$. Thus the intersections exhaust it. This proves both equality
and preservation by the other partition projectors. Iterating
\cite[Lemma 6.52]{OA} gives common refinements with the product
fractions and exact specialization on any finite list of coordinate
axes. The argument works across types since it uses only the
partition rules and the pair bound. The same type incidence for
signed sums follows by grading its original inclusion.

Grid cells and their joins therefore grade exactly. At a filtration
boundary $U$ the degree inequality for a dual cut $Y$ is
\[
 d(Y)\le d(Y\cap U)+d(Y+U)-d(U).
\]
The last difference is the degree of the induced cut in the quotient.
On summing, the cost $-d$ on the graded object is bounded above by
the original cost. This gives \cite[(6.7)]{OA}, including mixed
grids. For \cite[(6.8)]{OA} tensor the filtration with the entire
ordinary horizontal factor for the chosen curve. Tensor exactness
identifies the induced grade of a rectangle $Y\otimes Z$ on a
subbox with $\operatorname{gr}Y\otimes Z$. Its new image in the
slot lies in the grade of its previous image. The same inclusion
for a finite join gives the original upper bound by preservation
of length. Taking the supremum handles the full join.

\subsection*{From the graphs to the required axes}
Take the requests above along a sequence exhausting each finite test,
with errors tending to zero. The field $k$ is countable, the widths
and wall thicknesses are rational, and the tower has countably many
levels with a finite dimensional space in each fixed grade at a level.
Thus the graph conditions on this section algebra can be exhausted
in this way. A morphism in $\mathcal R$ includes all scalar widths,
boxes and local compatibility at once. No enumeration of the neutral
coefficients or of packet depths is needed.

Here and in the subsequent limits we use a fixed nonprincipal
ultrafilter on the positive integers at each step. Within each step
the ambient system is fixed. After normalization the multipliers
are bounded at every fixed matrix width. By \cite[Theorem 6.58 and
the proof of Proposition 8.40]{OA} there is an exact functor from the
rank ultraproduct of these categories to the restriction families
in the trimmed ultrapower. Indeed, a fixed generic slot of positive
mass detects lengths and exactness up to that mass, and limiting
multiplier zero gives the zero object. For a fixed packet, the cost
bound \cite[Lemma 6.52, (6.9)]{OA} and its affine change in scalar
width bound its normalized cost. Degree relaxation
\cite[Theorem 5.62]{OA} gives a rational limiting cut. For this
visible cut specialization agrees with the limit of the given
representatives, as in \cite[\S5.9 and Proposition 8.40]{OA}.
Thus packet inclusions pass to the limit, the grid cost bound passes
by relaxation, and the diagonal bound passes on every finite join.
These arguments apply also at fixed positive widths of the other
types, using the single column estimates with their common multiplier.

The relations now give section maps on $L$. When $L$ and $R$ split,
the graph representatives before adjoining $R$ involve only the
spectators and $L$, so the preceding projector argument applies to
the graph lifts for any packet partition on $R$. For a partition on
any passive block the same argument uses all the active axes as
additional spectators. The induced projectors on the grades are the
projectors onto the graded summands. Their preservation of a lifted
relation passes to its limiting graph by rank continuity. This proves
packet preservation on $R$ at split widths and on the passive blocks
at every active width.

We transfer the action from $L$ to $R$ as in
\cite[\S8.3]{OA} (\oalines{43103}{43126}{831}{832}), keeping $B$ fixed.
Take the split active width $\epsilon I_L\oplus A_R$ and normalize
by tensoring with a neutral object of rank $\epsilon^{-n}$. Restrict
successively by the stabilized cokernels at thickness $\epsilon$ along
the $n$ corresponding differences of axes. At a displayed split
width the restriction is monic and its normalized cokernel has length
\[
 b(B)\big(\Delta(A_R+\epsilon I_R)-\Delta(A_R)\big).
\]
Indeed the wall to be subtracted leaves a zero diagonal entry on
the axis being eliminated, while restriction substitutes the
corresponding variable of $R$ for that of $L$. Each substitution
contributes the length factor $\epsilon$. Thus in the limit through
positive rational $\epsilon$ the displayed restriction is an
isomorphism. Passive arrows descend by commutation with every wall
and stabilizing map. For any finite diagram one may take common
sufficiently late stabilizations, since the maps between late
cokernels are isomorphisms by \cite[Lemma 6.36]{OA}.

The section of increment $H$ still needs its target changed from
$H_L$ to $H_R$. For a rational basis of squares $[v]=vv^t$ use
\[
 [v_R]-[v_L]=\tfrac14\big([a+c]-[a-c]\big),\qquad
 a=\epsilon(v_R+v_L),\quad c=\epsilon^{-1}(v_R-v_L).
\]
Each square on the right has effective increment
$4\epsilon^2[v_R]$ after restriction. For each fixed multiple,
the corresponding wall has normalized cokernel length tending to
zero by uniform continuity of $\Delta$ on bounded effective widths.
Use a fixed label for each correction and invert the arrows for
negative multiples in the limit. The corrections are additive,
and intertwine all passive arrows, since their naturality squares
commute before inversion. The same correction is used for both
members of any pencil. Its cover survives by strict positivity at
the effective widths for small $\epsilon$. The passive covers and
packet estimates on the resulting objects are those on the original
split widths, transported by the displayed restriction isomorphisms.
In particular the estimates are required only there.

For a packet on $R$ of rational depth $d$ on $v$, its primal
annihilator on generic slots is a wall subsystem translated by
$-d[v]$, by \cite[Lemma 6.52]{OA}. This shift is disjoint from $L$.
The action on $L$ preserves it at split widths by the preceding
graph argument. As in \cite[\S8.3, Preservation of subobjects]{OA},
first compose with restriction at finite $\epsilon$. The image
lies in the image of the stabilized subsystem. This uses commutation
before passing to the limit, since at the intermediate unrestricted
target the rescaled length need not be bounded. The corrections are
invertible in the limit on both systems and hence carry the image
cuts to the corresponding image cuts. Transport back at the split
widths and dualize. Nesting and continuity in depth give the result
at real depths, and specialization gives the local assertion. For a
passive packet the partition projectors commute directly with the
active walls and with the split section maps. They pass through each
stabilized cokernel and each correcting isomorphism, proving the
same assertion.

The choices for the graph and diagonal ultrapowers can be made in
the same ambient extensions for all $n$. Symmetrize on the new
axes as above and take the limit as $n$ tends to infinity, padding
each finite diagram by identities. This finishes one step of the
induction. Repeating it for the finite list of types proves the
proposition.
\end{proof}

\begin{remark}\label{rem:passive-projectors}
The same construction transports an additional finite splitting
on the generic dual slots and on all retained good intervals.
Suppose that the pieces are rational cuts generically, specialize
with the splitting, and intertwine the walls, reindexings, coefficient
maps and slot restrictions. Assume a uniform upper bound on the
cost of each piece per unit slot rank for fixed box and scalar width,
uniform in the matrix widths and the number of axes.
The projectors may be permuted by a crossing, with the permutation
depending only on the prime sector and the number of steps.
Then the new marker actions intertwine these projectors as well.
Indeed the spectator equations and the lifts of the graphs respect
each summand, and specialization on filtration quotients follows
by the same sum of lengths as for packet partitions. On a sector
where a crossing sends label $a$ to $\sigma(a)$, the inclusion of
the $a$-piece in the inverse image of the $\sigma(a)$-piece passes
to each grade by intersection and projection. The full sum of the
grades preserves the rank of each piece, and the degree inequality
above bounds the sum of its costs by the original cost. The diagonal
arrows respect all pieces, so their inverses in the limit do also.
Degree relaxation and visibility apply by the assumed bound.
This argument uses projectors on slots and intervals only. If the
splitting respects each point packet, this property also passes to
the limit. On every filtration quotient the two partitions still
commute, and the resulting direct sum identities pass through the
rank limit and specialization.
\end{remark}

\section{A finite Galois coordinate}\label{sec:colours}

Fix a finite Galois extension \(F/\Q\), put
\(\Sigma=\Gal(F/\Q)\), \(d=|\Sigma|\), and write
\(R_F=d^{-1}\log|\Delta_F|\).
We retain the primes of good reduction used above which are
unramified in \(F\). We use two partitions at such a prime \(p\).
The places \(v\mid p\) of \(F\) partition the local interval of the
unit into \emph{sectors} of weights \(n_v=[F_v:\Q_p]/d\).
Within each sector we keep all \(d\) \emph{colours}, indexed by
embeddings of \(F\). Relative to an embedding \(\iota\) inducing
\(v\), write the colour of \(\iota g_0\) as \(a=g_0^{-1}\).
This inversion puts the action of Frobenius on the right.

In this section \(B=(I,H)\) has thickness \(H\), band length
\(\ell=|I|\), mass \(m=H\ell\), and mean frequency
\(\bar\nu=\ell^{-1}\int_I e^t\,dt\). We work in the dual orientation
of \cite[Definition~6.26]{OA}. We write \(f\) for the cost of a dual
cut, namely the degree of the corresponding saturated primal quotient.

\begin{proposition}\label{prop:colours}
The families in Propositions~\ref{prop:blocks} and~\ref{prop:markers}
can be taken with a simultaneous decomposition of the generic dual slots
of multiplier \(\rho\), at every real scalar width \(w\),
\begin{equation}\label{eq:colour-rank}
  S_B^\vee(w)=\bigoplus_{a\in\Sigma} C_a(B,w),
  \qquad |C_a(B,w)|=\frac{\rho m}{d}.
\end{equation}
Each cut is rational and satisfies
\begin{equation}\label{eq:colour-cost}
 f(C_a(B,w))\le \frac{\rho m}{d}\bar\nu
 \bigl[w+C_0 H\{\log(2/\ell)+R_F\}\bigr].
\end{equation}
The constant \(C_0\) can be taken independent of the number of axes,
the band, its thickness and the scalar width. The projectors \(P_a\)
intertwine the restrictions to subboxes, the radices and the actions of
walls and markers. They preserve the point packets. Their graphs
specialize on every interval at the retained primes.

At a local evaluation \(\omega\), let \(f_p(\omega)\) be arithmetic
Frobenius at the sector \(v\mid p\) selected by \(\omega\).
The evaluated length of the specialization of \(C_a\) on an interval
of duration \(b\) is \(b\rho m/d\). A crossing on such an interval,
whenever allowed by \cite[(6.4)]{OA}, transports the coordinates by
\begin{equation}\label{eq:colour-crossing}
            (t,a)\longmapsto(t+j\log p,\,a f_p(\omega)^j).
\end{equation}
The law of \(f_p\) is uniform on the arithmetic Frobenius conjugacy
class at \(p\).
\end{proposition}

\begin{proof}
\emph{Colours before the common restriction.}
Include \(F\) in the exhaustion of coefficient fields used in
Proposition~\ref{prop:blocks}. In a component with coefficient field
\(K_0\supset F\), group the coefficient embeddings by their restriction
to \(F\). At a place of \(K_0\) above \(v\) we take for \(\iota\)
the restriction of the embedding used in that component. The quotient
maps to the slots for these \(d\) parts give an isogeny to their sum
by \cite[Proposition~6.111]{OA} (\oalines{37744}{37766}{645}{645}).
After dualizing this gives a generic direct sum. At \(p\) it gives a
local direct sum because the subfield \(F\) is unramified, even if
\(K_0\) ramifies there.

More explicitly, at a place of \(K_0\) over \(v\) a colour consists of
all labels in \(\Gal(K_0/\Q)\) restricting to \(g_0\).
On a refinement by any larger fixed Galois field we use the same
restriction rule. The horizontal label of a point \(P\) on a fine
colour \(g\) uses the row space at \(g^{-1}P\).
If translation by \(j\log p\) takes \(g\) and \(P\) to \(f^{-j}g\)
and \(f^{-j}P\), that row space is unchanged, since
\((f^{-j}g)^{-1}f^{-j}P=g^{-1}P\).
Here this finer local comparison is made over an unramified field of
definition of the labels. For the coarse comparison the restriction of
any Frobenius lift to \(F\) is the same element \(f_v\), since inertia
acts trivially on \(F\). Changing \(\iota\) over the same \(v\)
conjugates \(f_v\) within its cyclic decomposition group, hence leaves
it fixed. The translation on \(g_0\) is therefore
\(g_0\mapsto f_v^{-j}g_0\), by \cite[Lemma~6.118(1)]{OA}.
This holds for both signs of \(j\).

For clarity, on a tape at a given index take the empty frame and the
positive support of the score \((s-u)_+\) in a single colour, zero
elsewhere, for \(0<s\le H\). Here \(u\) is the scalar age.
This is a specified strict level in the sense of
\cite[\S6.14, Definition~6.122 and \S6.27]{OA}.
On usable boxes its rank is \(\rho \ell s/d\) by the row description
of \cite[Lemma~6.116]{OA}. At \(s=H\), the empty frame in
\cite[(6.57)]{OA} gives the right side of \eqref{eq:colour-cost}
as a bound on its height on the tape. In particular the discriminant
in that bound is the one of \(F\). All unused section coordinates are
auxiliary coordinates in the row description. The construction on the
initial tape uses the same empty frame test before each projection to
residual coordinates. The underlying injection of section spaces has
full column rank on each embedding. Thus each index increment carries
the indicated support onto its counterpart when both boxes are usable.
Subdivision and restriction of the age prefix commute with this rule.
For a point label requiring a larger field, the generic cut is the
sum over its fine colours, grouped by their restriction to \(F\).
This is the refinement identity for the jet rows, which persists under
the threshold approximations in \cite[\S6.27]{OA}.

\emph{Local relations through the common restriction.}
In an active box, meaning \(H\log p\le w\), dual evaluation is locally
injective. The independent local colours in the slot therefore remain
independent on the tape. Consider two active boxes on \(I\) and
\(I'=I+j\log p\) and two thresholds \(s<s'\) available in the
respective boxes. Set
\[
       \lambda=(\log p)\min(\inf_I e^t,\inf_{I'} e^t).
\]
The support at \(s\) on the first colour is contained in the
support at \(s'\) on the matched colour after reduction through
duration \(\lambda(s'-s)\). Indeed, in both bands use thickness \(s'\),
which is active because the second box is active, and apply
\cite[Lemma~6.118, \S6.28]{OA} to the empty frame. This comparison
uses the same sector for the two bands.

We explain why these two statements survive transfer, since equality
of the ranks of the generic colour cuts alone would leave a local
question. The comparison of the two ambients in \cite[\S6.40]{OA}
(\oalines{39722}{39728}{712}{713}) uses a single generic lift and restricting
cut at every sector.
By \cite[Lemma~6.85(2) and Proposition~6.87]{OA} the resulting
correspondence preserves joins of specified strict levels, their
orders and ranks, their heights and, at finite height, their local
charges against specified nonnegative flags. These assertions also
apply on the index quotients.

For the inclusion, use the first colour flag
\(z=\lambda(s'-u)_+\) supported in the first band and let \(U\) be
the matched colour support at \(s'\) in the second. The containment
for all \(s<s'\) is the equality
\(J_v(U,R_v(z))=\tau z\) of local charge and trace
\cite[proof of Lemma~6.96]{OA} (\oalines{37200}{37207}{625}{625}).
The strict level of \(z\) at
\(\lambda(s'-s)\) is precisely the first support at \(s\).
For independence, order the colours and take \(U\) to be the join of
those already treated. If \(z\) is the next nonnegative colour flag of
full support in its part, the test is
\[
                     J_v(U,R_v(nz))=0\qquad(n=1,2,\ldots).
\]
Indeed on a prefix of duration \(b\) the specialization of \(nz\)
contains the reduction of the strict level \(z>b/n\) there.
These levels exhaust the support in rank, and reduction is Lipschitz.
Conversely the specialization lies in the reduction of the support.
At each step the preceding join reduces to the join of the reductions
by inclusion and equality of lengths. All tests are thus preserved.
The generic rank calculations for the colour supports on a fixed frame
also follow from \cite[Lemma~6.96]{OA}.

\emph{Assembly and all scalar widths.}
Fix the field \(F\) throughout the averaging in
\cite[Proposition~6.100]{OA}. Each summand retains these supports.
For a given arrow the unmatched summands have total normalized rank
tending to zero. The bound from (6.57) at fixed remaining widths is
uniform in the auxiliary axes and initial widths. Degree relaxation
and specialization in \cite[Theorem~5.62]{OA} therefore preserve the
bound and the local relations in the trimmed limit.
The identification of the sectors here uses
\cite[Lemma~6.101]{OA}. The path of \(v\) is the limit of the
component paths, and intervals at \(v\) are obtained by summing those
at places above \(v\) with the corresponding local degree weights.
Every fixed finite list of fields can be treated on a filter set by
including their compositum.

For large \(w\) identify the generic dual slot with its box cut on
the tape as in \cite[\S6.16]{OA}. At any fixed \(p\) this identification
holds on local intervals for all sufficiently large \(w\), and
crossing there is inclusion in the common tape. Thus the colour rule
just proved applies to the crossing. At large widths each dual radix
takes a colour cut into the corresponding colour cut. The slot map is
a generic isomorphism, and equality of ranks gives equality of cuts.
Commuting radices then transport the decomposition uniquely to every
real \(w\). At \(p\) we transport by the radix at a different prime,
which is a local isomorphism at \(p\) and commutes with crossings.
This proves the required local rule at all widths. Subbox maps and
walls intertwine the decompositions by the same transport.

By fullness, the loss from the dual slot to its saturated tape image
tends to zero as \(w\to\infty\). The loss on a colour subcut is
bounded by the total loss, since the loss on its quotient is
nonnegative. Thus at large width the cost in the slot is at most
the right side of \eqref{eq:colour-cost} plus \(o(1)\).
The primal quotient dual to this colour is invariant under change
of width and splits over subbands. By \cite[Lemma~6.55(1)]{OA}
its degree is affine in \(w\) with slope
\[
             \frac{\rho H}{d}\int_I e^t\,dt
                 =\frac{\rho m}{d}\bar\nu .
\]
Subtracting the common linear term and letting \(w\to\infty\)
proves \eqref{eq:colour-cost} at every width.

The single column supports split by colours, and cutting down to an
age prefix and taking rank limits as in \cite[(6.63)]{OA} preserve
this splitting. Thus every point packet \(Y\) splits by colours.
For a local interval of duration \(b\) let \(\operatorname{sp}\)
denote specialization. We have
\[
 \operatorname{sp}(Y\cap C_a)
       \ \subseteq\ \operatorname{sp}(Y)\cap\operatorname{sp}(C_a).
\]
The left sides are independent and their lengths sum to \(b|Y|\).
The right sides are independent inside \(\operatorname{sp}(Y)\),
of that same total length, so the inclusions are equalities. Wall
packets split as kernels of maps respecting the colours.
For the graph of \(P_a\) use the diagonal on \(C_a\) and the zero
map on each complementary part. These pieces specialize into the
graph of the local projector and account for its full length.

\emph{Markers and local evaluations.}
We apply Remark~\ref{rem:passive-projectors} to the colour
decomposition. In the symmetrization we permute the summands indexed
by axis permutations, keeping the embedding labels fixed.
Morphisms of the added neutral coefficients act externally to the
colour splitting. Thus at each spectator filtration the projectors
preserve its endpoints both generically and locally. To see the
normalization, write \(U_i\) for the endpoints of the dual filtration
in a slot. The same length argument as for \(Y\) gives equality for
\(\operatorname{sp}(U_i\cap C_a)\). Hence the graded colour is
\[
       \big((C_a\cap U_i)+U_{i-1}\big)/U_{i-1}
\]
also after specialization. Its rank summed over \(i\) is \(|C_a|\),
and the sum of its costs is at most \(f(C_a)\) by supermodularity
of degree, as in \cite[proof of Proposition~8.40]{OA}.
We use the whole associated graded here. Each filtration step may
have its own proportions. Crossings preserve the filtrations and
carry the summands to the specified permuted summands.

In the transfer across a diagonal the stabilized cokernels split
by colours, since they are computed with walls. The correcting
wall maps and their inverses in the rank limit respect this splitting.
After scaling, the error in each colour is bounded by the total
error. The cost bound at the displayed split widths scales with the
multiplier under neutral tensor products. Thus it persists through
the normalized limits and through each subsequent marking.

For a repeated trial as in \cite[\S9.6]{OA}, extend each projector
by the identity on auxiliary factors. It preserves the summands and
the rectangles defining the cone, hence also their joins. On
diagonal widths the projectors in the primal convention are natural
endomorphisms for the pencil maps. Full faithfulness in
\cite[Theorem~8.7]{OA} extends these endomorphisms to the positive
completion, preserving compositions and sums. This applies on a
generic slot and on a local interval. In particular the pencil
outcomes at the twisted widths respect the decomposition. The
increasing tests in \cite[Lemma~9.25]{OA} and their metric limits
therefore split by colours.

Finally \cite[Theorem~6.66]{OA} gives evaluated length equal to
ordinary length on specialized cuts. Each evaluation selects one
sector \(v\) on the unit interval, consistently under refinement
and independently of duration. The sector indicators are measurable
and their expectations are \(n_v\) by the barycentre property.
Consequently the length of a specialized colour cut at this evaluation
is \(b\rho m/d\). The action on \(a=g_0^{-1}\) is
\((f_v^{-j}g_0)^{-1}=a f_v^j\), giving \eqref{eq:colour-crossing}.
The weights \(n_v\) are invariant under \(\Sigma\), which acts
transitively on the places above \(p\), and their Frobenius elements
transform by conjugation. This proves the assertion about the law.
\end{proof}

At \(w=m\), generic surjectivity of evaluation from the neutral tape
gives nonnegative cost for every dual cut. Hence for any subset of
colours \(A\subseteq\Sigma\), submodularity gives
\begin{equation}\label{eq:colour-union}
 \frac{f\big(\bigoplus_{a\in A} C_a(B,m)\big)}{\rho m}
 \le \frac{|A|}{d}\bar\nu H
       \bigl[\ell+C_0\{\log(2/\ell)+R_F\}\bigr]
 \ll_{F,\ell} e^{\inf I} H .
\end{equation}
Here \(\rho>0\), and the constants are uniform in the position of the
band and in \(H\). All projections used here act on the generic slots
and their local intervals.

\section{Simultaneous phase projections}\label{sec:projectors}

Consider $r$ elliptic curves without complex multiplication and $b$ with
complex multiplication, all over $\Q$. Index the types by $1,\ldots,r+b$,
writing $\mathcal E_i$ for the curve of type $i$. For $1\le j\le b$
let $K_j$ be the CM field of $\mathcal E_{r+j}$. We take a finite
Galois extension $F/\Q$ containing the $K_j$, put $\Sigma=\Gal(F/\Q)$
and write $\epsilon_j$ for the quadratic character of $\Sigma$ attached
to $K_j$. In the unit quaternions put
\[
  \mathbb T=\{z\in\C:|z|=1\},\qquad
  \Pin(2)=\mathbb T\sqcup\mathbb T\mathbf j,\qquad
  \eta:\Pin(2)\longrightarrow\{\pm1\},\quad \ker\eta=\mathbb T .
\]
Use the group
\begin{equation}\label{eq:common-phase-group}
 K=\left\{(x,y,a)\in\SU(2)^r\times\Pin(2)^b\times\Sigma:
               \eta(y_j)=\epsilon_j(a)\ \ (1\le j\le b)\right\}.
\end{equation}
Write $g_i$ for the $i$th quaternion coordinate of $g=(x,y,a)$.
We use the convention $a=g_0^{-1}$ of
Proposition~\ref{prop:colours}. The characters $\epsilon_j$ may satisfy
relations. All assertions here precede the identification of the joint
distribution.

If only the finite coordinate is needed, one may include an unused
non-CM curve and take its zeroth symmetric power.

\begin{proposition}\label{prop:projectors}
In a common strong extension of the system of
Propositions~\ref{prop:blocks}, \ref{prop:markers} and
\ref{prop:colours} the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:proj} Borel sets in $(t,g)\in\R\times K$ give
commuting projections on the generic slots. They are compatible
with restriction to subbands, the age filtration, scalar width
changes and the marker actions. Their graphs specialize on every
good local interval. After division by the multiplier, ranks on
age grades define a locally finite measure
$\lambda(dt,dg,du)$ with $(t,u)$ marginal $dt\,du$. At each
evaluation the corresponding normalized lengths are these masses
times the duration.

\item\label{item:cross} For each retained prime $p$ there is one
measurable element $k_p(\omega)=((h_{ip}(\omega))_{i=1}^{r+b},
f_p(\omega))\in K$ on the evaluation space at $p$. Here $f_p$ is
arithmetic Frobenius at the selected place of $F$ and
\[
     2\sqrt p\,\Re h_{ip}=p+1-\#\mathcal E_i(\mathbb F_p).
\]
For every positive integer $n$, an upward crossing transports the
projections by
\begin{equation}\label{eq:simultaneous-crossing}
       (t,g)\longmapsto (t+n\log p,gk_p(\omega)^n).
\end{equation}
The inverse change holds in the opposite direction. For each $i$,
as $L\to+\infty$,
\[
   \sum_{p}\frac{\log p}{p}\,
        \operatorname{law}(\log p-L,h_{ip})
        \ \longrightarrow\ dt\,dg_i
\]
vaguely, with $dg_i$ Haar probability on the corresponding
$\SU(2)$ or $\Pin(2)$.

\item\label{item:cost} Take a box $B=(I,H)$ of fixed sufficiently
short band length $\ell=|I|$, put $N=e^{\inf I}$, and set
$\tau=u/H$. At scalar width $H\ell$ let $c_B$ denote the cost of
a dual cut divided by the rank of the full slot. For any
$A\subseteq\Sigma$, real linear form $v$ on the quaternions,
$\delta>0$ and bounded interval $J$,
\begin{equation}\label{eq:projector-layer}
   \int_J c_B\bigl(\{\mathbf 1_A(a)v(g_i)-\delta\tau>s\}\bigr)\,ds
      \ll NH .
\end{equation}
The constant may depend on the fixed data, $\ell,v,\delta,J$,
but is independent of the position of $I$ and of $H$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{A single family of trials.}
We use the dual convention for subobjects of a slot. A trial on
one axis consists of an ordinary horizontal elliptic variable, the
test factors of \cite[(9.23)]{OA}, and a vertical variable of the
same type in our restriction family. The horizontal variable and
the tests are auxiliary factors. The vertical variables of all
types share the frequency $t$ and age $u$.

In each type reserve infinitely many disjoint axes for each pair
of positive rational square widths of the vertical and horizontal
variables. Enumerate the union of these lists. In the construction
of \cite[\S9.6]{OA} (\oalines{44966}{44982}{906}{907}) take the initial
products for this enumeration in a single trimmed ultrapower.
Here is the compatibility needed when a finite list of trials is
removed. For vertical width $m/n$ we have the isomorphisms
\[
       W(m/n)^{\oplus n}\ \simeq\
       W(1/n)^{\oplus mn}\ \simeq\ W(1)^{\oplus m}
\]
on this axis, with every other width held fixed. They follow by
using the monomials of a base point free pencil of step $1/n$
in \cite[Lemma~6.36]{OA}. The section maps on disjoint axes
commute by Proposition~\ref{prop:markers}. They preserve each
packet on every other axis, and the two packet lengths agree
under each isomorphism by the packet formula. Thus the inverses
also preserve those packets.

As in \cite[\S9.6]{OA}, choose a neutral factor for each trial so
that $m$ copies of its product with the auxiliary factors have
rank one. When that trial is removed we retain $n$ copies of the
neutral factor and allow the vertical width to vary. Coherent
removal from the product of rank one factors follows from
\cite[\S5.9]{OA}. The displayed isomorphisms restore the original
family in any order. The same maps respect the colour summands by
Proposition~\ref{prop:colours}.

Fix a type $i$. Hold the other blocks at arbitrary fixed positive
definite widths. For packet partitions across types we take split
diagonal widths.
Their multipliers cancel on normalizing ranks and costs. We have
the packet bounds (6.7), (6.8) of \cite{OA} for $i$, its section
action and its own quaternionic tests. Hence the paired
restrictions, measurements and moment identities of
\cite[\S\S9.1--9.6]{OA} apply within this type. In particular
\cite[Lemma~9.25, Definitions~9.27--9.28 and
Propositions~9.29--9.30]{OA} give a raw unit quaternion $q_i$,
projection $P_i(C)$ for each Borel event $C$ in $(t,q_i)$,
and right rotation $h_{ip}$ for a single upward step. These
moment calculations pair only trials of type $i$. The measurements
can be made omitting any prescribed finite set of axes. We will
use both features of this construction.

\medskip
\noindent\emph{Commutation between different types.}
Take $i\ne j$. First remove a finite list of trials of type $j$
and leave their vertical axes active. Construct $P_i(C)$ using
trials of type $i$. On reattaching the omitted auxiliary factors,
this projection acts on them by the identity. Indeed, adjoining
such a factor tensors each cut in the defining approximation
with that factor, preserving normalized rank distances.

A section or a shortening on the active $j$ axes carries each
generating rectangle of an $i$ cone into the corresponding
rectangle in the target. This uses the packet inclusions of
Proposition~\ref{prop:markers} and the restrictions to subboxes
in the definition of the cone. The arrow respects the summands
in the auxiliary direct sum. For the two pencil tests one must
also consider twists mixing the trial variables and test markers.
On diagonal widths the arrow gives a natural transformation of
the $i$ diagrams, including the cone quotients in their open
range by \cite[Lemma~9.10]{OA}. Full faithfulness in
\cite[Theorem~8.7]{OA} extends this transformation uniquely to
the positive bundles of that domain. Hence the arrow respects
the pencil quotients on the twisted lines as well. This argument
takes place on generic slots or on a fixed good local interval.
It requires no integral lift of a phase projection to the tape.

Consequently the arrow carries every increasing Boolean test of
type $i$ into the corresponding test. Recall that the two signs
of a measured coordinate in \cite[(9.29)]{OA} give increasing
tests for opposite inequalities. To approximate $C$ and its
complement separately, choose faces null for the sum of the
marginal laws at the two ends of the arrow. The simultaneous
approximation in \cite[\S9.6]{OA} (\oalines{45094}{45108}{910}{911})
then uses the same tests at both ends. Images under
a fixed arrow are continuous for the rank distance, since the
image of an intersection lies in the intersection of the images
and lengths of quotients cannot increase under an epimorphism.
Passing to the limit gives the inclusions for the two complementary
summands. Equivalently the arrow intertwines the projections
$P_i(C)$.

We also need this assertion for a partition of an active $j$ axis
into point packets. Point labels suffice here since the cones use
matching point labels in \cite[(9.5)]{OA}. On split diagonal widths
an $i$ point packet is the direct sum of its intersections with the
parts of that partition.
Indeed, the intersections are independent and their lengths add
to the length of the packet by the product fractions of
Propositions~\ref{prop:blocks} and~\ref{prop:markers}. Thus the
partition projector preserves the $i$ packet. It intertwines the
$i$ actions and restrictions to subboxes, since those maps
preserve each part and leave the $j$ span fixed. The preceding
argument for the cone and twisted pencil tests therefore applies
to this projector as well. It follows that $P_i(C)$ preserves
every point packet on the active $j$ axis, as every such packet
of depth up to the span occurs in a partition of this kind.

Now perform the omitted trials of type $j$. Both $P_i(C)$ and
$1-P_i(C)$ preserve the generating rectangles of each $j$ cone
by the packet assertion and the identity on the horizontal
factors. They respect the $j$ pencil tests by a second application
of \cite[Theorem~8.7]{OA}, now extending these projectors as
natural transformations of the $j$ diagram. Thus they preserve
all finite increasing tests in the omitted trials. This works
for every finite list, with the same $P_i(C)$ on restoring the
trials. Apply the rank limit to the tests of a Borel event $C'$
in $(t,q_j)$ and to those of its complement. Both summands of
$P_j(C')$ are preserved, whence
\[
                 P_i(C)P_j(C')=P_j(C')P_i(C).
\]
The colour projections commute with every $P_i(C)$ by
Proposition~\ref{prop:colours}. No assumption on the joint laws
of trials of different types enters this calculation.

The packet argument across types used split diagonal active
widths. To see the naturality at general positive definite widths,
write each rational block $A$ as $\epsilon I+(A-\epsilon I)$
with $\epsilon>0$ rational and $A-\epsilon I>0$. By
\cite[Theorem~8.7]{OA} the diagonal domain and the full positive
definite domain give the same category of positive bundles.
The marker functor is exact there by the pencil identities.
The natural projections on the diagonal data therefore extend
uniquely, and their commutation follows by faithfulness.

\medskip
\noindent\emph{Intersection, specialization and transport.}
On a finite partition of each coordinate the products of
projections give a direct decomposition with images the
intersections of the chosen parts. The specialization of each
intersection lies in the intersection of the specializations.
The latter intersections are independent. Indeed, group the
summands by the first part, use the first direct decomposition
and continue successively through the coordinates. This gives
a monomorphism of the sum of the intersections into the local
slot. The lengths of the specialized generic intersections
already sum to the ambient local length. All the inclusions
are therefore equalities. The graph of a projection is the sum
of the diagonal on its image and the graph of zero on the
complementary summand. The same inclusion and length argument
gives specialization of its graph.

The fractions of the box rank on these intersections define a
finitely additive probability on finite unions of rectangles.
Each marginal is a regular Borel probability. For a decreasing
sequence of such unions with empty intersection, approximate
each from inside by a finite union of compact rectangles, using
marginal regularity with errors of arbitrarily small sum. Some
finite intersection of the compact approximants is empty. The
mass of the corresponding intersection of the original sets is
bounded by the sum of the errors. This proves countable additivity.
Completing the cuts in rank distance extends the projections to
all Borel events. The two complementary cuts and their graphs
remain compatible with specialization by the rank distance bound
for specialization. By \cite[Theorem~6.66]{OA}, at every
evaluation a specialized cut has its ordinary length, equal to
the generic rank times the duration.

The subband projections of all the factors agree. The same
construction on subbands and age grades is compatible with the
maps between them, by finite decomposition followed by approximation.
To include age in the measure, take masses on successive grades
of the common prefix filtration. Finite additivity follows by
exactness on nested prefixes. Continuity from above follows by
the preceding compact approximation, now using also the uniform
age marginal. This uses no splitting of the age filtration.
A projected summand is stable under the pencils on each active
axis. Its rank is separately affine in the corresponding positive
widths by \cite[Theorem~8.7]{OA}. It lies between zero and a
constant times the product of the widths on the whole positive
orthant. In each width the constant term therefore vanishes.
After division by the multiplier the masses are independent
of those widths. The measures in the boxes agree on overlaps
and give a measure on the raw variables with $(t,u)$ marginal
$dt\,du$.

Each local evaluation $\omega$ selects a place above $p$ in
every finite coefficient field, compatibly under enlargement
\cite[Theorem~6.66 and \S9.5]{OA} (\oalines{44884}{44890}{902}{903}).
The same evaluation is used
for the ordinary horizontal curves and the finite quotient.
Restriction of evaluations along a strong extension preserves
probability. Thus the rotations from all the single type
calculations may be used on this common evaluation space.
At each evaluation we work in the quotient by the objects of
evaluated length zero, as in \cite[Proposition~9.30]{OA}.
On an interval of any allowed duration multiply the intertwining
identities of \cite[Proposition~9.30]{OA} and
Proposition~\ref{prop:colours}. For rectangles this gives
\[
        (t,(q_i)_i,a)\longmapsto
          (t+n\log p,(q_i h_{ip}^{\,n})_i,a f_p^{\,n}).
\]
For each fixed evaluation approximate a Borel event by the
rectangle algebra in the sum of the source measure and the
target measure pulled back by this translation. This proves
the identity for all Borel events without requiring invariance
of the joint measure under the translation.

\medskip
\noindent\emph{Calibration on further summands.}
We record why the mixed entry for a single type survives a
refinement of its phase partition. In a paired cut for type $i$
use an active vertical variable $y$, a new horizontal variable
$z_0$ and a list of trials omitting that pair. In the notation
of \cite[(9.30)]{OA} write $\nu=e^t$, $s_i=\sqrt{\nu}\,q_i$ and
$D_0=(e-\lambda_0 u)_+/\nu$, where $\lambda_0$ is the slope of
the cone. Work in the open range of \cite[Lemma~9.10]{OA}.
Normalize the Hermitian form by the ambient multiplier at unit
widths on the pair. Write $\lambda_*$ for the measure on the
raw variables.

For a joint summand $W$ over a cell, the generating rectangles
split under its projection. The projection commutes with the
packet partitions of the pair, by the argument above and the
omission of the active axis. By \cite[Lemma~9.10]{OA} the
normalized rank on that summand at widths $a_0,c$ is
$\int_W D_0(c+\nu a_0)\,d\lambda_*$. In particular
$H_W(z_0,z_0)=\int_W D_0\,d\lambda_*$. The forms add over a finite
partition and are positive semidefinite by
\cite[Corollary~8.14]{OA}. On the fixed cell take a part $A$ cut out by a Borel condition
on $(t,q_i)$, small enough that some $s_0$ is within $\varepsilon$
of every value of $s_i$ there. By \cite[Proposition~9.29]{OA}, for
$W\subseteq A$ we have
\[
  H_W(y-s_0z_0,y-s_0z_0)
  \le H_A(y-s_0z_0,y-s_0z_0)
  =\int_A |s_i-s_0|^2D_0\,d\lambda_* .
\]
Cauchy--Schwarz and the diagonal formula bound
$\left|H_W(y,z_0)-\int_W s_iD_0\,d\lambda_*\right|$ by
$2\varepsilon\int_A D_0\,d\lambda_*$. Intersect an arbitrary
joint summand with a finite partition into such parts $A$, sum
and let $\varepsilon$ tend to zero. This recovers the mixed entry
on the summand without inferring a joint conditional expectation
from one marginal.

\medskip
\noindent\emph{CM coordinates.}
In each type we use the rotation obtained from the graph of
the $p$th power Frobenius $\pi_p$ on the special fibre, as in
\cite[Proposition~9.23]{OA}. This gives the asserted real part.
In a CM type use the tangent space embedding
$\iota_j:K_j\hookrightarrow\C$ of \cite[\S8.2]{OA}.
The proof of that proposition (\oalines{44939}{44955}{905}{906}) gives
\begin{equation}\label{eq:split-cm-distance}
  |\sqrt p\,h_{r+j,p}-\iota_j(\alpha)|^2
           =\deg(\pi_p-\widetilde\alpha)\qquad (\alpha\in K_j),
\end{equation}
with specialization at the place selected by $\omega$. At a
split prime $\pi_p$ belongs to the specialized quadratic field,
as it centralizes that field. Taking $\widetilde\alpha=\pi_p$
fixes the order of the two conjugate eigenvalues. At an inert
prime the rotation belongs to $\mathbb T\mathbf j$. Hence
$\eta(h_{r+j,p})=\epsilon_j(f_p)$.

The raw quaternion $q_{r+j}$ may lie in more than one coset
of $\Pin(2)$. Choose a Borel representative $r(c)$ of each
left coset $c$ and put
\[
  z_j=r(q_{r+j}\Pin(2))^{-1}q_{r+j}.
\]
The coset is fixed under every crossing. This change therefore
leaves the right rotations unchanged. For a single coordinate
we may now use \cite[Lemma~9.39 and Proposition~9.40]{OA} with
all other types held fixed. The first supplies the bound for
coset projections used below. The second gives precisely the
individual translated prime laws in part~\ref{item:cross},
also for the non-CM types. In this use of Proposition~9.40
only the single coordinate projections, their separation and
their rotations enter.

There is still a possible mismatch between the component of
$z_j$ and the colour $a$. Keep $a$ fixed and put
\[
    d_j=\mathbf1_{\{\eta(z_j)\ne\epsilon_j(a)\}},\qquad
    y_j=\mathbf j^{\,d_j}z_j,\qquad x_i=q_i\quad(1\le i\le r).
\]
The two signs in the definition of $d_j$ are multiplied by
the same $\epsilon_j(f_p)^n$ in a crossing. Thus $d_j$ is
unchanged and $y_j$ goes to $y_j h_{r+j,p}^{\,n}$.
This works even if the mismatch vector does not occur as a
tuple of signs in $\Sigma$. The new coordinates take values
in \eqref{eq:common-phase-group}. We use inverse images of
Borel sets for their projections, and push forward $\lambda_*$
to obtain $\lambda$. This proves \eqref{eq:simultaneous-crossing}.
The preceding calibration concerned the raw coordinates.
The assertions on the new coordinates need only transport,
specialization and the following level estimate.

\medskip
\noindent\emph{Costs after the change of coordinates.}
Within our box the upper sets used below are subgraphs in
age. Their cuts are obtained first for simple profiles by the
common projections and age prefixes, then by taking limits in
rank distance as in \cite[Definitions~9.31--9.34]{OA}.
Intersections and unions correspond to meets and joins.
At width $H\ell$ the cost $c_B$ is nonnegative and submodular
by \cite[Definition~9.36 and the proof of Lemma~9.35]{OA}.
In particular either a meet or a join costs at most the sum
of the costs of its two inputs.

For every raw coordinate the integral in
\eqref{eq:projector-layer} with $A=\Sigma$ follows from
\cite[(9.35)]{OA}, first for $\delta=1$, then by replacing
$v$ by $v/\delta$ and rescaling the level. The same estimate
holds with $z_j$ in place of $q_{r+j}$ by the argument following
\cite[Lemma~9.39]{OA} (\oalines{45400}{45408}{922}{922}). More explicitly,
the indicators of
Borel sets of cosets have cost $O(NH)$ by the integral
splitting and the cost of the whole box. A covector rotated
by the inverse representative can be written as a Borel
convex combination of the vertices of a fixed cube of
covectors. Multiplication by the nonnegative weights of this
combination preserves the integrated bound by the level
argument of \cite[\S9.8]{OA}. The sum of the weights is one,
so the age term is unchanged. All these one-coordinate cuts
give exactly the same subobjects when pulled back to our
joint partition, by the direct decomposition and passage
to the rank limit.

Each component of $z_j$ has cost $O(NH)$. Indeed write the
quaternion in the basis $1,\mathbf i,\mathbf j,\mathbf i\mathbf j$.
On $\mathbb T$ the maximum of the absolute values of its
first two coordinates is at least $1/\sqrt2$, and on the
other component both vanish. Multiply this maximum by three
and subtract $\tau$. At every level in $(0,1)$ its strict
upper set is the first component. The integrated bound follows
by taking the maximum of four signed coordinate tests with
the same age term. The last two coordinates treat the other
component. Each colour also has cost $O(NH)$ by
\eqref{eq:colour-cost}.

Partition by colour and, for a CM coordinate, by the component
of $z_j$. On each piece $\mathbf1_A(a)v(g_i)$ is zero or a
fixed real linear form on the corresponding $q_i$ or $z_j$,
since left multiplication by $\mathbf j$ is real linear.
Intersect the relevant strict upper set with that piece and
take the union over the finite partition. Nonnegativity and
submodularity bound the integral by the sum of the preceding
integrals plus $|J|$ times the sum of the costs of the pieces.
This proves~\eqref{eq:projector-layer}.
\end{proof}

\section{Joint distribution and interpolation}\label{sec:distribution}

In this section the curves of Proposition~\ref{prop:projectors} are
pairwise geometrically nonisogenous. In particular the CM fields $K_j$
are distinct: lattices in the same imaginary quadratic field become
commensurable after a complex homothety. Fix the finite extension $F$
as there and let $dg$ be Haar probability on the group $K$ of
\eqref{eq:common-phase-group}. Write $\mathcal P$ for the cofinite
set of retained primes. All ranks, degrees and lengths of restriction
objects in the next two sections are divided by the common multiplier.
Consider the measures
\[
   \mathcal M=\sum_{p\in\mathcal P}\frac{\log p}{p}
      \delta_{\log p}\otimes\operatorname{law}_{\mathbb P_p}(k_p),
   \qquad
   \mathcal M_Y=\big((t,g)\mapsto(t-Y,g)\big)_*\mathcal M .
\]
More explicitly, the second measure is the translate of the first
by $(-Y,1)$. The prime number theorem and partial summation give a
uniform bound for the mass of unit strips. The first marginal of
$\mathcal M_Y$ tends vaguely to Lebesgue measure as $Y\to+\infty$.

A \emph{profile} $P$ is a bounded nonnegative Borel function of
compact support on $\R\times K$. It specifies a thickness at each
frequency and phase. Write $K_w(P)$ for the generic kernel after
imposing these conditions on the source of width $w$, and put
\[
 m_\lambda(P)=\lambda\{(t,g,u):0\le u<P(t,g)\},
 \qquad m(P)=\int P(t,g)\,dt\,dg .
\]
At present there is no reason to identify the two masses.

\begin{theorem}\label{thm:compact}
For the simultaneous system constructed above,
\begin{equation}\label{eq:jointlaw}
  \mathcal M_Y\ \longrightarrow\ dt\,dg,\qquad
  d\lambda=dt\,dg\,du,\qquad
  |K_w(P)|=(w-m(P))_+.
\end{equation}
The convergence in the first assertion is vague, and the last
assertion holds for every profile and every $w\ge0$.
\end{theorem}

\subsection{Costs and separation before independence}
In a box $B=(I,H)$ the dual cut of a simple profile $P\le H$
is the sum, over a common phase partition, of the indicated age
prefixes. Here and below the partition may depend on $t$.
The compatibility of the projections with the age filtration
identifies join and meet with maximum and minimum. Rank distance
is the $\lambda$-measure of the symmetric difference of the strict
subgraphs. For a general profile take the limit of increasing
dyadic approximations. This construction uses only strict subgraphs,
so no assumption about the mass of the graph of $P$ is needed.
By Proposition~\ref{prop:projectors} the same construction works
on local intervals and commutes with specialization.
Pulling back the primal kernels along evaluation, and intersecting
over finitely many boxes with disjoint bands, defines $K_w(P)$.
This is independent of subdivision by the restriction rules.
For $Q\ge P$ one has
\begin{equation}\label{eq:loss}
 0\le |K_w(P)|-|K_w(Q)|\le m_\lambda(Q)-m_\lambda(P).
\end{equation}
Indeed the additional rank lost is bounded by the length of the
additional quotient in the slots. A finite union of disjoint full
bands of total mass at least $w$ kills the kernel, by the maximal
rank rule.

We call a profile regular when its slot kernel is rational.
This can be checked after pullback along a generically surjective
integral restriction and is invariant under the radix isogenies.
Thus the definition is independent of the enclosing box, subdivision
and scalar width, as in \cite[\S9.8]{OA}.
For a profile on one band the slot cost, denoted $C_w(P)$,
is the cost of its dual cut. For regular $P$,
\begin{equation}\label{eq:affine}
 C_w(P)=w M_\lambda(P)+\xi(P),\qquad
 M_\lambda(P)=\int_{u<P(t,g)} e^t\,d\lambda(t,g,u).
\end{equation}
The value of $\xi$ is independent of the enclosing box on this
band. To see this, the cut splits over subbands and is invariant
under changes of scalar width. Hence the slope formula of
\cite[Lemma~6.55]{OA} gives the displayed coefficient. At large
width evaluation onto the full box is generically surjective.
The loss for its further saturated quotient lies between zero and
the full loss, which tends to zero by \eqref{eq:fullness}. Thus
$\xi(P)=\lim_{w\to\infty}(-d(K_w(P))-wM_\lambda(P))$ as in
\cite[(9.33)]{OA}. In particular we can compute the cost of
a restriction to a subband at the width of the larger box.
The rule for a quotient with finite cost and the closedness of
regular profiles under finite maxima and minima follow from the
saturation and degree rules. Here finite cost refers to the slot,
not to a possibly zero generic kernel at small width.

\begin{lemma}\label{lem:separation}
For a compact $A\subset O\subset K$, with $O$ open, and a band
$I$ of fixed sufficiently small length $\ell$, there is a regular
lower semicontinuous profile $P$ with
\[
 H\one_{I\times A}\le P\le H\one_{I\times O},\qquad
 C_{H\ell}(P)\ll_{A,O,\ell} e^{\inf I}H^2.
\]
The implied constant is independent of $H$ and the position of $I$.
\end{lemma}
\begin{proof}
Write $\tau=u/H$, $N=e^{\inf I}$. Use real affine functions of a
single quaternion coordinate and functions on the finite coordinate.
These functions separate any two points in $K$, and we may prescribe
their values at the two points. For each such function $b$ the cost
$c_B$ per unit of slot rank of $\{b-\tau>s\}$ has integral
$O(NH)$ over any fixed bounded range of levels. This is
\eqref{eq:projector-layer} for a quaternion coordinate. For a finite
coordinate the event is a finite union of intersections of a colour
with an age prefix, so the assertion follows from
\eqref{eq:colour-cost}, \eqref{eq:slot-up} and submodularity at
width $H\ell$. Indeed the cost of a prefix is given by the
corresponding smaller box at this same width. By nonnegativity and
submodularity the integral estimate passes to any fixed finite
maxima and minima of the functions, keeping the same $-\tau$.

For each $a\in A$ and $b\notin O$ separate their neighbourhoods by
such a function, taking values greater than $2$ near $a$ and negative
near $b$. Take a finite minimum for each fixed $a$ and then a finite
maximum covering $A$. The resulting continuous function $\varphi$
exceeds $2$ on $A$ and is negative outside $O$. If either compact
set is empty the conclusion is immediate. Choose $0<s<1$ for which
the cost per unit rank is $O(NH)$. The profile
$H\one_I\min(1,(\varphi-s)_+)$ has exactly this strict subgraph
inside the box, up to the null top face. Multiplying by $H\ell$
proves the assertion.
\end{proof}

For continuous $P$ define
\[
 D_P(Y,g)=\int P(Y-t,gh^{-1})\,d\mathcal M(t,h).
\]
The following form of the distant interval estimate is the step
where an arithmetic comparison enforces a restriction on the joint
distribution.

\begin{lemma}\label{lem:excess}
Fix a continuous profile $P$, $w>0$, a point $g\in K$
and $\epsilon>0$. There are $\ell>0$, a closed neighbourhood $V$
of $g$ and $\eta(b)\to0$ as $b\downarrow0$ with the following
property. Whenever $Y$ is sufficiently large and
$D_P(Y,g)>w+\epsilon$, adjoining to $P$ by maximum the condition
$b\one_{(Y,Y+\ell)\times V}$ costs at most
$b\eta(b)+O(e^{-Y})$ in the rank of $K_w(P)$. The choices are
uniform in such $Y$.
\end{lemma}
\begin{proof}
We verify the hypotheses and the comparison of
\cite[Lemma~9.37]{OA} for the common projections.
Fix a small $\delta>0$. By Lemma~\ref{lem:separation} and compactness
we can choose a regular $\widetilde P$ between $(P-\delta)_+$ and
$P$. To do this, cover $\{P\ge\delta\}$ by finitely many short
rectangles on which the oscillation is less than $\delta/2$,
using slightly smaller closed phase neighbourhoods and constant
heights just below the infima, and take the maximum. Regularity on
several bands is understood after subdivision.
It suffices to estimate the rank lost from $K_w(\widetilde P)$,
which contains $K_w(P)$.

Use the separating profile on the distant band with height $b$,
equal to $b$ on $V$ and supported in a slightly larger phase
neighbourhood $O$ in the sense that it vanishes off $O$.
Let $a$ be the rank of the saturated image of $K_w(\widetilde P)$
in the corresponding slot quotient. By uniform continuity, for
$\ell$ and $O$ sufficiently small the available thickness on the
band translated back by $\log p$ at phases in $O k_p^{-1}$ is
at least $P(Y-\log p,gk_p^{-1})-2\delta$. Equation
\eqref{eq:simultaneous-crossing} and \eqref{eq:duration} make
the local map zero through duration
\[
 e^Y\frac{\log p}{p}
       \big(P(Y-\log p,gk_p^{-1})-2\delta-b\big)_+ .
\]
For a fixed prime use an interval long enough for all evaluations.
Projection to the terminal interval of the indicated duration
shows that the cokernel in the saturated image has evaluated length
at least $a$ times this duration. The weights on the translated
support of $P$ have bounded sum. Thus, first taking $\delta$ and
then $b$ small, the degree of the image is at least
\[
            -O(1)+a e^Y(w+\epsilon/2).
\]
Here the fixed source has bounded degree and its kernel is a cut
of a neutral bundle. All constants are uniform in $Y$.

At width $\ell b$ the whole quotient has degree $O(e^Y b^2)$ by
Lemma~\ref{lem:separation}. Every further quotient has nonnegative
degree at this width. Transport the image cut by a fixed good radix
from width $\ell b$ to $w$. The upper depth estimate bounds the
increase by $a e^{Y+\ell}(w+O(b))$. Comparing, we get
\[
 a\big(w+\epsilon/2-e^\ell(w+O(b))\big)
                  \le O(b^2)+O(e^{-Y}).
\]
Choose $\ell$ sufficiently small and then $b$ small enough that
the coefficient on the left is at least $\epsilon/4$.
The asserted loss is at most $a$.
\end{proof}

\subsection{The support of a translated limit}
For a vague limit $\mu$ of $\mathcal M_Y$ as $Y\to+\infty$, put
\[
 S_\mu=\{k\in K:(0,k)\in\supp\mu\},\qquad
 J=\overline{\langle S_\mu\rangle}.
\]

\begin{lemma}\label{lem:generate}
For every such limit we have $J=K$.
\end{lemma}
\begin{proof}
Under any coordinate projection the image of $S_\mu$ is exactly the
fibre at zero of the support of the projected measure. In fact the
projection is proper on bounded closed strips, so the image of the
support is closed there. By Proposition~\ref{prop:projectors},
$J$ maps onto every $\SU(2)$ and every $\Pin(2)$.
For a conjugacy class $C$ in $\Sigma$, Chebotarev's theorem and
partial summation give
\[
 \sum_{\substack{e^Y a<p\le e^Y b,\ p\in\mathcal P\\
                   \Frob_p\in C}}\frac{\log p}{p}
 \ \longrightarrow\ \frac{|C|}{|\Sigma|}\log(b/a)
 \qquad(0<a<b).
\]
Hence the projection of $S_\mu$ meets every conjugacy class.
A subgroup of a finite group with this property is the whole group:
every element would fix a coset, and the mean number of fixed cosets
is one by transitivity. The identity would fix more than one coset
if the subgroup were proper. Thus $J$ maps onto $\Sigma$.

For each pair $i\ne j$ of non-CM indices we claim that
\begin{equation}\label{eq:distinguish}
      (\Re x_i)^2\ne(\Re x_j)^2
      \quad\text{at some } (x,y,a)\in S_\mu .
\end{equation}
The weight two newforms attached by modularity \cite{BCDT} to these curves have
trivial central character. A Dirichlet twist between them would
have square one by the central characters. The corresponding
quadratic twist of one curve would be isogenous to the other by
the isogeny theorem \cite{Faltings}, contrary to the hypothesis.
Apply \cite[Theorem~1.2]{Thorner} to two closed angle intervals
with positive semicircle mass whose squared cosines are separated.
Partial summation on the same fixed ratio intervals gives positive
limiting mass for this constraint on every open strip about zero.
One can use continuous nonnegative minorants supported in the
chosen angle intervals. The real parts are independent of the
evaluation, so compactness proves \eqref{eq:distinguish}.

Consider the image of $J$ in $\SO(3)^r$, quotienting each
$\SU(2)$ by its centre. A closed subgroup surjecting onto each
factor is either the whole product or has two coordinates related
by an automorphism. Indeed $\SO(3)$ has no proper nontrivial closed
normal subgroup: its Lie algebra is simple and a discrete normal
subgroup of a connected group is central. Induct on the number of
factors. If the first $r-1$ projections together are surjective,
the kernel of this projection in the last factor is either full or
trivial. In the latter case the subgroup is the graph of a continuous
surjection from the preceding product. The factor images are commuting
normal subgroups, so one maps isomorphically and the rest trivially.
A continuous automorphism of $\SO(3)$ preserves rotation angle up
to sign, by restricting to a maximal circle. It thus preserves
$(\Re x)^2=(1+\cos\theta)/2$ for a lift of a rotation of angle
$\theta$. This contradicts \eqref{eq:distinguish}. The projection
onto $\SU(2)^r$ is now closed of finite index, hence full.

Let $J_0=\ker(J\to\Sigma)$. Its image in $\SU(2)^r$ and its
images in the individual CM circles are full, by finite index and
connectedness. Commutators in $J_0$ kill the circle components and
give the full $\SU(2)^r$: every unit quaternion is conjugate to
$e^{it}=[e^{it/2},\mathbf j]$. We are left with a subgroup
$A\subseteq\T^b$ mapping onto each circle. Conjugation by lifts
of $\sigma\in\Sigma$ sends $z\in A$ to
$(z_j^{\epsilon_j(\sigma)})_j$. Raise these images to the powers
$\epsilon_i(\sigma)$ and multiply over $\sigma$. Orthogonality of
the distinct quadratic characters gives the element supported on
coordinate $i$ with value $z_i^{|\Sigma|}$. These powers cover
the circle. Thus $J_0$ is the full kernel in
\eqref{eq:common-phase-group}, proving the claim.
\end{proof}

\subsection{Propagation along a common set of gaps}

\begin{proof}[Proof of Theorem~\ref{thm:compact}]
Suppose for a continuous profile $P$ and $g_0\in K$ that
\begin{equation}\label{eq:excess-start}
           \limsup_{Y\to\infty}D_P(Y,g_0)>w>0 .
\end{equation}
Choose $Y_i$ increasing with gaps tending to infinity and
$D_P(Y_i,g_0)>w+2\epsilon$ throughout. We can arrange, with a
single limit $\mu$, that
\begin{equation}\label{eq:ramsey}
        \mathcal M_{Y_j-Y_i}\longrightarrow\mu
              \qquad(i\to\infty,\ j>i\ \text{arbitrary}).
\end{equation}
The translated measures have compact metrizable closure in the vague
topology, by the unit strip bound and compact exhaustion. For each
$n$ cover this closure by finitely many sets of diameter below $1/n$.
Colour a pair $i<j$ by the first such set containing its gap measure.
Take nested infinite homogeneous subsequences by the infinite Ramsey
theorem for pairs, then a diagonal subsequence. For completeness the
homogeneous subsequence is obtained by repeatedly retaining an infinite
set joined in a single colour to the next chosen index, then restricting
the chosen indices to an infinite subsequence with the same colour.
The resulting tails are Cauchy uniformly over all pairs. Their gaps
go to infinity, so Lemma~\ref{lem:generate} applies to $\mu$.

Put $S_0=S_\mu$ and, for a continuous profile $Q$, set
\[
       U(Q)=\{g:\liminf_i D_Q(Y_i,g)>w\}.
\]
This is open because the translates are equicontinuous in $g$, by
uniform continuity and the unit strip bound. The same reasoning gives
a common modulus in $Y$. We claim that for each compact $A\subset U(Q)$
and $\delta>0$ there is a continuous $Q'\ge Q$ with
\begin{equation}\label{eq:propagate}
 |K_w(Q')|\ge |K_w(Q)|-\delta,\qquad
                         A\cup AS_0\subset U(Q').
\end{equation}
Fix $(a,s)\in A\times S_0$. There is a positive margin above $w$
at $a$ for all sufficiently late $Y_i$. Use half this margin in
Lemma~\ref{lem:excess}. Shift the left endpoint of its band a small
fixed distance to the left of $Y_i$, less than half the band length
and small enough to retain that half margin. This puts $Y_i$ in
the interior. Choose a continuous bump $0\le B_a\le1$, supported
in the interior of the permitted rectangle relative to $Y_i$ and
equal to one near $(0,a)$.

At $g=as$ the function $B_a(-v,gh^{-1})$ equals one near $(0,s)$.
By \eqref{eq:ramsey}, on an open neighbourhood $V_{a,s}$ of $as$,
\[
       \int B_a(-v,gh^{-1})\,d\mathcal M_{Y_j-Y_i}(v,h)
                  \ge c_{a,s}>0\qquad(j>i\ge i_0).
\]
Indeed a common nonnegative continuous minorant can be supported in
that neighbourhood of $(0,s)$ and taken positive there.
Cover $AS_0$ by finitely many of the $V_{a,s}$. For each chosen
pair take $\lceil (w+1)/(b c_{a,s})\rceil$ distinct sufficiently
late indices $i$. Adjoin the bumps $bB_a(t-Y_i,g)$ by maximum,
choosing the bands mutually disjoint and disjoint from the support
of $Q$. For $j$ beyond all chosen indices their contributions add,
giving at least $w+1$ on each respective neighbourhood.

Every individual rank loss is estimated \emph{relative to the same
original kernel} $K_w(Q)$. The loss of their intersection is at most
the sum of these losses, by subadditivity of codimension. There are
$O(1/b)$ bumps. First take $b$ sufficiently small to make the sum of
the $o(b)$ terms below $\delta/2$, then choose the indices so late
that the exponential errors also sum to less than $\delta/2$.
This proves \eqref{eq:propagate}.

Choose a compact neighbourhood $A_0$ of $g_0$ in $U(P)$. The
semigroup generated by $S_0$ is dense in $K$: in a compact group,
inverses are limits of nonnegative powers, and
Lemma~\ref{lem:generate} identifies the closed subgroup.
Consequently $A_0(S_0\cup\{1\})^n=K$ for some finite $n$, by compactness
applied to the translates of the interior. Iterating
\eqref{eq:propagate} gives $U(Q)=K$ with arbitrarily small rank loss
from $P$. Equicontinuity and compactness give a uniform positive
margin for every $g$ at all sufficiently late $Y_i$. Finitely many
neighbourhoods from Lemma~\ref{lem:excess} now cover $K$. Use a
common shorter length $\ell$ and impose the full group on
$\lceil w/(\ell b)\rceil$ disjoint bands of thickness $b$ at late
indices. The same sum of errors is arbitrarily small, but full
band interpolation gives rank zero. We have proved
\[
              \eqref{eq:excess-start}\quad\Longrightarrow\quad
                           |K_w(P)|=0.
\]

For each $x\in K$, $P_x(t,g)=P(t,x^{-1}g)$ satisfies
\eqref{eq:excess-start} at $xg_0$. Thus $m_\lambda(P_x)\ge w$ by
\eqref{eq:loss}. Averaging in $x$ uses only the $(t,u)$ marginal
$dt\,du$ and gives $m(P)\ge w$. Letting $w$ tend up to the limsup
proves $\limsup_Y D_P(Y,g)\le m(P)$ for every $g$.
Apply the same bound to $\max_{k\in K}P(t,k)-P(t,g)$ and use the
known first marginal of $\mathcal M_Y$ for the reverse inequality.
Taking $g=1$ and inverting the coordinates gives the first assertion
of \eqref{eq:jointlaw}.

If $m(P)>w$, the implication just proved now gives $m_\lambda(P)\ge w$,
so $m_\lambda(P)\ge m(P)$ for all continuous profiles. Approximate
$b\one_O$ from below for relatively compact open $O\subset\R\times K$.
The measure $\lambda(\,\cdot\,\times[0,b))$ dominates $b\,dt\,dg$
and agrees with it on every bounded full strip. Thus the measures
coincide. Varying $b$ gives the second assertion. Finally
\eqref{eq:loss} applied through the maximum of two profiles gives
continuity of the rank in $L^1(dt\,dg)$. It is zero above mass $w$
by approximation, and at mass $w$ by continuity. For smaller mass,
enlarge to mass $w$ and use \eqref{eq:loss} in both directions,
starting also from the zero profile. This gives the stated rank.
\end{proof}

\section{Prime sums for the joint group}\label{sec:estimates}

Write $d\kappa=dt\,dg$, $R(t,g)=e^t$, $M(P)=\int RP\,d\kappa$.
By Theorem~\ref{thm:compact} these are the measure on frequency and
phase and the first moment of a profile in the arithmetic system.
For a finite dimensional continuous unitary representation $\pi$ of
$K$ put $e(\pi)=\dim\pi^K$ and
\[
 b_\pi(p^j)=\E_p\Tr\pi(k_p^j)-e(\pi).
\]
We average the trace of a power at one evaluation. The same evaluation is used for all the factors of the trace.

\begin{theorem}\label{thm:analytic}
For each fixed $\pi$ and $x\ge2$,
\begin{align}
 \sum_{\substack{p^j\le x\\p\in\mathcal P,\ j\ge1}}
      (\log p)b_\pi(p^j)&\ll \sqrt{x}\log^2(2x),\label{eq:powers}\\
 \sum_{\substack{p\le x\\p\in\mathcal P}} b_\pi(p)
                     &\ll \sqrt{x}\log(2x).\label{eq:prime}
\end{align}
The constants may depend on $\pi$, the system and the omitted
primes. The function defined on $\Re s>1$ by
\begin{equation}\label{eq:eulerexp}
   \exp\left(\sum_{p\in\mathcal P}\sum_{j\ge1}
           \frac{b_\pi(p^j)}{j p^{js}}\right)
\end{equation}
extends holomorphically without zeros to $\Re s>1/2$.
\end{theorem}

It suffices to work on the complement of the invariant subspace.
We write $U$ for this representation, so $\int_K U(g)\,dg=0$.
The proof uses the scalar part of \cite[Lemma~11.13]{OA}.
For the dependence on $g$ we shall work with the integrated cost
of Proposition~\ref{prop:projectors}, without needing the translation
formula for the cost of an arbitrary mixed profile.

\subsection{The degree inequality at equal ranks}
For a sum $Q=\sum_i Q_i$ of regular profiles on finitely many
pairwise disjoint short bands define
\[
 \mathcal R(Q)=\sum_{p\in\mathcal P,\,j\ge1}(\log p)
       \int e^t Q(t,g)\,\E_p Q(t+j\log p,g k_p^j)\,dt\,dg .
\]
For every such $Q$ the sum is finite.

\begin{lemma}\label{lem:degree}
One has
\begin{equation}\label{eq:degree}
          \mathcal R(Q)\le m(Q)M(Q)+\sum_i\xi(Q_i).
\end{equation}
\end{lemma}
\begin{proof}
We give the simultaneous version of \cite[Proposition~9.46]{OA}
with no previous conditions. At width $w=m(Q)$ the map from $T(w)$
to the sum of the indicated slot quotients is generically an
isomorphism by Theorem~\ref{thm:compact}. Its degree loss is the
right side of \eqref{eq:degree}, by \eqref{eq:affine}. It remains
to estimate the local cokernels.

Fix $p$ and one evaluation, and put $L_p=\log p$.
Round the thicknesses down and subdivide the bands into cells
aligned modulo $L_p$. More explicitly, on a representative strip
of length $L_p$ refine the translates of the rounded level sets by
all the relevant powers of $(L_p,k_p)$, as well as a fine
partition in $t$. Translation back gives rows of cells of common
mass $m_0$ in $dt\,dg$. In one row label the cells in increasing
frequency order, with thicknesses $a_i$ and
$\eta_i=L_p\inf_{t\in I_i}e^t$, where $I_i$ are their frequency
intervals. We discard zero thicknesses. In a common large dual slot
let $J_i(t,d)$ denote the packet of cell $i$ at thickness $t$
on the prefix of duration $d$. Its length is $m_0td$.
The compatibility in Proposition~\ref{prop:projectors} gives, for
$i<j$, on every subinterval of duration $d$,
\begin{equation}\label{eq:packet-incl}
 J_i(t,d)\subseteq J_j(t+d/\eta_i,d),\qquad
 J_j(t,d)\subseteq J_i(t+d/\eta_i,d).
\end{equation}
These are the dual crossings \eqref{eq:duration} for the same
evaluation. The phase sets match because their translation uses
the same $k_p$ for the entire row.

Here is the area argument in these coordinates. Write $J_i=J_i(a_i,D)$
for $D\ge\sum_i\eta_i a_i$. We claim that
\begin{equation}\label{eq:overlap}
 \sum_i |J_i|-\left|\sum_i J_i\right|
                    \ge m_0\sum_{i<j}\eta_i a_i a_j.
\end{equation}
Put $s_i=\sum_{j>i}a_j$, $d_i=\sum_{j\le i}\eta_j a_j$.
In the first quadrant take the region under the broken line
\[
      l_i(t)=d_i-\eta_i(t-s_i),\qquad s_i\le t\le s_i+a_i .
\]
The boundary is convex and decreasing, so each segment extended
affinely bounds a triangle contained in the region. For each $i$
use the packets with $0\le t\le a_i$ and $0\le d\le l_i(t)$.
Within $J_i$ their finite joins have lengths approaching
$m_0\int_0^{a_i}l_i(t)\,dt$ from below: partition the duration and
on each step take the prefix reaching its right endpoint at the
allowed thickness there. Strictness for cutting intervals gives
at least the lower sum on the successive duration grades.

The joint length of all the chosen packets is at most $m_0$ times
the area of the original region. Indeed project to the suffix after
duration $v$. Each surviving rectangle maps into the last cell at
thickness at most $t+(d-v)/\eta_i$, bounded by the horizontal
width of the region at height $v$. This uses
\eqref{eq:packet-incl} and also holds for the last cell itself.
The kernel of the next suffix projection over a duration increment
$\Delta v$ has length at most that width times $m_0\Delta v$.
Summing upper sums proves the bound. The difference of the two
area comparisons is
\[
 m_0\sum_i\int_0^{a_i}\big(l_i(t)-l_i(t+s_i)\big)\,dt
       =m_0\sum_i \eta_i a_i s_i .
\]
Enlarging the individual joins to $J_i$ cannot decrease their
defect, proving \eqref{eq:overlap}.

The map to the rounded targets is obtained by a local surjection
from the original targets, so its cokernel length is a lower bound.
On duals, each row map factors through the sum of the packets by
compatibility with evaluation. Its kernel contributes at least
\eqref{eq:overlap}, and the row kernels are in direct sum in the
source of the dual map. For fixed $p$ the duration $D$ can be
chosen uniformly since the number of cells in a row, the thicknesses
and the frequencies are bounded. Let the mesh and rounding errors
tend to zero. Each forward pair contributes once with weight
$L_p e^t$ at the earlier frequency. Equivalently the resulting
integral for shift $jL_p$ is the one defining $\mathcal R$ at
$(p,j)$, before expectation. No measurable choice of subdivisions is needed.
For each evaluation, bounded convergence for finitely many shifts
gives a lower bound for the original cokernel length. This bound is
measurable in the evaluation since $k_p$ is measurable. Integration
over $\Omega_p$ and summation over primes complete the proof.
\end{proof}

\subsection{Mixed tests at two opposite levels}\label{sub:levels}
Fix $0<h<\min(L,\log 2)/2$ sufficiently small. In a band
$I=(T,T+h)$ take $H=4e^{-T/2}$, $N=e^T$, $\tau=u/H$, and
$w_0=hH$. The cost $c_B$ in \eqref{eq:projector-layer} equals
$C_{w_0}/(hH)$ for profile subgraphs. A real function $v(g)$ used
below will be a real or imaginary part of a matrix coefficient of
$U$, of modulus at most one, or its negative or zero.

Every such function is a polynomial in the real coordinates of the
quaternions and the indicators of finite coordinates. Indeed these
polynomials form a unital self-adjoint algebra separating points and
hence are dense in $C(K)$. The translates of each polynomial span a
finite dimensional subspace of this algebra, since left and right
translations are linear in the quaternion coordinates and permute
the finite labels. For an irreducible representation $\sigma$ of dimension $d_\sigma$
and character $\chi_\sigma$, the operator
\[
     f(g)\longmapsto d_\sigma\int_K
           \overline{\chi_\sigma(k)}f(gk)\,dk
\]
therefore preserves the algebra. By Schur orthogonality this is the
projection onto the coefficient space of $\sigma$. Its range is
finite dimensional, so the image of the dense algebra is the whole
range. Apply this to each constituent of $U$.

\begin{lemma}\label{lem:opposite}
For every $I,v$ as above there are two regular profiles $P_{I,v}^\pm$
on $I$, between $0$ and $H$, such that
\begin{equation}\label{eq:meanprofile}
 \frac{P_{I,v}^++P_{I,v}^-}{2}
        =\one_I(t)e^{-t/2}(2+v(g)),\qquad
                   C_{w_0}(P_{I,v}^\pm)\ll_{v,h}1 .
\end{equation}
If the band is partitioned into $n$ subintervals, then for either
profile $P$,
\begin{equation}\label{eq:partition}
                  \sum_{J} C_{w_0}(P\one_J)\ll_{v,h}\log(2n).
\end{equation}
\end{lemma}
\begin{proof}
For a bounded real function $f(t,g)$ consider the property
\begin{equation}\label{eq:layer}
   \int_A c_B\{\pm f-\delta\tau>s\}\,ds\ll NH
\end{equation}
for either sign, every fixed $\delta>0$ and every fixed bounded
interval $A$. We require the sup norm and the implied constants to
be uniform in $T$. All the level sets used here are subgraphs in the
same box. The property holds for the coordinate functions by
\eqref{eq:projector-layer}, and for the finite indicators by
\eqref{eq:colour-cost}. It holds for $e^{-(t-T)/2}$ by the bound
for subbands, since its positive and negative level sets are
intervals. In this assertion we add $-\delta\tau$ using age
prefixes and the following rule for sums.

The integral of the cost of the positive levels of a nonnegative
bounded variable is subadditive on the lattice of variables with
subgraph upper sets \cite[proof of Lemma~9.35]{OA}. For clarity,
for a sum of indicators sort them pointwise by a fixed succession of
maximum and minimum operations. Each comparison does not increase
total cost. The output is the list of level indicators of the sum.
For bounded nonnegative variables use a common step size in their
layer approximations. Averaging the offset of a mesh gives the exact
cost integral. Choose offsets with total approximating cost at most
the sum of the integrals plus an arbitrarily small error. Uniform
convergence, lower semicontinuity and Fatou's lemma give
subadditivity. Convergence of level sets in measure is needed only
away from the countably many atoms. Shifting bounded variables by
constants deals with signed variables and bounded level intervals.
The extra full box costs are $O(NH)$ by \eqref{eq:slot-up}.
Thus \eqref{eq:layer} is stable under fixed linear combinations:
choose signs first and distribute the negative age term among the
summands with positive coefficients. It is also stable under maxima
and minima by submodularity and nonnegativity.

To check the product rule let $|f|\le B_0$ with $B_0>0$. Write
\[
          f^2=2\int_0^{B_0}\big((f-y)_++(-f-y)_+\big)\,dy .
\]
In the Riemann sums use the same age coefficient
$\delta/(4B_0)$ in each term. For instance
$(f-y)_+-a\tau=\max(f-y-a\tau,-a\tau)$, and taking the opposite
sign of the positive part uses a minimum. The constants are uniform
for $0\le y\le B_0$, and the sum of the positive weights is $4B_0$.
Adding a fixed constant $C$ to make each unweighted term nonnegative
shifts the sum by $4B_0 C$, independently of the mesh.
The integral argument and Fatou's lemma give \eqref{eq:layer}
for $f^2$. Polarization gives it for products.
Apply the result to
\[
                f(t,g)=\tfrac14 e^{-(t-T)/2}(2+v(g)).
\]
Its values stay in a fixed compact subinterval of $(0,1)$. Take
$\eta>0$ smaller than the distance to the endpoints. Integrating
the sum of the costs of $\{f-\tau>s\}$ and $\{f-\tau>-s\}$
over $0<s<\eta$ gives a bound $O(NH)$. At a common level $s$
both costs are $O(NH)$. Take $P_{I,v}^\pm=H\one_I(f\pm s)$.
Their strict subgraphs are precisely these two events. Since
$hNH^2=16h$, this proves \eqref{eq:meanprofile}.

For \eqref{eq:partition} abbreviate $C_{w_0}$ to $C$ and write
$B'=H\one_I$. Submodularity gives
\[
    \sum_J C(P\one_J)-C(P)
            \le \sum_J C(B'\one_J)-C(B').
\]
In fact replacing one piece $P_J$ by the larger $B'_J$ increases
the expression: apply submodularity to $P_J+W$ and $B'_J$, where
$W$ is the sum of the other pieces. All costs in this comparison
are nonnegative. Equations \eqref{eq:slot-up} and \eqref{eq:affine}
bound $C(B'\one_J)$ by a constant times
$|J|(h+\log(2/|J|))$. Summing and using concavity proves the claim.
\end{proof}

\subsection{A modulated upper bound}

For $l=j\log p$, $p\in\mathcal P$, put
$c_l=p^{-j/2}(\log p)\E_p\Tr U(k_p^j)$. Define
\[
       B_\alpha(X)=\sum_{0<l<X}c_l e^{-i\alpha l}(X-l).
\]
We claim that
\begin{equation}\label{eq:modulated}
             \Re B_\alpha(X)\le C_U X\log(2+|\alpha|)
                         \qquad (X\ge1,\ \alpha\in\R).
\end{equation}
Only an upper bound is asserted.

Cover $(0,X)$ by consecutive intervals of length $h$, truncating
the last. Divide each into $O_h(1+|\alpha|)$ pieces of length at
most $1/|\alpha|$ when $\alpha\ne0$. We first allow one further
cut in each piece. On each resulting piece choose one of
$0,\pm\Re U_{ab},\pm\Im U_{ab}$, for fixed indices $a,b$.
Denote the resulting function by $A(t,g)$. We show
\begin{equation}\label{eq:cross-test}
 \sum_{p\in\mathcal P,\,j\ge1}\frac{\log p}{p^{j/2}}
 \int_0^{(X-l)_+}\!\int_K
 A(t,g)\,\E_p A(t+l,gk_p^j)\,dg\,dt
              \ \le\ C_U X\log(2+|\alpha|).
\end{equation}
Here and in this sum $l=j\log p$.

For each complete interval of length $h$ select both profiles of
Lemma~\ref{lem:opposite} for each of the finitely many functions.
Include the endpoint of the last truncated interval in its partition
of a full interval. Independently on each full interval choose a
fair sign, and on each piece take the restriction of the profile
corresponding to its function and that sign. Put zero past $X$ and
denote the resulting random profile by $Q$. By
\eqref{eq:partition} the sum over its pieces of $\xi$ is at most
$O_U(X\log(2+|\alpha|))$. Indeed each $\xi$ is bounded above by the
cost at the full box width, and we may sum these nonnegative costs
over all choices in the finite list.

Take the expectation of \eqref{eq:degree}, using the individual
pieces as bands. Every shift $l\ge\log 2$ crosses distinct full
intervals, so the expected left hand side equals $\mathcal R(P)$
for
\[
                  P=\one_{(0,X)}e^{-t/2}(2+A).
\]
On the right we obtain $m(P)M(P)$ up to $O_U(X)$: the terms on
distinct intervals factor, and on a single one the mass is
$O_h(e^{-T/2})$ and the first moment $O_h(e^{T/2})$ for left
endpoint $T$. This use of expectation avoids any passage from an
integrated cost estimate to a prescribed level.

The linear terms in $A$ vanish by Haar invariance. To evaluate
the constant part put $f=2\one_{(0,X)}$ and write
\[
 D_0(dt)=\cosh(t/2)\,dt
 -\tfrac12\sum_{p\in\mathcal P,\,j\ge1}
     (\log p)p^{-j/2}\big(\delta_{j\log p}+\delta_{-j\log p}\big).
\]
Then $m(P)M(P)$ is $\iint f(t)f(y)\cosh((t-y)/2)\,dt\,dy$.
The constant part of $\mathcal R(P)-m(P)M(P)$ is
$-\iint f(t)f(t+v)\,dt\,D_0(dv)$, bounded in absolute value
by $O(X)$ by \cite[Lemma~11.13, (11.8)]{OA}. Deleting finitely
many primes changes the measure by finite total variation.
The quadratic term is the left hand side of \eqref{eq:cross-test}.
This proves that inequality.

It remains to realize the oscillation without paying for a mesh that
increases as the accuracy improves. Work separately with the real and
imaginary parts of $e^{-i\alpha t}U_{ab}(g)$. Each is of the form
$d_1(t)u(g)+d_2(t)v(g)$, with $u=\Re U_{ab}$, $v=\Im U_{ab}$
and signed sine and cosine coefficients. In each initial piece
$(a',b')$ choose one of the following random functions for each
of the two experiments, independently across pieces.
For $i=1,2$ put $v_1=u,v_2=v$.
\begin{itemize}[leftmargin=1.7em]
\item With probability $|d_i(a')|/4$ use
$\operatorname{sgn}(d_i(a'))v_i$ throughout the piece.
\item With probability density $|d_i'(y)|\,dy/4$ choose a single cut
at $y$ and use $\one_{t>y}\operatorname{sgn}(d_i'(y))v_i$.
\item Use zero with the remaining probability.
\end{itemize}
These choices are mutually exclusive. The assigned probabilities
sum to at most $(2+2|\alpha|(b'-a'))/4\le1$. By integration the
mean is exactly $(d_1u+d_2v)/4$. Since the two arguments in the
correlation belong to distinct pieces, we may take expectations in
\eqref{eq:cross-test} by multiplying the means. Add the two experiments
and sum over the matrix entries. The identity
\[
       \sum_{a,b}\overline{U_{ab}(g)}\,U_{ab}(gk)=\Tr U(k)
\]
shows that the resulting left side is $\Re B_\alpha(X)/16$.
This proves \eqref{eq:modulated}.

\subsection{From one side of the estimate to a sharp cutoff}

\begin{proof}[Proof of Theorem~\ref{thm:analytic}]
For $X\ge1$ the finite trigonometric sum
\[
 T_X(\alpha)=2\Re\sum_{0<l<X}(1-l/X)c_l e^{-i\alpha l}
\]
satisfies $T_X(\alpha)\le C_U\log(2+|\alpha|)$. Its frequencies
avoid $(-\log 2,\log 2)$. In the convention
$\widehat f(\alpha)=\int f(t)e^{-i\alpha t}\,dt$ choose a nonnegative
Schwartz function $k\ge1$ on $[-1,1]$ with Fourier transform supported
in this gap. Take the squared modulus of the transform of a smooth
nonnegative bump supported sufficiently close to zero and multiply
by a constant. For every $Y\in\R$,
\[
               \int k(\alpha-Y) T_X(\alpha)\,d\alpha=0.
\]
The weighted positive part is $O_U(\log(2+|Y|))$ by
\eqref{eq:modulated}, so the weighted negative part has the same
bound. In particular
\begin{equation}\label{eq:localLone}
        \int_{Y-1}^{Y+1}|T_X(\alpha)|\,d\alpha
                  \ll_U \log(2+|Y|),
\end{equation}
uniformly in $X$. The frequency gap has supplied the missing side
at the level of integrals.

For $f\in C_c^\infty((0,\infty))$, Fourier inversion gives
\[
 \frac1{2\pi}\int_\R T_X(\alpha)\widehat f(-\alpha)\,d\alpha
        =\sum_{0<l<X}(1-l/X)c_l f(l).
\]
The conjugate terms vanish since $f(-l)=0$. For fixed $f$ only
finitely many terms on the right can occur. Taking $X\to\infty$ and
applying \eqref{eq:localLone} bounds $\left|\sum c_l f(l)\right|$
by
\begin{equation}\label{eq:fourierbound}
        C_U\sum_{n\in\Z}\log(2+|n|)
               \sup_{n\le\alpha\le n+1}|\widehat f(\alpha)|.
\end{equation}

For $m=\lfloor x\rfloor\ge2$ put $Y=\log(m+1/2)$ and
$\delta=1/(10m)$. Choose $f$ equal to $e^{t/2}$ between
$\log 2$ and $Y-\delta$, zero below $(\log 2)/2$ and above
$Y+\delta$, using a fixed smooth lower cutoff and a rescaled smooth
upper cutoff. There is no logarithm of an integer in the upper
transition. The $L^1$ norms of $f,f'$ are $O(\sqrt x)$ and that
of $f'''$ is $O(\sqrt x\,\delta^{-2})$. Integration by parts gives
\[
      |\widehat f(\alpha)|\ll
        \frac{\sqrt x}{1+|\alpha|}(1+\delta|\alpha|)^{-2}.
\]
Splitting \eqref{eq:fourierbound} at $|n|=1/\delta$ gives
$O_U(\sqrt x\log^2(2x))$, and the sum on the left is exactly
the sum in \eqref{eq:powers}. The contribution of $j\ge2$ is
$O_U(\sqrt{x})$ by the Chebyshev bound and boundedness of the
traces. Partial summation gives \eqref{eq:prime}.

Finally, the part with $j=1$ in the exponent of \eqref{eq:eulerexp}
converges locally uniformly on $\Re s>1/2$ by \eqref{eq:prime}
and partial summation. Higher powers converge absolutely and locally
uniformly there. Exponentiating proves the last assertion.
\end{proof}

\subsection{Orders on the boundary}\label{subsec:boundary}

Let $F(s)$ denote \eqref{eq:eulerexp}. In this subsection $F$ is a
function, and $U$ is the complement of the invariants in $\pi$ as
above. The sign of \eqref{eq:modulated} gives more information than
the estimate for a sharp cutoff.

\begin{proposition}\label{prop:boundary}
At every $T\in\R$ the following limits exist and agree:
\begin{equation}\label{eq:order}
 \nu(T)=\lim_{\sigma\downarrow0}\sigma
       \frac{F'}{F}(\tfrac12+\sigma+iT)
       =\lim_{X\to\infty}\frac{-2\Re B_T(X)}{X^2}\ \ge 0 .
\end{equation}
One has $\sum_{|T-Y|\le1}\nu(T)\ll_U\log(2+|Y|)$.
The value $\sigma^{-\nu(T)}F(\tfrac12+\sigma+iT)$ has a finite
limit as $\sigma\downarrow0$, possibly zero. If $F$ has a
meromorphic continuation to a neighborhood of $\tfrac12+iT$,
it is holomorphic there after shrinking the neighborhood, and its
order at that point is $\nu(T)$.
\end{proposition}

\begin{proof}
Partial summation in \eqref{eq:powers} gives
$\sum_{l\le X}c_l e^{-iTl}\ll_U (1+|T|)(1+X)^3$.
Integrating in $X$ bounds $B_T(X)$ by $O_{U,T}((1+X)^4)$.
Consequently
\begin{equation}\label{eq:laplace}
 -\frac{F'}F(\tfrac12+z+iT)
        =z^2\int_0^\infty B_T(X)e^{-zX}\,dX
               \qquad(\Re z>0).
\end{equation}
Indeed termwise integration proves this for $\Re z>1/2$, and both
sides are holomorphic in the asserted domain. Since
\eqref{eq:modulated} also holds for $0<X<1$ on increasing the
constant, taking $z=\sigma>0$ gives
\begin{equation}\label{eq:upper}
 \Re\left(-\frac{F'}F(\tfrac12+\sigma+iT)\right)
                 \le C_U\log(2+|T|).
\end{equation}
This already rules out a pole of order $a>0$ at $\tfrac12+iT$,
which would give $a/\sigma+O(1)$ on the left.

For the assertions without a continuation, choose $A>0$ large
enough that
\[
 G(z)=\frac{F'}F(\tfrac12+z)+A\log(2+z)
\]
has nonnegative real part for $\Re z>0$. For each $Y$ apply the
Herglotz representation to $G(z+iY)$ using the disk coordinate
$(z-1)/(z+1)$. Thus
\begin{equation}\label{eq:herglotz}
 G(z+iY)=i b_Y+\int_{\R\cup\{\infty\}} K_t(z)\,d\mu_Y(t),
 \qquad K_t(z)=\frac{1-itz}{z-it},\qquad K_\infty(z)=z,
\end{equation}
where $b_Y$ is real and $\mu_Y$ is positive of mass
$\Re G(1+iY)\ll_U\log(2+|Y|)$ by absolute convergence.
Indeed, on the disk the Poisson formula on circles of radii tending
to one gives this representation by taking a weak limit of the
boundary measures of fixed mass and then restoring the imaginary
constant. The point corresponding to $t$ is $(it-1)/(it+1)$.

For $0<\sigma\le1$, $|\sigma K_t(\sigma)|\le1$, and its limit
is $\one_{\{0\}}(t)$. Taking $Y=T$ gives the first limit in
\eqref{eq:order}, with value $\mu_T(\{0\})$. More generally
\[
 \Re K_t(\sigma+iu)=\frac{(1+t^2)\sigma}{\sigma^2+(u-t)^2}.
\]
Multiplication by $\sigma$ and dominated convergence for $|u|\le1$
give $\nu(Y+u)=(1+u^2)\mu_Y(\{u\})$. This proves the local sum
bound. After removal of the atom at zero in \eqref{eq:herglotz}
with $Y=T$, the remaining real part is nonnegative. The imaginary
part is integrable along $0<\sigma<1$, since
\[
 \int_0^1|\Im K_t(\sigma)|\,d\sigma
   =\int_0^1\frac{|t|(1-\sigma^2)}{\sigma^2+t^2}\,d\sigma\le\pi/2
\]
for finite $t$. Integration of the logarithmic derivative therefore
gives a limiting argument and a finite or negative infinite limiting
logarithm of the modulus after division by $\sigma^{\nu(T)}$.
The correction $A\log(2+z)$ is regular on this path.

It remains to recover the order from a finite sum. Set
$J_X(u)=|\int_0^X e^{iut}\,dt|^2$. Fourier inversion of the
triangle $(X-|t|)_+$ gives, for $\sigma>0$,
\begin{equation}\label{eq:triangle-boundary}
 -2\Re\sum_{0<l<X}c_l e^{-(\sigma+iT)l}(X-l)
  =\frac1\pi\int_\R J_X(u)\Re\frac{F'}F
                     (\tfrac12+\sigma+i(T+u))\,du .
\end{equation}
To justify inversion, first convolve the triangle with an even
smooth approximate identity of compact support. For fixed $\sigma$
the series for the logarithmic derivative converges by
\eqref{eq:powers}, with partial sums $O_{U,\sigma}(1+|T+u|)$.
Thus one can integrate termwise against the smoothed transform.
For passage to the triangle, $J_X(u)\ll_X(1+u^2)^{-1}$, and the
real part on the right is integrable with this weight by
\eqref{eq:herglotz}. In fact the Poisson convolution of
$(1+u^2)^{-1}$ at height $\sigma$ is
$(1+\sigma)/((1+\sigma)^2+t^2)$.

In \eqref{eq:triangle-boundary} let $\sigma\downarrow0$.
The same convolution bound gives domination for integration
against $\mu_T$. The point at infinity contributes zero in the
limit. Since $J_X(u)\le\min(X^2,4/u^2)$, the logarithmic correction
contributes $O_U(X\log(2+|T|))$ for $X\ge1$. Hence
\[
 -2\Re B_T(X)=\int_{\R}(1+t^2)J_X(t)\,d\mu_T(t)
                               +O_U(X\log(2+|T|)).
\]
Divide by $X^2$ and use dominated convergence. Only the atom at zero
survives, as required.
\end{proof}

\begin{corollary}\label{cor:reflection}
Let $F$ and $F^\vee$ be the functions in \eqref{eq:eulerexp} for
a representation and its dual. Suppose $\Lambda=A F$ and
$\Lambda^\vee=A^\vee F^\vee$ on $\Re s>1$, where $A,A^\vee$
are holomorphic and nonzero on a neighborhood of $\Re s\ge1/2$.
If both completed functions are meromorphic on $\C$ and
\[
        \Lambda(s)=\epsilon(s)\Lambda^\vee(1-s)
\]
with $\epsilon$ entire and nowhere zero, both are entire, and
all their zeros lie on $\Re s=1/2$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:analytic} gives holomorphy and nonvanishing on the
open right half-plane. Reflection gives the same conclusion on the
open left half-plane, and \eqref{eq:upper} excludes poles on the
line itself. At each point of the line the multiplicity is given by
\eqref{eq:order}.
\end{proof}

\section{Frobenius classes and change of field}\label{sec:arithmetic}

We identify the local arithmetic information carried by the joint
group. This also specifies which conjugacy class is used when a CM
coordinate is split. We retain the notation $\mathcal E_i$ for all the
curves together.

\subsection{The conjugacy class at a rational prime}
Put $C_i=\End^0(\mathcal E_{i,\Qbar})$, where the superscript zero
indicates rational coefficients. Thus $C_i$ is $\Q$ or one of the
imaginary quadratic fields $K_j$. Write $V_i=\C^2$ for the defining
representation of the $i$th compact factor, with scalar action in the
first case and with
\[
          c\longmapsto
       \diag\bigl(\iota_j(c),\overline{\iota_j(c)}\bigr)
\]
in the second. Here $\iota_j$ is the embedding in
\eqref{eq:split-cm-distance}. In these coordinates
$\mathbf j$ exchanges the two lines and has square $-1$.

\begin{lemma}\label{lem:local}
At $p\in\mathcal P$ the conjugacy class of $k_p$ in $K$ is
independent of the evaluation. Fix a place above $p$ selected by
the evaluation and use arithmetic Frobenius on the covariant
rational Tate modules. For $p\ne\ell$ the Frobenius matrices
divided by $\sqrt p$ are simultaneously conjugate, by changes
of basis respecting $C_i$, to the corresponding $h_{ip}$ after
extension of coefficients.
\end{lemma}
\begin{proof}
Choose compatible realizations of algebraic numbers in $\C$ and
$\overline{\Q}_\ell$. The matrices $h_{ip}$ may first be conjugated
by the connected kernel
\[
      H=\ker(K\to\Sigma)=\SU(2)^r\times\T^b
\]
to have algebraic entries. Diagonalize the non-CM coordinates,
and in each inert CM coordinate conjugate a point of
$\T\mathbf j$ to $\mathbf j$ by a circle element. Split coordinates
are algebraic by \eqref{eq:split-cm-distance}.

At a non-CM coordinate equality of trace and determinant suffices,
since the roots of $X^2-a_{i,p}X+p$ are distinct. In a CM
coordinate the two eigenspaces for $C_i$ are lines, as follows
also from the complex lattice description of the Tate module.
All CM endomorphisms are defined over $C_i$: the tangent action
identifies the Galois action with that on the embedded field.
At a split prime the Frobenius endomorphism on the reduction
centralizes the specialized field. Its centralizer there is that
field, by the classification of endomorphism algebras of elliptic
curves. Write the Frobenius as $\widetilde\alpha$. The distance
identity \eqref{eq:split-cm-distance} gives $\sqrt p\, h_{ip}
=\iota_j(\alpha)$ in the circle coordinate. Specialization of
the covariant Tate module identifies arithmetic Frobenius with
this endomorphism. Thus the eigenvalues have the required order
on the two lines. At an inert prime the normalized matrix is
antidiagonal of determinant one, and all such matrices are
conjugate by diagonal matrices over an algebraic closure.

Replacing the place by its translate under $\sigma\in\Sigma$
conjugates $f_p$ by $\sigma$ and applies $\sigma$ to each split CM
eigenvalue in the CM field. In $K$ lift $\sigma$ by using either
$1$ or $\mathbf j$ in each CM factor according to
$\epsilon_j(\sigma)$. This realizes exactly these changes, up to
the connected conjugations just described. The assertion follows.
\end{proof}

For a representation $\pi$ of $K$ define the incomplete Euler product
\[
           L^S(\pi,s)=\prod_{p\notin S}\det(1-p^{-s}\pi(k_p))^{-1},
              \qquad S=\{p:p\notin\mathcal P\}.
\]
By Lemma~\ref{lem:local} each local factor is well defined. The
logarithmic expansion in the half-plane of absolute convergence
identifies \eqref{eq:eulerexp} with
$L^S(\pi,s)/\zeta^S(s)^{e(\pi)}$.

\subsection{Equidistribution and symmetric powers}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Take $b=0$ in \eqref{eq:common-phase-group}. The character of
$\bigotimes_i\Sym^{m_i} V_i$ at $k_p$ is the product in
\eqref{eq:cheb}. At least one constituent $\Sym^{m_i} V_i$ is a
nontrivial irreducible representation of its own $\SU(2)$.
The tensor product therefore has no invariants even after tensoring
by a representation of $\Sigma$. Expand $\one_C$ in irreducible
characters of $\Sigma$ and apply \eqref{eq:prime} to each term.
This proves \eqref{eq:cheb}. For the constant character use the
Chebotarev density theorem. Products of $U_m$ span the polynomials
in the cosines, and those polynomials are uniformly dense in the
continuous functions of the angles. Haar measure on $\SU(2)$
projects to $(2/\pi)\sin^2\theta\,d\theta$ by the unit sphere
description. This proves the limiting law.
\end{proof}

More generally the classes of $k_p$ are equidistributed for Haar
probability on $K$ against all continuous class functions. Indeed,
\eqref{eq:prime} applies to each character and finite sums of
characters are uniformly dense among continuous class functions,
by the Peter--Weyl theorem. In a given conjugacy class $C$ of
$\Sigma$, the conditional law is Haar probability restricted to
the inverse image of $C$ and divided by $|C|/|\Sigma|$.
Thus for normalized half traces the non-CM factors have semicircle
law. A CM factor with $\epsilon_j(C)=1$ has the arcsine law on
$[-1,1]$, and one with $\epsilon_j(C)=-1$ has point mass at zero.
These are independent for fixed $C$, since the fibre over any
one element is a coset of $H$. For a finite extension omitting some
CM fields, take the mixture over the lifted elements of the larger
finite group.

For example take a representation $\rho$ of $\Sigma$ and consider
\[
       \pi=\left(\bigotimes_{i=1}^{r}\Sym^{m_i} V_i\right)
         \otimes\left(\bigotimes_{j=1}^{b}\Sym^{n_j} V_{r+j}\right)
         \otimes \rho .
\]
The factor $\rho$ uses the arithmetic convention.
For a finite-image representation specified by geometric Frobenius
use its dual instead. If any $m_i>0$ or any $n_j$ is odd, then
$e(\pi)=0$. Otherwise
\begin{equation}\label{eq:cm-invariant}
        e(\pi)=\dim\Hom_\Sigma\left(\prod_j\epsilon_j^{\,n_j/2},
                                                        \rho\right).
\end{equation}
In fact the middle monomial is the only weight zero line of an even
symmetric power under the circle, and $\mathbf j$ acts there by
$(-1)^{n_j/2}$. This calculation retains every relation among
the quadratic characters.

\subsection{Induction from a number field}
Let $D\subseteq F$ be a number field, $U_D=\Gal(F/D)$ and
$K_D$ its inverse image in $K$. The field $D/\Q$ need not be
Galois. For a place $v$ of $D$ above $p\in\mathcal P$ let $f_v$
be the residue degree. To describe its class, choose a lift
$\widetilde\sigma\in K$ of a representative $\sigma U_D$ in
the cycle of $f_p$ on $\Sigma/U_D$ corresponding to $v$. Put
\[
 k_v=\widetilde\sigma^{-1} k_p^{f_v}\widetilde\sigma\in K_D.
\]
Changing representatives or lifts changes $k_v$ only by
$K_D$-conjugacy. Indeed another representative in the same cycle
lifts to $k_p^a\widetilde\sigma z$ with $z\in K_D$.
For a unitary representation $R$ of $K_D$, put
$W=\Ind_{K_D}^K R$.
On each cycle, changing bases successively makes all transition
matrices except one the identity. The last is the return matrix
$R(k_v)$. Thus
\begin{align}
 \det(1-z W(k_p))&=\prod_{v\mid p}
                 \det(1-z^{f_v}R(k_v)), \label{eq:inddet}\\
 \Tr W(k_p^a)&=\sum_{\substack{v\mid p\\ f_v\mid a}}
                     f_v\,\Tr R(k_v^{a/f_v}). \label{eq:indtrace}
\end{align}

\begin{corollary}\label{cor:base}
Let $e=\dim R^{K_D}$ and $S_D$ be the places over $S$. Then
\[
   \frac{\displaystyle\prod_{v\notin S_D}
               \det(1-(\mathrm N v)^{-s}R(k_v))^{-1}}
        {\zeta_D^{S_D}(s)^e}
\]
extends holomorphically without zeros to $\Re s>1/2$. Furthermore
\begin{align}
 \sum_{\substack{v\notin S_D,\,j\ge1\\(\mathrm N v)^j\le x}}
   \log(\mathrm N v)\big(\Tr R(k_v^j)-e\big)
                           &\ll_R\sqrt x\log^2(2x),\label{eq:basepower}\\
 \sum_{\substack{v\notin S_D\\\mathrm N v\le x}}
       \big(\Tr R(k_v)-e\big)&\ll_R\sqrt x\log(2x).\label{eq:baseprime}
\end{align}
The fields and the omitted places are fixed.
\end{corollary}
\begin{proof}
Split $R=\one^e\oplus R'$ over $K_D$ before inducing.
By Frobenius reciprocity $\Ind_{K_D}^K R'$ has no invariants.
The trivial summands induce to $e$ copies of the permutation
representation on $\Sigma/U_D$, whose Euler product is
$\zeta_D^{S_D}(s)^e$. Now apply Theorem~\ref{thm:analytic} and
\eqref{eq:inddet} to the induced complement.
Equation \eqref{eq:indtrace} converts $\log p$ into
$f_v\log p=\log\mathrm N v$ and gives \eqref{eq:basepower}.
Removing higher powers costs $O_{D,R}(\sqrt{x})$ by the bound
on the number of places above a rational prime and Chebyshev's
estimate. Partial summation proves \eqref{eq:baseprime}.
\end{proof}
The same induction applied to the Galois closure of any prescribed
finite extension of $D$ allows the retention of its finite
Frobenius coordinate. In particular equidistribution over $D$
follows by \eqref{eq:baseprime}, the prime ideal theorem and the
same character approximation. Enlarging or shrinking $S_D$ at
finitely many good places does not affect the analytic assertion,
since the omitted unitary factors are holomorphic and nonzero
on $\Re s>0$.

\subsection{Completed functions for two curves}\label{subsec:pair}

Use the unitary normalization for local parameters. Thus the
two-dimensional parameter $\phi_{E,v}$ for $E/\Q$ has determinant one
and at a good prime has roots $e^{\pm i\theta_p}$. A Dirichlet twist
by $\chi$ multiplies these local parameters, after all tensor
operations, by a character with value $\chi(p)$ on unramified
Frobenius. We specify Galois twists of cohomology using geometric
Frobenius, so their duals occur on the finite coordinate of $K$.
In particular the character on that coordinate for this Dirichlet
twist has value $\chi(p)$ on arithmetic Frobenius.

\begin{lemma}\label{lem:tempered}
Form a tensor product of symmetric powers of the $\phi_{E,v}$,
possibly restricted to a finite extension of the local field and
tensored with a representation of finite image. At each finite
place the reciprocal roots of its local $L$-factor have absolute
value at most one. At infinity its gamma factors are
$\Gamma_{\R}$ or $\Gamma_{\C}$ with nonnegative shifts.
\end{lemma}
\begin{proof}
At a finite place use the description by the Weil group times the
auxiliary $\SL_2(\C)$ of the Weil--Deligne parameter. In the
potentially good case the Weil part is bounded by good reduction
after extension and Frobenius semisimplification. In the potentially
multiplicative case the special parameter has a finite sign on
the Weil group and the standard representation on the auxiliary
$\SL_2$ \cite[proof of Theorem~11.17, pp.~976--977]{OA}.
Boundedness of the Weil part persists under the indicated operations.
For the tensor product use the diagonal auxiliary group. On an
irreducible summand of highest weight $a$ for that group, the kernel
of monodromy selects the line with Frobenius scalar of modulus
$q^{-a/2}$, where $q$ is the residue cardinality. Taking inertia
invariants on the multiplicity space preserves the bound. In
particular the kernel and invariants are taken \emph{after} tensoring.
At infinity the unitary parameters have integral circle weights
and, over $\R$, a possible sign on each real line. A weight $k$
at a complex place or a pair of opposite nonzero weights at a real
place gives $\Gamma_{\C}(s+|k|/2)$, and a real line gives
$\Gamma_{\R}(s)$ or $\Gamma_{\R}(s+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Let $\pi_i$ be the unitary representation attached to $E_i$ by
modularity. For $a\ge1$, write $\pi_{i,a}=\Sym^a\pi_i$.
These representations are cuspidal and have the symmetric power
parameters at every place by Newton and Thorne
\cite[Theorem~A]{NT}. For the local comparison with $H^1$, including
monodromy, see \cite[proof of Theorem~11.17]{OA}.
Put $\pi_{i,0}=\one$ on $\GL_1$. The completion in the theorem is
the Rankin--Selberg completion for
$\pi_{1,m}\times(\pi_{2,n}\otimes\chi)$. We include the conductor
power, the factors at bad primes and the archimedean factors, and
use no polynomial to cancel possible poles. The local identification
uses \cite[Theorem~4.4, (4.8)--(4.9)]{Arthur}. The completed function
is meromorphic on $\C$ and satisfies the functional equation with
the dual, here obtained by replacing $\chi$ by $\bar\chi$
\cite[\S\S3.1--3.2, (3.8)]{HT}. The central characters are trivial
on positive real scalars. The factors $[s(s-1)]^a$ used there to
clear poles cancel in the functional equation.

At a good prime outside the conductor of $\chi$ the trace at the
$j$th power is
\[
 \chi(p)^j U_m(\cos(j\theta_{1,p}))U_n(\cos(j\theta_{2,p})).
\]
Take the finite coordinate to include the cyclotomic field of the
character. For $m+n>0$ the associated representation of $K$ has no
invariants by independence of the two $\SU(2)$ factors. This also
holds for $m=n=0$ if $\chi\ne\one$. Hence
Theorem~\ref{thm:analytic} and Lemma~\ref{lem:local} identify the
incomplete product with a function $F$ of
Corollary~\ref{cor:reflection}. The factors to restore are
holomorphic and nonzero on $\Re s>0$ by Lemma~\ref{lem:tempered}.
The corollary proves the theorem.

For $m,n>0$ and $\chi=\one$ one can use an even shorter argument.
The forms are not twists of one another by the argument in
Lemma~\ref{lem:generate}. The finite $L$-function has no pole at
one by \cite[Theorem~6.1 and Lemma~6.2]{Thorner}. Thus the
pole-clearing exponent in \cite[(3.8)]{HT} vanishes, and the
completed product is already known to be entire.
The incomplete product equals the completion times an entire
function, a product of an exponential, reciprocal gamma factors
and polynomials in $p^{-s}$. Thus \eqref{eq:eulerexp} alone
excludes zeros on the open right half-plane. The functional
equation excludes them on the open left half-plane.
\end{proof}

When $m=n=0$ and $\chi=\one$, the completion is
$\Lambda_{\Q}(s)=\Gamma_{\R}(s)\zeta(s)$. We use the ordinary
Riemann hypothesis already entering the scalar estimate in
Section~\ref{sec:framework}. To see it directly from that estimate,
let $B_{\rm sc}(X)$ be $B_0(X)$ with the trace replaced by $1$
and all primes retained. Integrating $D_0$ against
$(X-|t|)_+$ gives
\[
 B_{\rm sc}(X)=8(\cosh(X/2)-1)+O(X).
\]
As in \eqref{eq:laplace}, $-\zeta'/\zeta(\tfrac12+z)$ thus differs
from $2z/(z^2-1/4)$ by a function holomorphic for $\Re z>0$.
Reflection gives the assertion.

\section{The pole over the field of definition}\label{sec:cycles}

We prove Theorem~\ref{thm:tate}. Merge geometrically isogenous
elliptic curves in \eqref{eq:isog}, retaining one representative over
$\Q$ in each class. We use the group of
\eqref{eq:common-phase-group} for this list. The field $F$ may be
enlarged before starting the construction.

\subsection{The action on multiplicities}
Put
\[
 M_i=\Hom^0(\mathcal E_{i,\Qbar},A_{\Qbar}),\qquad
 C_i=\End^0(\mathcal E_{i,\Qbar}).
\]
This is a right $C_i$-space of dimension $n_i$, with a semilinear
action of $\Gamma_D$. Choose the finite Galois field $F/\Q$ to
contain $D$, the CM fields and fields of definition of bases of
all these homomorphisms. Then the actions on $M_i$ factor through
$U_D=\Gal(F/D)$, and $a(mc)=a(m)a(c)$. On the complex space
\begin{equation}\label{eq:multiplicity}
   V_A=\bigoplus_i M_i\otimes_{C_i}V_i
\end{equation}
let $(g,a)\in K_D$ act on the $i$th term by
$m\otimes v\mapsto a(m)\otimes g_i v$.
In a CM coordinate, $g_i$ exchanges the two eigenlines just when
$a$ acts by conjugation on $C_i$. Hence $g_i c g_i^{-1}=a(c)$ as
endomorphisms of $V_i$. This proves that the tensor relations are
preserved. Take a unitary structure by averaging, and put
$R_d=\bigwedge^d V_A$. For comparison with the general decomposition
of Tate modules of geometrically isotypic varieties, see
\cite[Proposition~2.6 and Remark~2.12]{FG}.

\begin{lemma}\label{lem:identification}
For a good unramified place $v\nmid\ell$ of $D$ as in
Corollary~\ref{cor:base}, the matrix $R_d(k_v)$ and
$(\mathrm N v)^{-d/2}\Frob_v^{\rm geom}$ on $H^d(A)$ have the same
characteristic polynomial.
\end{lemma}
\begin{proof}
On covariant rational Tate modules the natural evaluation map
\[
  \bigoplus_i M_i\otimes_{C_i} V_\ell\mathcal E_i
                     \longrightarrow V_\ell A
\]
is $\Gamma_D$-equivariant. It is an isomorphism, as one sees on
any geometric product decomposition up to isogeny. Here one may
equivalently extend $M_i,C_i$ to $\Q_\ell$ before taking the tensor
product. We use the standard descriptions of the exterior algebra
of the cohomology of an abelian variety and of its first cohomology
as the dual of the Tate module \cite[\S12]{MilneAV}.

We check the change of place, including the order of the CM lines.
Let $\Phi$ be arithmetic Frobenius at the place $w$ above $p$ used
for $k_p$. Choose $x\in\Gamma_{\Q}$ over $\sigma$ as in
\eqref{eq:inddet}, with $v=(x^{-1}w)|_D$. Write
$\widetilde\sigma=(s,\sigma)$, taking each $s_i$ to be $1$ or
$\mathbf j$ as appropriate. Let $\rho_i$ be the representation on
$V_\ell\mathcal E_i$ and $B_i$ the comparison of
Lemma~\ref{lem:local}. In the chosen coefficient field the matrix
$B_{i,\sigma}=s_i^{-1}B_i\rho_i(x)$ respects $C_i$, since the two
semilinear actions cancel. With $f=f_v$ it satisfies
\[
 B_{i,\sigma}\frac{\rho_i(x^{-1}\Phi^f x)}{p^{f/2}} B_{i,\sigma}^{-1}
                        =s_i^{-1}h_{ip}^f s_i .
\]
The element $x^{-1}\Phi^fx$ is arithmetic Frobenius at $v$ up to
unramified equivalence and acts on $M_i$ through the finite coordinate
of $k_v$. Tensoring the displayed comparison with $M_i$ and using
\eqref{eq:multiplicity} gives the normalized action on $V_\ell A$.
On the dual $H^1$ the use of geometric Frobenius replaces this matrix
by its transpose. Exterior powers give the assertion.
\end{proof}

\subsection{Fixed classes and descent}

\begin{proposition}\label{prop:invariants}
For all $0\le d\le 2\dim A$,
\[
        \dim R_d^{K_D}=e_d
\]
with $e_d$ as in Theorem~\ref{thm:tate}.
\end{proposition}
\begin{proof}
For odd $d$ the simultaneous $-1$ in every elliptic coordinate
belongs to $H$ and acts by $-1$ on $R_d$. Suppose $d=2r$.
A polarization over $D$ identifies the Galois module $H^{2r}(A)(r)$
with
\[
       \bigwedge^{2r}V_\ell A\otimes\Q_\ell(-r)
\]
by $(V_\ell A)^\vee\simeq V_\ell A(-1)$, where the dual here is
the linear dual of the Tate module.

We make the comparison over algebraically closed coefficient fields.
Write $r_0$ for the number of non-CM types, to distinguish it from the codimension $r$. The algebraic group obtained from $K_D$ has kernel
\[
             H^{\rm alg}=\SL_2^{\,r_0}\times\mathbb G_m^{\,b}
\]
where the first product has one factor for each non-CM curve.
More explicitly, in component $a\in U_D$ take arbitrary
determinant-one matrices on the non-CM factors, and diagonal or
antidiagonal determinant-one matrices on each CM factor according
as $\epsilon_j(a)=1$ or $-1$. Use the same finite action on $M_i$.
The group $K_D$ is Zariski dense in this group: circles are dense
in the algebraic tori in this sense, and the complex span of
$\mathfrak{su}_2$ is $\mathfrak{sl}_2$. All components occur.
Formation of the fixed subspace commutes with extension of the
coefficient field, by the linear equations for the algebraic action.

For $\sigma\in\Gamma_D$ divide all the matrices on
$V_\ell\mathcal E_i$ by the same square root of
$\chi_{\rm cyc}(\sigma)$, with $\chi_{\rm cyc}$ the cyclotomic
character. Their determinants before division are all
$\chi_{\rm cyc}(\sigma)$ and their action on the CM fields is the
one specified by the finite coordinate. Thus the normalized element
belongs to the algebraic group just described. Its action on the
even exterior power is independent of the square root and incorporates
precisely the twist $(-r)$. This proves that $K_D$-fixed vectors
give Galois-fixed vectors.

Conversely, enlarge to $F$. By \cite[Theorem~1.3 and \S2]{LZ},
on the product of elliptic curves every invariant class in degree $2r$ with
twist $r$ lies in the span of products of geometric divisor classes.
The same is true on its isogeny factors, by pullback and the rational
inverse isogeny. Every such divisor class is fixed by $H$.
Indeed under a product polarization, divisor classes correspond to
Rosati-symmetric elements of the rational endomorphism algebra
\cite[Proposition~14.2]{MilneAV}. Between distinct chosen types there are no
geometric homomorphisms. On each type the endomorphisms are matrices
on the multiplicities with coefficients in $C_i$. They commute with
the connected action, which preserves the alternating form on each
plane. This gives the assertion for divisor classes and their
products. It also shows that the identification by a polarization
used above preserves connected invariance.

Consequently a $\Gamma_D$-fixed class is fixed by $H^{\rm alg}$.
For each $a\in U_D$ lift $a$ to $\Gamma_D$. The normalized matrix
of this lift differs from any representative of the component $a$
by an element of $H^{\rm alg}$. The class is thus fixed on every
component of $K_D$, proving equality of the two dimensions.

Finally, the algebraicity over $F$ descends with rational coefficients.
Take the trace of a linear combination of cycles over $F$ and divide
by $[F:D]$. Its restriction has class equal to the Galois average
of the initial class, hence to that class if it was fixed over $D$.
The dimension of the image of the cycle map equals the rational
rank modulo homological equivalence by comparison in characteristic
zero \cite[(1.1.1)]{LZ}. This proves the remaining equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tate}]
Apply Corollary~\ref{cor:base} to $R_d$. Lemma~\ref{lem:identification}
identifies the numerator and Proposition~\ref{prop:invariants}
identifies the exponent of the denominator. This gives
\eqref{eq:quotient}. The incomplete Dedekind zeta function has a
simple pole at one, so the quotient being a unit there gives
\eqref{eq:pole}.
\end{proof}

\subsection{Subquotients after finite extension}\label{subsec:subquotient}

Fix an identification $\overline{\Q}_\ell\simeq\C$ compatible with
our choices of coefficient embeddings. Consider a finite dimensional
continuous $\overline{\Q}_\ell$-representation $M$ of $\Gamma_D$.
Suppose that, after restriction to a finite extension of $D$, it is
a subquotient of a finite sum of spaces
\begin{equation}\label{eq:tensors}
 T_j=\left(\bigotimes_i H^1(E_i)^{\otimes n_{ij}}\right)(a_j),
 \qquad E_i/\Q,\qquad \sum_i n_{ij}-2a_j=w .
\end{equation}
Scalar extensions are implicit. The integers $a_j$ may have either
sign, the tensor can be empty and $w$ is fixed. These conditions
are preserved under taking duals, tensor products and twists by
representations of finite image, with the appropriate change of
weight. For instance $H^1(E)^\vee\simeq H^1(E)(1)$.

\begin{theorem}\label{thm:subquotient}
Such an $M$ is semisimple. For $v$ outside a sufficiently large
finite set $S_D$, put $q_v=\mathrm N v$ and
$T_{M,v}=q_v^{-w/2}\Frob_v^{\rm geom}|M$. Set $e(M)=0$ for
odd $w$ and $e(M)=\dim M(w/2)^{\Gamma_D}$ for even $w$. Then
\begin{equation}\label{eq:tensorquotient}
 F_M(s)=\frac{L^{S_D}(M,s+w/2)}{\zeta_D^{S_D}(s)^{e(M)}}
\end{equation}
is holomorphic and nonzero on $\Re s>1/2$ and satisfies the
boundary conclusions of Proposition~\ref{prop:boundary}.
The estimates \eqref{eq:basepower} and \eqref{eq:baseprime} hold
with $\Tr R(k_v^j)-e$ replaced by $\Tr T_{M,v}^j-e(M)$.
\end{theorem}

\begin{proof}
After increasing the extension we may take the $E_i$ pairwise
geometrically nonisogenous and take the extension to be $F/\Q$
Galois containing $D$ and the CM fields. When every tensor is
empty one may include a single unused elliptic plane, with exponent
zero. Write $U_D=\Gal(F/D)$.
Over $F$ the sum of the $H^1(E_i)$ and the cyclotomic character is
semisimple by Faltings \cite{Faltings}. Thus the identity component
of the Zariski closure of its image is reductive. Indeed the
unipotent radical fixes a nonzero vector in each irreducible
summand and its fixed space is stable under the whole group.
Consequently tensor constructions are semisimple in characteristic
zero, also for this possibly disconnected group by averaging over
components. Over $F$ the subquotient is therefore a direct summand.
Inducing back and using that $M$ splits off the induction of its
restriction by averaging, we obtain $M$ as the image of a
$\Gamma_D$-equivariant idempotent $P$ of
\[
       B=\left(\bigoplus_j T_j\right)\otimes
                    \overline{\Q}_\ell[U_D].
\]
Here each $T_j$ was already defined over $D$, so the last factor
is the regular permutation representation. Semisimplicity descends
as well, by averaging a splitting over $U_D$.

On the compact side take
\[
 R=\left(\bigoplus_j\bigotimes_i V_i^{\otimes n_{ij}}\right)
                        \otimes\C[U_D]
\]
on $K_D$. For $\gamma\in\Gamma_D$ put
$\alpha^2=\chi_{\rm cyc}(\gamma)$ and let $h$ be the tuple of its
covariant Tate matrices divided by $\alpha$, together with its
finite label. This belongs to the algebraic group of
Proposition~\ref{prop:invariants}. On $B$ the Galois action reads
$\alpha^{-w}R^\vee(h)$, since the regular basis is self-dual.
We distinguish the representation $R^\vee$ on the dual space from
the transpose of a single matrix.

We claim that $P$ commutes with $R^\vee$ on the whole algebraic
group. Over $F$ the finite labels act trivially, and each matrix
block of $\End B$ is a sum of even tensor powers of total weight
zero, by \eqref{eq:tensors} and duality. Each such tensor space is
a K\"unneth summand of $H^{2c}(\prod E_i^{b_i})(c)$ for suitable
$b_i$ with $\sum b_i=2c$. In the proof of
Proposition~\ref{prop:invariants} we identified the fixed spaces
over $F$ with the fixed spaces of $H^{\rm alg}$. The K\"unneth
summands are stable under both actions, so the identification
holds on each summand. In particular $P$ commutes with
$R^\vee(H^{\rm alg})$. Each component contains the normalized
matrix of a lift of its finite label to $\Gamma_D$. Commutation
with this matrix proves the claim. The very same argument on
$B(w/2)$ when $w$ is even identifies the invariant spaces on the
image of $P$. When $w$ is odd the simultaneous $-1$ acts by $-1$.

At a good place, the normalized geometric Frobenius on $B$
is conjugate to $R(k_v)^t$ by Lemma~\ref{lem:identification}
applied on the individual planes, with the same change of place
throughout. On each plane the change of basis can be made of
determinant one by scalar multiplication, and on the CM planes it
respects the ordered eigenspaces. The resulting tuple $C$ lies
in $H^{\rm alg}$. Its action $R^\vee(C)$ on $B$ therefore
commutes with $P$. The characteristic polynomial on
$\operatorname{im}P$ is the one for $R(k_v)$ on
$\operatorname{im}P^t$ by the perfect pairing of the two images.
The latter compact representation has invariant dimension $e(M)$.
Apply Corollary~\ref{cor:base}, and use
Proposition~\ref{prop:boundary} on the induced complement there.
For \eqref{eq:order} the corresponding $B_T$ uses
$l=j\log q_v$ and coefficients
$q_v^{-j/2}\log q_v\,(\Tr T_{M,v}^j-e(M))$, added at a common $l$,
by \eqref{eq:indtrace}. Changes at finitely many good places add
$O(X)$ to $B_T(X)$ and multiply $F_M$ by a holomorphic unit on
$\Re s>0$.
\end{proof}

\subsection{Surjective correspondences and trace correlations}

\begin{corollary}\label{cor:projectors}
Let $X/D$ be smooth and projective. Suppose that, over a finite
extension of $D$, rational algebraic correspondences induce a
surjection
\begin{equation}\label{eq:surject}
        \bigoplus_j H^{d+2a_j}(A_j)(a_j)
               \longrightarrow H^d(X),
\end{equation}
where the $A_j$ satisfy \eqref{eq:isog}. Then the quotient
\eqref{eq:quotient} for $X$ has the properties in
Theorem~\ref{thm:subquotient}. In even degree $d=2r$ the pole
order is $\rank\CH^r_{\rm hom}(X/D)$ as in \eqref{eq:pole}.
It suffices to give the correspondences over $\Qbar$.
\end{corollary}
\begin{proof}
All the data, including the isogenies, are defined over a common
finite Galois extension of $D$. K\"unneth and the exterior algebra
description put the source in the scope of \eqref{eq:tensors}.
This proves the analytic assertion. After twisting by $r$ in even
degree, every invariant class on the target lifts to an invariant
class over the extension by semisimplicity of the source. This
class is a linear combination of cycle classes by
Proposition~\ref{prop:invariants}. The correspondences carry these
cycles to cycles on $X$ and normalized trace descends their classes
to $D$. Comparison as in that proposition identifies the dimension
with the rational rank. Only the surjection is needed in this
argument.
\end{proof}

Call a cohomology space as in \eqref{eq:surject}, or any Tate twist
of one, a space with a geometric presentation. We allow a specified
summand cut out by an algebraic idempotent over $D$, in which case
the maps to the summand are followed by this idempotent.

\begin{corollary}\label{cor:correlations}
Let $M,N$ satisfy \eqref{eq:tensors} in the same weight, and let
$L/D$ be finite Galois. For an irreducible representation $\tau$
of $\Gal(L/D)$ set
\[
 h_\tau=\dim\Hom_{\Gal(L/D)}
          \big(\tau,\Hom_{\Gamma_L}(M,N)\big).
\]
Write $m_v=\Tr T_{M,v}$, $n_v=\Tr T_{N,v}$ and
$\pi_{D,S_D}(x)=\#\{v\notin S_D:q_v\le x\}$. Then
\begin{align}
 -\ord_{s=1}L^{S_D}(M^\vee\otimes N\otimes\tau^\vee,s)
    &=h_\tau, \label{eq:corpole}\\
 \sum_{\substack{v\notin S_D\\q_v\le x}}\overline{m_v}\,n_v\,
            \Tr\tau^\vee(\Frob_v^{\rm geom})
    &=h_\tau\,\pi_{D,S_D}(x)+O(\sqrt x\log(2x)).
                                                   \label{eq:corr}
\end{align}
If $M^\vee$ and $N$ have geometric presentations, the space
$\Hom_{\Gamma_L}(M,N)$ is spanned by maps induced by algebraic
correspondences over $L$. Thus the pole orders recover its full
finite group character.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:subquotient} to the weight zero tensor in
\eqref{eq:corpole}. Its invariant dimension is $h_\tau$ by first
taking $\Gamma_L$-invariants. Its trace is the summand of
\eqref{eq:corr}, since the normalized eigenvalues have modulus one.
For the last assertion take the exterior product of the two
presentations and use the proof of Corollary~\ref{cor:projectors}
over $L$. Under Poincar\'e duality and K\"unneth the resulting
cycle classes give precisely the asserted maps. For instance, if
$M=H^a(X)(u)$ and $N=H^b(Y)(v)$, their codimension on $X\times Y$
is $\dim X+v-u$. When $a\le\dim X$ a presentation of $M$ gives
one for $M^\vee$ by hard Lefschetz, using cup product with a power
of a hyperplane class and the required twist. In all degrees a
presentation of the complementary cohomology suffices.
\end{proof}

\section{Products and their pole orders}\label{sec:examples}

Take pairwise geometrically nonisogenous non-CM curves
$E_1,\ldots,E_s$ over $\Q$. Put $A_s=\prod_{i=1}^s E_i^2$ over
$D$, with no descent twist. Write $W_i=H^1(E_i)$ and
$D_0=\Q_\ell(-1)$. In degrees zero through four the cohomology of
$E_i^2$ is
\[
 \one,\quad 2W_i,\quad 3D_0\oplus\Sym^2 W_i,\quad
                    2W_i\otimes D_0,\quad D_0^{\otimes2}.
\]
Indeed the two copies give two determinants in degree two and
$W_i\otimes W_i$ contributes a third determinant and a symmetric
square. The two coordinate curves and the diagonal represent
independent divisor classes. They are defined over $\Q$, and the
connected factors act independently. Thus over every $D$ we have
\begin{equation}\label{eq:count}
        \sum_{j=0}^{2s} e_{2j}t^j=(1+3t+t^2)^s.
\end{equation}

\subsection{Three and four distinct curves}
For comparison with \cite{LZ} first take $D=\Q$. A tuple in
Table~\ref{tab:middle} lists the positive symmetric power degrees at
distinct indices, up to permutation. Each tensor product is twisted
by half the sum of its listed degrees. The multiplicities include
all choices of labelled indices. For example, for $s=3$ the tuple
$(2,1,1)$ uses one symmetric square in degree two and two linear
terms in degrees one and three, giving $3\cdot 2\cdot 2^2=24$.
More generally if the tuple has $a$ ones and $b$ twos, its multiplicity
in $H^{2s}(A_s)(s)$ is
\[
   \binom{s}{a}\binom{s-a}{b}2^a
   [t^{s-b-a/2}](1+t)^a(1+3t+t^2)^{s-a-b}
\]
for $a$ even and $a+b\le s$, and zero otherwise.

\begin{table}[ht]
\centering
\caption{Middle cohomology of $\prod_{i=1}^s E_i^2$}\label{tab:middle}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{$s=3$} & \multicolumn{2}{c}{$s=4$}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Degrees & Dimension & Copies & Total & Copies & Total\\
\midrule
Trivial & 1 & 45 & 45 & 195 & 195\\
$(2)$ & 3 & 33 & 99 & 180 & 540\\
$(1,1)$ & 4 & 96 & 384 & 816 & 3264\\
$(2,2)$ & 9 & 9 & 81 & 66 & 594\\
$(2,1,1)$ & 12 & 24 & 288 & 384 & 4608\\
$(1,1,1,1)$ & 16 & 0 & 0 & 96 & 1536\\
$(2,2,2)$ & 27 & 1 & 27 & 12 & 324\\
$(2,2,1,1)$ & 36 & 0 & 0 & 48 & 1728\\
$(2,2,2,2)$ & 81 & 0 & 0 & 1 & 81\\
\midrule
Total &&&924&&12870\\
\bottomrule
\end{tabular}
\end{table}

For $s=3$ the dimensions add to $\binom{12}{6}$. The pole of order
$45$ at the untwisted point $4$ is a case of
\cite[Theorem~1.4(iii)]{LZ}. To see this at the level of individual
factors, use the two pairs $(E_1,E_3)$ and $(E_2,E_3)$ in
\cite[Lemma~3.4(iii)]{LZ}, each with degrees $(2,1)$. After twisting,
the product of the two representations decomposes as
\[
 \left(\bigotimes_{i=1}^3\Sym^2 W_i\right)(3)
 \ \oplus\ \left(\bigotimes_{i=1}^2\Sym^2 W_i\right)(2)
\]
by $W_3^{\otimes 2}=\Sym^2 W_3\oplus D_0$. Both the product and
the second summand have no invariants. By
\cite[Lemmas~3.2 and 3.4]{LZ} their $L$-functions are units at $1$.
Dividing gives the same conclusion for the first summand. Its trace
is the product in \eqref{eq:222}. Our bound for this prime sum
gives holomorphy and nonvanishing on $\Re s>1/2$, also after a
finite twist by Theorem~\ref{thm:analytic} and
Lemma~\ref{lem:local}.

For $s=4$ the dimensions add to $\binom{16}{8}$. The regularity
and nonvanishing at $1$ of the factors in rows $(2)$ through
$(2,2,1,1)$ follow from the same two lemmas, using the repeated
curve argument for $(2,2,2)$. With four distinct indices, two pairs of degrees at most $(2,1)$ cannot supply the
eight degrees of $(2,2,2,2)$. Set
\[
  V=\left(\bigotimes_{i=1}^4\Sym^2 W_i\right)(4).
\]
We have a factorization in the domain of absolute convergence
\[
 L^S(H^8(A_4)(4),s)=\zeta^S(s)^{195}G(s)L^S(V,s)
\]
where $G$ is holomorphic and nonzero at $1$. Thus the pole
formula in this degree is equivalent to $L^S(V,s)$ being a unit
at $1$. Theorem~\ref{thm:joint} with degrees $(2,2,2,2)$ bounds
the sum of its prime traces. Partial summation gives convergence
of the prime terms in the Euler logarithm on $\Re s>1/2$,
and higher powers converge absolutely there. This proves the
formula, with the untwisted pole at $5$. Theorem~\ref{thm:tate}
gives the full quotient assertion for this example over every $D$.

\subsection{Five distinct curves}
For $\prod_{i=1}^5 E_i$ with no repetition, even cohomology uses
zero, two or four first cohomology factors. Thus over $\Q$ the
method of \cite[Lemmas~3.2 and 3.4]{LZ} already applies to every
summand. For $A_5$ the middle degree has
\[
        e_{10}=[t^5](1+3t+t^2)^5=3^5+20\cdot 3^3+30\cdot 3=873.
\]
Here the product of five symmetric squares occurs once, alongside
other mixed terms. Theorem~\ref{thm:tate} gives a pole of order
$873$ at $s=6$ over every $D$, and the quotient of
$L^S(H^{10}(A_5),s)$ by $\zeta_D^S(s-5)^{873}$ is holomorphic
and nowhere zero for $\Re s>11/2$.

\subsection{Products of curves}
Let $X$ be a product of smooth projective geometrically connected
curves over $D$ whose Jacobians satisfy \eqref{eq:isog}.
Pass to a finite extension over which each curve $C$ has a point
$P_0$. The map $f:C\to J=\operatorname{Jac}(C)$ given by
$P\mapsto[P-P_0]$ induces a surjection $f^*:H^1(J)\to H^1(C)$.
Indeed pull the Poincar\'e bundle on $C\times J$ back by
$1_C\times f$. Its class is the diagonal class up to classes
from the two factors, since the fibre over $P$ represents $P-P_0$.
Only the diagonal acts on $H^1(C)$, so the original bundle gives
a right inverse to $f^*$.

The point $P_0$ supplies the two Tate summands in degrees zero
and two. On products of Jacobians the projectors onto chosen
degrees are algebraic by interpolation in multiplication by two,
which acts by $2^i$ in degree $i$. Taking exterior products of the
correspondences gives \eqref{eq:surject} in every degree. Hence
Corollary~\ref{cor:projectors} proves \eqref{eq:pole} over $D$.

\subsection{Kummer varieties and moduli spaces of surfaces}
\label{subsec:kummer}

For an abelian surface $A$ let $K_n(A)$ denote the fibre over
zero of the summation map $A^{[n+1]}\to A$, where brackets
denote the Hilbert scheme of points. In particular $K_1(A)$
is the Kummer surface $\operatorname{Km}(A)$.

\begin{corollary}\label{cor:kummer}
Let $X/D$ be smooth and projective. Suppose that over $\C$, for
one embedding of $D$, it is isomorphic to a finite product of
varieties in the following list. The abelian surfaces $A$ used in
the list are isogenous over $\C$ to products of two elliptic curves
defined over $\Q$, and $S$ denotes such a surface $A$ or its
Kummer surface.
\begin{enumerate}[leftmargin=1.7em]
\item The $K_n(A)$ and the Hilbert schemes $S^{[n]}$ for $n\ge1$.
\item Smooth projective moduli spaces of twisted Gieseker stable
sheaves on $S$, or of stable objects of its twisted derived category
for a generic stability condition, as in \cite[Theorem~0.1]{Bulles}.
\item The projective crepant resolutions of the ten-dimensional
moduli spaces of semistable objects on $S$ in
\cite[Theorem~1.3]{FFZ}, with Mukai vector $2v_0$, $v_0$ primitive
of square two and the stability condition $v_0$-generic. For an
abelian surface also allow the six-dimensional resolutions of
the Albanese fibres in \cite[Theorem~1.1]{Floccari}, with $v_0$
primitive and effective of square two and the polarization
$2v_0$-generic.
\end{enumerate}
Then the quotient and strong Tate assertions of
Theorem~\ref{thm:tate} hold for $X$ in all degrees and codimensions.
They hold also for every finite extension of $D$.
\end{corollary}
\begin{proof}
We verify the geometric presentation over $\C$ and explain its
passage to $\Qbar$. For $K_n(A)$ use the rational motivic
decomposition of Fu, Tian and Vial \cite[Proposition~6.4]{FTV}.
It expresses the motive as a summand of a sum of twists of the
motives of fixed loci of permutations on
$\ker(A^{n+1}\xrightarrow{\sum}A)$. For cycle lengths $b_1,\ldots,b_c$
the fixed locus is $\ker(A^c\to A)$ for the row $(b_1,\ldots,b_c)$.
An integral change of coordinates gives
$A^{c-1}\times A[\gcd(b_1,\ldots,b_c)]$, as in
\cite[\S4.5, (4.2)]{GoelKummer}. Over $\C$ this is a
disjoint union of powers of $A$. For Hilbert schemes use
\cite[Theorem~6.2.1]{dCM}: the symmetric products in the formula
are given by symmetrizing projectors on powers of $S$.
For the remaining cases the cited theorems put their rational
Chow motives in the tensor category generated by the motive of
the surface, closed under direct summands and Tate twists.
Duals introduce only Tate twists by Poincar\'e duality.

Products correspond to tensor products. An isogeny can be inverted
on rational cohomology by the transpose graph divided by its
degree. Consequently, in each degree we have correspondences
of the form \eqref{eq:surject} over $\C$, with sources products
of the given rational elliptic curves. Both source and target
are now fixed over $\Qbar$. Spread out the finitely many cycles
on these fixed products over a smooth connected parameter variety
over $\Qbar$, shrinking so their components are flat. Their Betti
classes are constant on the connected complex parameter space,
since the ambient families are constant and restriction of a cycle
class to the fibres is locally constant. A $\Qbar$-point therefore
gives the same surjection. Betti to \'etale comparison and
Corollary~\ref{cor:projectors} finish the proof.
\end{proof}

For comparison, the analytic product theorem
\cite[Theorem~C]{GoelKummer} allows other geometric sources and
imposes a bound of two simple Lie factors on the connected
derived group. The next calculation uses four independent elliptic
planes and exhibits the contribution of the finite Galois action.

\subsection{A change of pole order from 120 to 7589}
\label{subsec:finite-example}

Let $E_i:y^2=x^3+a_i x+b_i$ over $\Q$ be the curves in
Table~\ref{tab:points}. Their $j$-invariants in order are
$55296/5$, $110592/91$, $6912/247$ and $-6912/23$.
All are nonintegral and the sets of primes of nonintegrality
are distinct. Hence none has CM and they are pairwise geometrically
nonisogenous, since potential good reduction is invariant under
isogeny. Put
\[
 A_1=E_1\times E_2,\qquad A_2=E_3\times E_4,\qquad
 X=K_2(A_1)\times K_2(A_2),\qquad L=\Q(A_1[3],A_2[3]).
\]
We compute the pole order of $L^S(H^8(X_D),s)$ at $s=5$ over
$D=\Q$ and $D=L$.

\begin{table}[ht]
\centering
\caption{Point counts on the four elliptic curves at four good primes}
\label{tab:points}
\begin{tabular}{@{}crrrr@{}}
\toprule
$(a_i,b_i)$ & $31$ & $73$ & $79$ & $139$\\
\midrule
$(-2,-1)$ & 24 & 80 & 80 & 152\\
$(4,-2)$  & 29 & 87 & 83 & 158\\
$(1,3)$   & 41 & 80 & 84 & 131\\
$(-1,1)$  & 35 & 77 & 86 & 141\\
\bottomrule
\end{tabular}
\end{table}

For $A=E_i\times E_j$ one of these pairs put
$W=H^1(E_i)\otimes H^1(E_j)(1)$ and $Y=K_2(A)$.
Frei and Honigs \cite[Example~3.7(a), Theorem~4.4 and
Lemma~5.7]{FH} give, as Galois representations,
\begin{align*}
 H^2(Y)(1)&=\one^{\oplus3}\oplus W,\\
 H^4(Y)(2)&=\Sym^2(H^2(Y)(1))\oplus
                       \Q_\ell[A[3]\setminus\{0\}].
\end{align*}
The connected invariants of $\Sym^2 W$ consist of one line,
the product of the alternating forms, defined over $\Q$.
The other summand is the tensor of the two symmetric squares
with twist two. In particular the $81$-dimensional term of
Table~\ref{tab:middle} occurs in $H^8(X)(4)$.
The connected invariants of $H^4(Y)(2)$ are
$\one^{\oplus6}\oplus\Q_\ell[A[3]]$ as a finite Galois module.
In even degrees $0,2,6,8$ the corresponding multiplicities are
$1,3,3,1$, all trivial, by duality. Odd cohomology has no connected
invariants. Indeed the fixed locus construction in the proof of
Corollary~\ref{cor:kummer} uses only the two planes for this $A$,
and the simultaneous $-1$ acts by $-1$ in odd degree.

Choose a common $F$ containing $D$, $L$ and fields of definition
of the correspondences. Apply Theorem~\ref{thm:subquotient} with
all four planes. Because the two pairs use disjoint sets of planes,
we take connected invariants separately, then finite invariants
over $D$. Thus the answer is
\begin{equation}\label{eq:finite-rank}
 20+\dim\left[
   \bigotimes_{i=1}^2(\one^{\oplus6}\oplus\Q_\ell[A_i[3]])
         \right]^{\Gamma_D}.
\end{equation}
The $20$ is $2+2\cdot3^2$. Over $L$ the result is
$20+(6+81)^2=7589$.

For the calculation over $\Q$, Table~\ref{tab:points} is given by
$p+1+\sum_{x\bmod p}(\frac{x^3+a_i x+b_i}{p})$. Each prime is
$1$ modulo $3$. The diagonal counts are divisible by $3$ and
not by $9$, so the corresponding matrices on $E_i[3]$ are
nonidentity unipotents. Off the diagonal each count is $2$
modulo $3$, giving characteristic polynomial $z^2+1$ over $\F_3$,
irreducible with roots of order four. The fourth power of each
Frobenius thus gives a transvection on a single plane and the
identity elsewhere. Conjugation by another of the four Frobenius
elements supplies a transvection with a different fixed line on
that plane. In a basis of the two fixed lines their powers give
both elementary unipotent subgroups. These generate $\SL_2(\F_3)$.
The joint image therefore contains $\SL_2(\F_3)^4$. On torsion
tuples the orbits are exactly specified by the zero coordinates.
There are four orbits on each $A_i[3]$ and sixteen on the product.
Formula \eqref{eq:finite-rank} gives $20+(6+4)^2=120$. By
Corollary~\ref{cor:kummer} both answers also give the ranks of
codimension four cycles modulo homological equivalence.

\section{Further mixed products on the whole plane}\label{sec:completion}

We give a range in which the boundary estimate removes possible
poles from a quotient of completed $L$-functions. The point arises
both in Brauer induction and in isolating a tensor summand. For
example, dividing two entire completions that satisfy GRH can
still introduce poles on the critical line.

\subsection{The range of degrees and fields}

Let $D$ be a number field and let $\rho$ be a continuous finite
dimensional complex representation of $\Gamma_D$ with finite image. Take pairwise geometrically
nonisogenous non-CM elliptic curves $E_i/\Q$ and any list of CM
elliptic curves $B_j/\Q$. Over $D$ form the tensor
\begin{equation}\label{eq:fulltensor}
 V=\bigotimes_i\Sym^{m_i}H^1(E_i)
   \otimes\bigotimes_j\Sym^{n_j}H^1(B_j)\otimes\rho ,
 \qquad w=\sum_i m_i+\sum_j n_j .
\end{equation}
The degrees are nonnegative and lists can be empty. Use the
unitary normalization at every place, with the geometric convention
for $\rho$. Write $\Lambda_D(V,s)$ for the product of all the local
factors, including gamma factors and the conductor power, with the
shift $w/2$ already made. Put $\Lambda_D(s)=\Lambda_D(\one,s)$
and $e=e(V)$ as in Theorem~\ref{thm:subquotient}.

\begin{theorem}\label{thm:fulltensor}
If the list of positive non-CM degrees is empty, allow arbitrary
$D$ and $\rho$. Otherwise assume the following two conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The positive non-CM degrees can be partitioned into at most
two groups, each of the form $(m)$, $(1,1)$ or $(2,1)$ in either
order, or the list is $(2,2,2)$.
\item In the representation ring of $\Gamma_D$ one has
\begin{equation}\label{eq:brauerrange}
 [\rho]=\sum_\alpha b_\alpha
        [\Ind_{\Gamma_{D_\alpha}}^{\Gamma_D}\eta_\alpha],
 \qquad b_\alpha\in\Z ,
\end{equation}
where the $\eta_\alpha$ are continuous characters of finite order. Each
$D_\alpha$ can be reached from some totally real field by a
tower of cyclic extensions of prime degree, possibly of length zero.
\end{enumerate}
Then
\begin{equation}\label{eq:wholequot}
               \Lambda_D(V,s)/\Lambda_D(s)^e
\end{equation}
is entire and all its zeros lie on $\Re s=1/2$. The same line
contains all zeros of $\Lambda_D(V,s)$. Its only possible poles
are at $0,1$, each of order exactly $e$ when $e>0$.
In particular, if any $m_i$ is positive, the completion itself
is entire. In arithmetic coordinates the critical line is
$\Re s=(w+1)/2$.
\end{theorem}

Condition \textup{(ii)} holds for a finite order character over
any totally real or CM field and over any cyclic tower as above.
It also covers many nonabelian representations, as we explain below.
There is no bound on the number or degrees of the CM factors.

For related continuation results, Goel
\cite[Theorems~F(2) and G]{GoelPairs} uses the same partition into
two groups for projectively independent planes and obtains
meromorphic continuation and reflection for a class of finite
twists. His Theorem~G leaves open possible poles at zeros of the
denominator factors in a signed product. We give the continuation
argument needed here from the classical transfers and symmetric
power base change for curves over $\Q$. The final step uses
\eqref{eq:upper} even where the exponents in \eqref{eq:brauerrange}
are negative.

\subsection{Finite group induction}

Here is a useful sufficient condition for \eqref{eq:brauerrange}.
Suppose $D$ is reached by such a cyclic tower and there is a
finite Galois extension $F/\Q$, totally real or CM, with
$\rho(\Gamma_{DF})$ abelian. In particular one can take any
representation factoring through $\Gal(DF/D)$. The relevant
finite group calculation is a form of Brauer induction with
prescribed central character, as in \cite[\S4]{GoelPairs}.

Indeed choose a finite Galois extension $P/D$ through which
$\rho$ factors and which contains $DF$, and put
$G=\Gal(P/D)$, $A=\Gal(P/DF)$. Divide $G$ by the kernel of the
action of $A$ on $\rho$, which is normal in $G$, so that the
image of $A$ is abelian. We keep the letters $G,A$ in the quotient.
On an irreducible summand choose a character $\lambda$ of $A$
which occurs, and let $J$ be its stabilizer in $G$. The summand
is induced from its $\lambda$-space over $J$, by transitivity on
the occurring characters. Apply Brauer's induction theorem in $J$,
then project back to the $\lambda$-space. For a term
$\Ind_B^J\chi$ this projection is zero unless
$\chi|_{A\cap B}=\lambda|_{A\cap B}$. In case of equality,
$\lambda(a)\chi(b)$ is a character of $AB$ on $ab$, since
$\lambda$ is $J$-invariant. The projection is the induction of
this character from $AB$ to $J$: on each $A$-orbit of $J/B$
the required eigenvectors form one line. Inducing to $G$ proves
the required integral identity with inducing subgroups containing
$A$.

The corresponding fields lie between $D$ and $DF$, so each is
$DF'$ for a subfield $F'$ of $F$, by restriction to $F$ and
Galois correspondence. Such an $F'$ is totally real or CM
since complex conjugation is central in $\Gal(F/\Q)$. Adjoin
$F'$ to every field of the tower giving $D$. Its bottom becomes
totally real or CM, and successive steps are cyclic of prime
degree or trivial. In the CM case prepend the quadratic step
from the maximal totally real subfield. This proves
\eqref{eq:brauerrange}.

\subsection{CM factors and local induction}

Write $P_v$ for the product of the non-CM parameters at a place $v$
of $D$, using $P_v=\one$ when the list is empty. Initially suppose
that the positive degrees admit the partition in \textup{(i)} or
are absent. We express the completion as an integral
product of standard and Rankin--Selberg completions. We verify the
local factors and conductor powers separately.

For a CM curve with CM field $K_0$ the normalized plane is
induced from a unitary Hecke character $\psi$ of $K_0$ with
$\psi^c=\psi^{-1}$. In its symmetric power of degree $n$ each
pair of opposite nonzero weights gives the induction of
$\psi^{n-2a}$ for $0\le a<n/2$. For even $n$ there is also
the character $\epsilon_{K_0}^{\,n/2}$ of $\Q$. These identities
hold locally even at ramified primes, as in
\cite[proof of Theorem~11.17, pp.~976--977]{OA}.
Upon restriction to $D$ the induced plane either splits into two
characters or is induced from $DK_0$.

Take \eqref{eq:brauerrange} for the finite part, or ordinary
Brauer induction without a field restriction if $P_v=\one$
for the empty list. Multiply by the CM terms. More explicitly,
in a common relative Weil group for a finite Galois extension
containing the fields in use, one has
\begin{equation}\label{eq:mackey}
 \Ind_A^G\alpha\otimes\Ind_B^G\beta
   \simeq\bigoplus_{x\in A\backslash G/B}
     \Ind_{A\cap xBx^{-1}}^G
      \left((\alpha\,{}^x\!\beta)|_{A\cap xBx^{-1}}\right),
\end{equation}
where on the right the character is restricted before induction.
This follows by decomposing $G/A\times G/B$ into orbits and
reading the character on a fibre. See \cite[Lemmas~2.3 and
19.2]{Langlands}. Here all subgroups used contain the idèle class
group of the common extension. The operations on characters are
conjugation, multiplication and composition with a norm. The
resulting $\xi_\alpha$ are unitary Hecke characters with integral
circle weights, trivial on positive real scalars at infinity.
The new inducing fields $D_\alpha$ are obtained from the original
ones by adjoining imaginary quadratic fields, since the $K_0$
are normal over $\Q$. Thus the required cyclic towers persist.
This argument also works with repeated CM fields.

On restriction to a decomposition group and use of the projection
formula, the local parameter of \eqref{eq:fulltensor} satisfies
\begin{equation}\label{eq:localind}
 [V_{{\rm u},v}]
    =\sum_\alpha b_\alpha\sum_{u\mid v}
      [\Ind_{D_{\alpha,u}}^{D_v}
          (P_v|_{D_{\alpha,u}}\otimes\xi_{\alpha,u})]
\end{equation}
in the representation ring of local parameters. At finite places
this is the ring of semisimple representations of
$W_{D_v}\times\SL_2(\C)$ with the auxiliary $\SL_2$ retained.
We have relabelled the terms and coefficients after \eqref{eq:mackey}. The double
cosets here correspond to the places $u$ over $v$, as in
\cite[proof of Lemma~21.1]{Langlands}. The non-CM parameters
are used only locally in \eqref{eq:localind}.

We recall why this is an equality on local $L$-factors. At a
finite place write $k'/k$ for the local extension, $f$ for the
residue degree, $q$ for the residue cardinality of $k$ and $T$
for the parameter over $k'$. The auxiliary $\SL_2$ is contained
in the inducing group. Taking the monodromy kernel amounts to
taking invariants of its upper unipotent subgroup, in each copy
of the inducing space. Passing to the Weil--Deligne pair uses
the diagonal element with entries $|w|^{1/2},|w|^{-1/2}$ for a
Weil element $w$. This normalizes the unipotent subgroup and
restricts to the same convention over $k'$. Inertia has $f$
orbits on the cosets. Each orbit contributes one copy of
$(\ker N_T)^{I_{k'}}$, and geometric Frobenius cycles through the
copies with return map the Frobenius of $k'$. Thus
\[
 L_k(\Ind_{k'}^k T,s)=
 \det(1-q^{-fs}\Frob_{k'}\mid(\ker N_T)^{I_{k'}})^{-1}
                         = L_{k'}(T,s).
\]
At a complex place over a real place the induced circle weight
$a$ gives $\Gamma_{\C}(s+|a|/2)$, including
$\Gamma_{\R}(s)\Gamma_{\R}(s+1)=\Gamma_{\C}(s)$ for $a=0$.
These are the induction identities of \cite[pp.~209--211]{Langlands}
with the finite calculation allowing monodromy.

\subsection{Conductors under induction}\label{sub:condind}

For the uniform estimates below we keep track of the conductor
normalization. Over a number field $D$ the power in the completion
is $Q^{s/2}$ with
$Q=|\Delta_D|^{\dim V}\mathrm N_{D/\Q}\mathfrak f(V)$.
For the local fields $k'/k$ above one has
\begin{equation}\label{eq:indcond}
 a_k(\Ind_{k'}^k T)=(\dim T)a_k(\Ind_{k'}^k\one)+f a_{k'}(T),
\end{equation}
where $a$ denotes the local conductor exponent.
Here are details to include the ramified and special parameters.
For the Weil part of the Weil--Deligne pair choose a finite Galois
extension $\Omega/k$ containing $k'$ such that the inertia of
$\Omega$ acts trivially. Put $G=\Gal(\Omega/k)$, $J=\Gal(\Omega/k')$
and write $G_i,J_i=J\cap G_i$ for the lower ramification groups,
$i\ge0$. For a Weil representation $r$ of $k'$ of dimension $d$,
\[
  \dim(\Ind r)^{G_i}
     =[G:J]\frac{|J_i|}{|G_i|}\dim r^{J_i}.
\]
Indeed $G_i$ is normal in $G$, so all its orbits on the cosets
have the same size and give the same dimension of invariants.
In the lower numbering formula for the Artin conductor, subtract
$d$ times the formula for $\Ind\one$. The difference is
\[
   \sum_{i\ge0}\frac{[G:J]|J_i|}{|G_0|}
                 (d-\dim r^{J_i})= f a_{k'}(r)
\]
since $[G:J]|J_0|/|G_0|=f$. The correction for monodromy is
$\dim r^I-\dim(\ker N_T)^I$. Both dimensions acquire the factor
$f$ under induction by the inertia orbit calculation. This proves
\eqref{eq:indcond}. The conductor of the permutation representation
is the discriminant of the corresponding local algebra
\cite[\S3, (3-5)]{JR}. Multiplying over the places and using
the discriminant formula in a tower proves equality of the
conductor powers in \eqref{eq:localind}.

\subsection{Continuation and cancellation of poles}

\begin{proof}[Proof of Theorem~\ref{thm:fulltensor}]
For each term of \eqref{eq:localind}, first suppose the non-CM
list admits the partition into one or two nonempty groups.
Begin at the totally real bottom of the tower for $D_\alpha$.
Clozel, Newton and Thorne \cite[Theorem~1.1]{CNT} give the cuspidal
symmetric powers of every degree used here over that field, with
the restricted parameters at every place. The inputs over $\Q$
are regular algebraic and cuspidal without CM. For each singleton
take this symmetric power. For each pair use one of the following
transfers on the totally real field:
\[
 \begin{array}{ccl}
 (1,1)&\GL_2\times\GL_2\longrightarrow\GL_4
                &\text{\cite[Theorem~M]{Ram}, \cite[\S5.1]{Kim}},\\
 (2,1)&\GL_3\times\GL_2\longrightarrow\GL_6
                &\text{\cite[Theorem~A]{KS}} .
 \end{array}
\]
The outputs are isobaric sums of unitary cuspidal representations.
For the tensor parameter at every place in the first row we use
\cite[Propositions~5.1.2 and 5.1.5 and their proofs]{Kim}.
For the second row the local prescription precedes Theorem~A in
\cite{KS}.

Take strong base change up the tower on each group separately,
using \cite[Ch.~III, Theorems~4.2(c) and~5.1]{AC} and the local
compatibility in \cite[Theorem~2]{Sorensen}. For the precise
statement with all local parameters, including the special
representations, see also \cite[Theorem~2.6 and proof]{Anastassiades}.
We retain all isobaric summands. At each place the result has precisely the
restricted parameter of its group. Tensor one group by
$\xi_\alpha$ and take the Rankin--Selberg product of the two, or
the standard function for a single group. For the empty list
take just the Hecke function of $\xi_\alpha$ over $D_\alpha$.
The local parameter identification
\cite[Theorem~4.4]{Arthur} and the calculation following
\eqref{eq:localind} now give
\begin{equation}\label{eq:signed}
       \Lambda_D(V,s)=\prod_\alpha \Lambda_\alpha(s)^{b_\alpha}
\end{equation}
on $\Re s>1$, where $\Lambda_\alpha$ denotes the corresponding
completion, multiplied over all pairs of cuspidal summands.
At infinity the normalized elliptic parameters restrict trivially
to positive real scalars. Restriction of local parameters, tensor
products and direct summands preserve this property, as does twisting
by $\xi_\alpha$. Each cuspidal summand therefore has central
character trivial on positive real scalars. Thus the usual
meromorphic continuation and functional equations apply
\cite[\S\S3.1--3.2]{HT}. Dualizing the parameters commutes with
induction by summing the fibre pairings. This gives meromorphic
continuation and a functional equation relating the completion to
its dual with a constant root number of modulus one. This conclusion only uses meromorphy
of the factors, even for negative $b_\alpha$.

The triple $(2,2,2)$ follows by a second signed product. Write
$V_i$ for the corresponding unitary planes. Use the two groups
$\Sym^2 V_1\otimes V_3$ and $\Sym^2 V_2\otimes V_3$.
Since $V_3^{\otimes2}=\Sym^2 V_3\oplus\one$, their product has the
desired tensor and one extra term $\Sym^2 V_1\otimes\Sym^2 V_2$.
The two group construction works with this repeated $V_3$ because
it only uses the local parameters of the groups and meromorphic
Rankin--Selberg theory. Put the same CM and finite factors on
both terms. Division by the completion for $(2,2)$ gives
continuation and reflection for $(2,2,2)$, with the same local
identity at the bad places. This is the repeated curve calculation
of Section~\ref{sec:examples} applied to the entire completion.

Finally \eqref{eq:fulltensor} satisfies \eqref{eq:tensors} after
restriction to a field killing the finite action. Theorem
\ref{thm:subquotient} identifies the incomplete quotient with
a function of Proposition~\ref{prop:boundary}, through induction
of the complement of the invariants. By Lemma~\ref{lem:tempered}
all the completion factors required in the quotient are units on
$\Re s>0$. The dual has the same invariant dimension and gives the
dual compact representation. Corollary~\ref{cor:reflection} therefore
applies to \eqref{eq:wholequot}. A positive non-CM degree forces
$e=0$ by the corresponding independent $\SU(2)$ action. In the
pure CM case with distinct CM fields one can use
\eqref{eq:cm-invariant} with the quadratic characters restricted to
$\Gamma_D$. In case of repetitions one takes total weight zero for
each distinct circle before taking the finite invariants.

To restore $\Lambda_D(s)^e$, first apply the quotient result just
proved over $\Q$ with empty elliptic list and
$\rho=\Ind_{\Gamma_D}^{\Gamma_{\Q}}\one$. The invariant dimension
is one. Local induction identifies the quotient with $\Lambda_D(s)/\Lambda_{\Q}(s)$. The scalar result
at the end of Section~\ref{sec:arithmetic} now gives the critical
line for $\Lambda_D(s)$ and its simple poles at $0,1$. The quotient
\eqref{eq:wholequot} is a unit at both points. This proves all the
claims.
\end{proof}

\begin{remark}
Over $\Q$ the rule includes, up to permutation, all pairs of
positive degrees, the triples $(m,1,1)$, $(m,2,1)$ and $(2,2,2)$,
and the quadruples $(1,1,1,1)$, $(2,1,1,1)$ and $(2,2,1,1)$.
The degree list $(2,2,2,2)$ in Table~\ref{tab:middle} lies outside
this argument. For any finite twist of that list, the right
half-plane and boundary conclusions of
Theorem~\ref{thm:subquotient} still hold over every number field.
\end{remark}

\subsection{Whole cohomology of products}

The distinction between the quotient at the Tate point and the
location of all zeros can be made explicit for powers of curves.
Use $E_i,B_j$ as in \eqref{eq:fulltensor} and let
\begin{equation}\label{eq:directproduct}
            A=\prod_i E_i^{r_i}\times\prod_j B_j^{s_j}
\end{equation}
over $D$. Multiplicities are positive. Use the standard local
parameters of the cohomology and the shift $d/2$ for $H^d$.

\begin{corollary}\label{cor:allpowers}
Suppose the list $(r_i)$ is empty or satisfies the degree condition
in Theorem~\ref{thm:fulltensor}. Impose its condition on $D,\rho$
when the list is nonempty. In every degree $d$ the completed quotient
\[
 \frac{\Lambda_D(H^d(A)\otimes\rho,s)}
      {\Lambda_D(s)^{e(H^d(A)\otimes\rho)}}
\]
is entire with all zeros on $\Re s=1/2$.
In particular over any totally real or CM field this holds for
arbitrary powers of two independent non-CM curves and for the
product of three such curves taken twice, with any additional
CM factors and any finite order character.

There is also a version with descent. Suppose $D$ is reached from
a totally real field by a tower as in \eqref{eq:brauerrange},
and keep the same condition on $(r_i)$. Replace the non-CM part of \eqref{eq:directproduct} by an abelian
variety $A'/D$ geometrically isogenous to that part. The assertion
holds if, for some finite totally real or CM Galois extension
$F/\Q$, the joint action of $\Gamma_{DF}$ on $\rho$ and the
$\Hom^0_{\Qbar}(E_i,A')$ has abelian image.
\end{corollary}
\begin{proof}
For the product, use exterior powers of the direct sum of the
planes. A copy contributes $\one$, the plane, or its determinant,
which is $\one$ after normalization. On each curve split tensor
powers of the plane by Clebsch--Gordan. The non-CM degrees that
occur are bounded coordinatewise by $r_i$. Decreasing entries and
discarding zeros preserves the list of possibilities in
Theorem~\ref{thm:fulltensor}, including for $(2,2,2)$.
These decompositions hold for the complete local parameters, with
the auxiliary $\SL_2$ retained at finite places. Invariants add
under direct sums, so the assertion follows by multiplication.

In the descent case the evaluation isomorphism of
Lemma~\ref{lem:identification}, dualized, gives
\[
 H^1(A')\simeq\bigoplus_i H^1(E_i)\otimes
                     \Hom^0_{\Qbar}(E_i,A')^\vee .
\]
The Hom spaces carry the finite action on the geometric maps.
The isomorphism is induced by these maps, so it holds for the
Weil--Deligne parameters by choosing the coefficient prime away
from the place in question, and for the Hodge structures with
conjugation at infinity. Write $M_i=\Hom^0_{\Qbar}(E_i,A')^\vee$, of
dimension $r_i$. Each exterior power of $H^1(E_i)\otimes M_i$
decomposes under $\SL_2$ on the plane, with the finite group
acting on the multiplicities. All highest weights are at most
$r_i$ since the weight $+1$ subspace of the original tensor has
dimension $r_i$. Before normalization a term in exterior degree
$a$ has the form $\Sym^m H^1(E_i)\otimes(\det H^1(E_i))^k$
tensored with a finite multiplicity space, with $m+2k=a$ and
$m+k\le r_i$ by the two weight multiplicities.
Since $\det H^1(E_i)=\Q_\ell(-1)$, shifting by $a/2$ gives exactly
the normalized symmetric power. The same twists cancel when
computing invariants in even total degree.
The new finite representations, including their
tensor products with $\rho$, still have abelian image on
$\Gamma_{DF}$. The induction criterion above applies to each of
them, proving the result.
\end{proof}

For example, without CM factors or descent and with $\rho=\one$,
the exponents for \eqref{eq:directproduct} are given over every
$D$ by
\[
 \sum_{j\ge0}e_{2j}z^j
    =\prod_i\sum_{k=0}^{r_i}
    \left(\binom{r_i}{k}^{\!2}-
     \binom{r_i}{k-1}\binom{r_i}{k+1}\right)z^k .
\]
Indeed in degree $2k$ of one factor the two terms are the
multiplicities of weights zero and two. Their difference counts
trivial $\SU(2)$ summands. The expression specializes to
\eqref{eq:count} for $r_i=2$ and has no restriction on the list
for the computation of the pole at one.

\section{Angle intervals in Frobenius classes}\label{sec:intervals}

We prove Theorem~\ref{thm:boxes} in a form that allows short
intervals of primes, finite Galois conditions and additional CM
angles. An angular frequency $m$ of a non-CM curve costs a factor
$m+1$ in the degree of the $L$-function. For a split CM angle every
positive frequency can be realized in dimension two. We will use
different resolutions in these variables.

\subsection{A uniform estimate}

Take $r=1$ or $2$ non-CM elliptic curves $E_i/\Q$ and $b\ge0$
CM elliptic curves $B_j/\Q$, all pairwise geometrically
nonisogenous. Let $N$ be the product of their conductors and let
$F/\Q$ be finite Galois containing all the CM fields. Put
$\Sigma=\Gal(F/\Q)$, $D_F=|\Delta_F|^{1/[F:\Q]}$.
Let $C\subseteq\Sigma$ be a nonempty union of conjugacy classes
on which each CM sign $\epsilon_j$ is constant. Write
\begin{equation}\label{eq:classnorm}
 \one_C=\sum_{\rho\in\widehat\Sigma}c_\rho\chi_\rho,\qquad
 \delta=\frac{|C|}{|\Sigma|},\qquad
 A_C=\sum_\rho |c_\rho|\dim\rho .
\end{equation}
Here $\chi_\rho$ is the character of $\rho$. We have
$1\le A_C\le\sqrt{|C|}$ by evaluation on $C$, then Cauchy--Schwarz
and character orthogonality. Assume that every $\rho$ occurring
with $c_\rho\ne0$ satisfies \eqref{eq:brauerrange} over $\Q$.
For example $F$ can be abelian over a totally real or CM subfield
Galois over $\Q$, by Section~\ref{sec:completion}.

Specify intervals $I_i,J_j\subseteq[0,\pi]$ for the angles of
$E_i,B_j$, respectively, allowing open or closed endpoints. Set
\[
 \mu_C=\prod_{i=1}^r\mu(I_i)
       \prod_{\epsilon_j(C)=1}\frac{|J_j|}{\pi}
       \prod_{\epsilon_j(C)=-1}\one_{J_j}(\pi/2).
\]
Let $P_C(X,H)$ count the primes $p\nmid N\Delta_F$ in $(X,X+H]$
satisfying all these conditions and $\Frob_p\in C$.

\begin{theorem}\label{thm:short}
For $X\ge4$ and $1\le H\le X$, put
\[
       L=\log(2NXD_F),\qquad R=\frac{\delta H}{A_C\sqrt X\,L}.
\]
If $R\ge1$, then
\begin{equation}\label{eq:short}
 \left|P_C(X,H)-\delta\mu_C\int_X^{X+H}\frac{dt}{\log t}\right|
 \ll_b \frac{(1+\log R)^{r-1}}{\log X}
             \left(\delta H A_C\sqrt X\,L\right)^{1/2}.
\end{equation}
If $R<1$, the left hand side is $O_b(A_C\sqrt X\,L/\log X)$.
The constants depend only on the number of CM curves.
\end{theorem}

For $F=\Q(\zeta_q)$ and no CM curves take a singleton class
corresponding to $a\bmod q$, $(a,q)=1$. Then $\delta=1/\varphi(q)$,
$A_C=1$, $D_F\le q$ by the conductor-discriminant formula, and
the condition on primes is $p\equiv a\bmod q$. The only possible
prime dividing $q$ unramified in $F$ is $2$, outside our interval.
One can replace $D_F$ by $q$ throughout the estimate, as is also
clear from the proof. For general $F$, the condition on CM signs
can be imposed by splitting a class set into its separate sign
patterns when each resulting indicator satisfies condition~\eqref{eq:brauerrange}
on its constituents.

\subsection{A smooth estimate for one character}

An inert CM angle is exactly $\pi/2$. If any corresponding
interval excludes this value, both terms in \eqref{eq:short}
vanish. Otherwise omit the inert angles and index the split
CM curves by $1,\ldots,t_0$, where $t_0\le b$.
Write $u_m(\theta)=U_m(\cos\theta)$. For each irreducible $\rho$
with $c_\rho\ne0$ in \eqref{eq:classnorm} and nonnegative
degrees $m_i,h_j$ use
the following unitary parameters over $\Q$:
\begin{equation}\label{eq:frequency}
   \left(\bigotimes_{i=1}^r\Sym^{m_i}\phi_{E_i}\right)
   \otimes\left(\bigotimes_{\substack{1\le j\le t_0\\ h_j>0}}
                              \Ind_{K_j}^{\Q}\psi_j^{h_j}\right)
   \otimes\rho^\vee .
\end{equation}
Here $K_j$ is the CM field and $\psi_j$ the character used in
Section~\ref{sec:completion}. This notation specifies the local
parameters at each place. Put
\[
 d=(\dim\rho)\,2^{\#\{j:h_j>0\}}\prod_i(m_i+1),\quad
 M=2+\sum_i m_i+\sum_j h_j,\quad
 \delta_0=\one_{\{\boldsymbol m=\boldsymbol h=0,\ \rho=\one\}} .
\]
The trace $a(p^k)$ is the sum of the $k$th powers of the reciprocal
roots of the local factor. At a prime counted by the class
condition, $a(p)$ is $\chi_\rho(\Frob_p)$ times the product of
the $u_{m_i}(\theta_{i,p})$ and of $2\cos(h_j\theta_{B_j,p})$
for $h_j>0$. At other good primes an induced plane has trace zero
if its CM field is inert. We sum against $c_\rho$ before using
the cosine description on $C$.

Let $0<D\le X$ and let $W$ be real and smooth, supported in
$[X/2,3X]$ on a set of length $O(D)$, with
$\|W^{(j)}\|_\infty\ll_j D^{-j}$ for $0\le j\le2$.

\begin{lemma}\label{lem:smooth}
With the preceding notation,
\begin{equation}\label{eq:smoothtest}
 \left|\sum_{p\nmid N\Delta_F}a(p)W(p)
              -\delta_0\int_0^\infty W(t)\frac{dt}{\log t}\right|
       \ll\frac{d\sqrt X}{\log X}
             \log\!\left(2ND_F M X/D\right).
\end{equation}
The constant depends only on the constants in the conditions on $W$.
\end{lemma}
\begin{proof}
The proof of Theorem~\ref{thm:fulltensor} applies to
\eqref{eq:frequency}. Indeed each CM plane is the pair of extreme
weights in the corresponding symmetric power. It is a summand
also on $K$, with its two lines exchanged off the circle. Its
weights on that circle are nonzero, so independence of the
connected factors gives invariant dimension $\delta_0$.
The induction proof uses precisely these planes, and
\eqref{eq:brauerrange} is preserved by taking duals.
The completion, including the scalar case, has the form
\[
  \Lambda(s)=Q^{s/2}L_\infty(s)L(s),\qquad
  L_\infty(s)=\prod_{\nu=1}^d\Gamma_{\R}(s+\mu_\nu),
  \quad \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2).
\]
We claim
\begin{equation}\label{eq:conductors}
       \log Q\le d\log(N D_F^2),\qquad 0\le\mu_\nu\le M/2.
\end{equation}
At finite places use the conductor formula for a Weil--Deligne
pair $(r_0,M_0)$ with upper ramification groups:
\[
 a(r_0,M_0)=\operatorname{codim}(\ker M_0)^I+
            \int_0^\infty\operatorname{codim} r_0^{I^u}\,du.
\]
Each codimension for \eqref{eq:frequency} divided by $d$ is at
most one. It vanishes if all corresponding input codimensions
vanish. For the curves we may thus charge the sum of their
original codimensions, even on taking the CM summands. For
the finite representation we may charge twice the codimension
in the regular representation of $\Sigma$ divided by $|\Sigma|$:
whenever the inertia subgroup under consideration has nontrivial
image this fraction is at least $1/2$. Its conductor is
$|\Delta_F|$ by \cite[(3-5)]{JR}. This proves the first bound.
It also shows that $\sum_{p\mid\Delta_F}\log p\le2\log D_F$.
The second bound follows from weights $\pm1$ on the original
planes and $\Gamma_{\C}(s)=\Gamma_{\R}(s)\Gamma_{\R}(s+1)$.
Lemma~\ref{lem:tempered} gives $|a(p^k)|\le d$ even at bad primes.

By the completed quotient theorem and the scalar case,
$\Xi(s)=[s(s-1)]^{\delta_0}\Lambda(s)$ is entire, with all zeros
$\tfrac12+i\gamma$ on the critical line. It has order at most one.
Indeed by \eqref{eq:signed} and \cite[(3.8)]{HT} it is a quotient
of entire functions of order at most one, after including the
polynomials which clear the poles of individual factors. For such
an entire quotient $A/B$, cancel common zeros at the origin.
Jensen's formula bounds the circular mean of $\log^+|1/B|$ by
that of $\log^+|B|$ plus a constant. The subharmonic Poisson
bound on the disk of twice the radius then bounds the logarithm
of the maximum modulus of $A/B$ by $O_\ve(R_0^{1+\ve})$ on
$|s|\le R_0$, $R_0\ge1$, for every $\ve>0$. Only the order is
needed here, with no uniformity in this last constant.

Hadamard factorization gives, for $\sigma>0$,

\begin{equation}\label{eq:poissonzeros}
 \Re\frac{\Xi'}{\Xi}(\tfrac12+\sigma+it)
       =\sum_\gamma\frac{\sigma}{\sigma^2+(t-\gamma)^2}.
\end{equation}
Indeed factor $\Xi(\tfrac12+z)$ at $z=0$, removing its central
zero first. The exponential linear coefficient has real part zero
by $\Xi(s)=\epsilon\overline{\Xi(1-\bar s)}$, $|\epsilon|=1$.
All the noncentral convergence terms $1/(i\gamma)$ have real
part zero as well. The dual completion here is $\overline{\Lambda(\bar s)}$ since
the Weil parts are bounded and each auxiliary $\SL_2$ summand is
self-dual. This includes nonreal characters.

At $s=2+iT$, absolute convergence, \eqref{eq:conductors} and
Stirling's formula in \eqref{eq:poissonzeros} give
\[
   \#\{\gamma:|\gamma-T|\le1\}\ll d\log(2ND_F(M+|T|)).
\]
Set $\mathcal D(s)=-L'(s)/L(s)-\delta_0/(s-1)$. Then
\[
 \mathcal D(s)=\tfrac12\log Q+L_\infty'(s)/L_\infty(s)
                  +\delta_0/s-\Xi'(s)/\Xi(s).
\]
For $1/2<\beta\le3/2$ we obtain
\begin{equation}\label{eq:uniformband}
 \int_T^{T+1}|\Re\mathcal D(\beta+it)|\,dt
          \ll d\log(2ND_F(M+|T|)).
\end{equation}
In fact each nearby zero contributes at most $\pi$ to the
integral of \eqref{eq:poissonzeros}. Unit intervals at distance
$h\ge1$ contribute their zero counts times $O(h^{-2})$.

For $f\in C_c^\infty((0,\infty))$ Fourier inversion gives
\begin{align}
 &\sum_p\sum_{k\ge1}(\log p)a(p^k)p^{-k\beta} f(k\log p)
                 -\delta_0\int_0^\infty e^{(1-\beta)y}f(y)\,dy \nonumber\\
 &\hspace{20mm}=\frac1\pi\int_{\R}\Re\mathcal D(\beta+it)
                                          \widehat f(-t)\,dt .
 \label{eq:realinverse}
\end{align}
Here the sum is over primes and positive exponents. For $\beta>1$
use absolute convergence and the positive support of $f$, which
kills the reflected terms. The identity extends to real $\beta>1/2$:
replace $2\Re\mathcal D(\beta+it)$ by
$\mathcal D(\beta+it)+\overline{\mathcal D(\bar \beta+it)}$ for complex
$\beta$. This is holomorphic in $\beta$ and has at most polynomial growth
in $t$ locally uniformly on $\Re \beta>1/2$. To see the growth, subtract
the Hadamard logarithmic derivative at $2$ from its value at $s$.
The resulting series has terms
$(2-s)/((s-\rho)(2-\rho))$ for $\rho=\tfrac12+i\gamma$.
The zero count just proved bounds the terms with
$|\gamma|\le2|s|+2$ in total by a polynomial on each closed
vertical strip in this half-plane, and the rest converge by
comparison with $(1+|s|)/\gamma^2$. Thus the rapid decay of
$\widehat f$ justifies continuation. No uniform estimate for the
imaginary part near the critical line is required.

Take $\beta=1/2+1/\log X$ and $f(y)=e^{\beta y}W(e^y)/y$ on the positive
axis. The support has length $O(D/X)$, and two integrations by
parts give
\[
    |\widehat f(t)|\ll
       \frac{D}{\sqrt X\log X}(1+|t|D/X)^{-2}.
\]
Summing \eqref{eq:uniformband} against this bound proves
\eqref{eq:smoothtest} with all prime powers and weight $1/k$.
The contribution of $k\ge2$ is $O(d\sqrt X/\log X)$ by the
Chebyshev bound. Omitting the remaining primes dividing $N\Delta_F$
costs $O(d\log(2ND_F))$ by \eqref{eq:conductors} and its proof, absorbed in \eqref{eq:smoothtest}.
\end{proof}
\subsection{Approximation at different resolutions}

For a smooth even $2\pi$-periodic function $f$ the coefficients
in the basis $u_m$ are
\begin{equation}\label{eq:chebcoef}
 c_m(f)=\frac2\pi\int_0^\pi
           f(\theta)\sin\theta\sin((m+1)\theta)\,d\theta .
\end{equation}
These expansions converge absolutely and uniformly, since the
sine coefficients of $f\sin\theta$ decay rapidly and
$|u_m|\le m+1$. In particular $c_0(f)=\mu(f)$.

Let $f=\one_I$, extended evenly and periodically. Convolve on the
circle with a fixed nonnegative even smooth kernel of integral one
rescaled to radius $2^{-j-3}$, and call the result $F_j$, $j\ge0$.
Set $F_{-1}=0$ and $\Delta F_j=F_j-F_{j-1}$. There are nonnegative
smooth even periodic functions $B_j$ such that
\[
     |f-F_j|,\ |\Delta F_j|\le B_j,\qquad
     \mu(B_j)\ll 2^{-j}.
\]
Take $B_0=1$. For $j\ge1$ use a sum of fixed smooth bumps centered
at the endpoints and their reflections, equal to one within the
previous smoothing radius and supported within twice that radius.
This works also for coincident endpoints and at $0,\pi$.
For $U=\Delta F_j$ or $B_j$, the support has length $O(2^{-j})$
and the derivative of order $a$ is $O_a(2^{ja})$. By periodic
integration by parts in \eqref{eq:chebcoef}, for every $A\ge0$,
\begin{equation}\label{eq:localized}
       |c_m(U)|\ll_A 2^{-j}(1+(m+1)2^{-j})^{-A}.
\end{equation}
For a split CM angle use the expansion in $1$ and $2\cos(h\theta)$,
$h\ge1$, with coefficients
$\pi^{-1}\int_0^\pi U(\theta)\cos(h\theta)\,d\theta$, including
$h=0$. Integration by parts gives the same bound with $m+1$
replaced by $h$. The integral of a CM envelope against
$d\theta/\pi$ is again $O(2^{-j})$.

For the radial variable let $w=\one_{(X,X+H]}$ and $W_j$ its
convolution with a smooth nonnegative even kernel of mass one
and radius $H2^{-j-4}$. Set $W_{-1}=0$ and
$\Delta W_j=W_j-W_{j-1}$. Smooth envelopes at the two endpoints
give $|w-W_j|,|\Delta W_j|\le Q_j$, using a majorant of the
whole interval at $j=0$. Both $\Delta W_j$ and $Q_j$ satisfy
the conditions of Lemma~\ref{lem:smooth} with $D=H2^{-j}$.
A smooth majorant $W_*$ of $w$ can be taken with $D=H$.
All these functions are supported in $[X/2,3X]$.

Let $\mathcal P_C$ sum a test on primes and angles over
$p\nmid N\Delta_F$ with $\Frob_p\in C$, and let $\mathcal M_C$
integrate against the product of $\delta\,dt/\log t$ on $t>1$
and the indicated angular probability measures. Write
$\mathcal E_C=\mathcal P_C-\mathcal M_C$. Order the variables by
taking the $r$ non-CM angles first, then the $t_0$ split CM
angles, and the radial variable last. Write $n_0=r+t_0+1$.

Take one difference or envelope per variable with indices
$\boldsymbol j=(j_1,\ldots,j_{n_0})$, and denote their product by
$U_{\boldsymbol j}$. An angle factor can also be the constant one
at index zero, and $W_*$ is allowed at index zero. Put
$u=\sum_{i\le r}j_i$, $v=\sum_{i>r}j_i$. Then
\begin{align}
 |\mathcal E_C(U_{\boldsymbol j})|
     &\ll_b \frac{A_C\sqrt X}{\log X}\,2^u
                    \big(\log(2ND_F X/H)+u+v+1\big),
                   \label{eq:blocksum}\\
 |\mathcal M_C(U_{\boldsymbol j})|
     &\ll_b \frac{\delta H}{\log X}\,2^{-u-v}.
                   \label{eq:blockmass}
\end{align}
For \eqref{eq:blocksum} expand $\one_C$ and all the angular
functions. Use the induced traces in \eqref{eq:frequency} for
the split angles: the product with $\one_C$ agrees on every
prime, including outside $C$ where it vanishes. The main term in
Lemma~\ref{lem:smooth} comes from the trivial character and the
constant term in each angle. For a non-CM angle at index $j$,
\eqref{eq:localized} gives $\sum_m(m+1)|c_m|\ll2^j$.
For a CM angle the degree is at most two at every frequency, so
the sum of degree times absolute coefficient is $O(1)$.
In either case inserting the logarithm of the frequency plus
two costs an additional factor $O(j+1)$. This proves
\eqref{eq:blocksum}. The support lengths give \eqref{eq:blockmass}.

\begin{proof}[Proof of Theorem~\ref{thm:short}]
For $R\ge1$ choose $K\ge0$ with $2^K\le\sqrt R<2^{K+1}$,
and for $R<1$ take $K=0$. Write $f_i$ for the interval
indicators in the order above and $\Delta_{i,j},B_{i,j}$ for
the corresponding differences and envelopes. Use weights
$\lambda_i=2$ for $i\le r$ and $\lambda_i=1$ otherwise.
We use a weighted version of Smolyak's construction
\cite{Smolyak}, summing tensor products of successive differences.
Put
\[
   P_*=\prod_{i=1}^{n_0} f_i,\qquad
   S_K=\sum_{\sum_i\lambda_i j_i\le2K}
                       \prod_{i=1}^{n_0}\Delta_{i,j_i}.
\]
For a direct pointwise bound on the error, expand the indicators
in order. At coordinate $h$, for a prefix with
$\sum_{i<h}\lambda_i j_i\le2K$, telescope up to
\[
 J_h=\left\lfloor\frac{2K-\sum_{i<h}\lambda_i j_i}{\lambda_h}
                                                     \right\rfloor .
\]
The omitted part at this step has absolute value at most
\begin{equation}\label{eq:envelope}
     \left(\prod_{i<h}B_{i,j_i}\right)B_{h,J_h}
        \begin{cases}
                W_* & h<n_0,\\
                1 & h=n_0.
        \end{cases}
\end{equation}
Here we bounded unresolved angles by one. The retained terms after
the last step give $S_K$. Thus the sum $B_K^*$ of
\eqref{eq:envelope} over all steps and prefixes bounds $|P_*-S_K|$.
All its indices, padded with zeros, satisfy
$2K-1\le2u+v\le2K$.

All logarithmic factors in \eqref{eq:blocksum} are $O(L)$, since
$2^{2K}\le\max(1,R)\le X$. For given $u,v$ the number of index
vectors is at most $O_b((u+1)^{r-1}(v+1)^{t_0})$. The number of
possible stopping positions is bounded in terms of $b$. Consequently
\begin{align*}
 |\mathcal E_C(S_K)|+|\mathcal E_C(B_K^*)|
 &\ll_b \frac{A_C\sqrt X\,L}{\log X}
       (K+1)^{r-1}2^K,\\
 \mathcal M_C(B_K^*)
 &\ll_b \frac{\delta H}{\log X}(K+1)^{r-1}2^{-K}.
\end{align*}
Indeed in the first sum $\sum_{u\le K-v/2}2^u\ll 2^{K-v/2}$.
In the second there is at most one $u$ for each $v$ and
$2^{-u-v}\ll 2^{-K-v/2}$. Both estimates now use
$\sum_{v\ge0}(v+1)^{t_0}2^{-v/2}\ll_b1$. Finally positivity gives
\[
 |\mathcal E_C(P_*)|\le|\mathcal E_C(S_K)|+
             |\mathcal E_C(B_K^*)|+2\mathcal M_C(B_K^*).
\]
Substitution of $K$ proves the assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boxes}]
Take $r=2$, $b=0$, $F=\Q$ and $H=X$. For $R\ge1$ the error on
$(X,2X]$ is $O(X^{3/4}\sqrt{\log(2NX)})$ since $1+\log R\ll\log X$.
For $R<1$ this bound follows from the trivial estimate $O(X)$.
One can replace the integral by $\pi(2X)-\pi(X)$ at the same cost
by taking both angle intervals to be $[0,\pi]$ and restoring
$O(\min(X,\log(2N)))$ excluded primes. Sum over the dyadic intervals
ending at $x$ and bound the remaining bounded interval directly.
\end{proof}

We record also the dependence on the class condition for fixed
$F,C$ and curves. With $r=1$ the error up to $x$ is
$O(x^{3/4}/\sqrt{\log x})$, and with $r=2$ it is
$O(x^{3/4}\sqrt{\log x})$, uniformly over the angle intervals.
This follows by the same summation with main term
$\delta\mu_C\Li(x)$, where $\Li(x)=\int_2^x dt/\log t$.

\begin{corollary}\label{cor:pureCM}
For $r=0$ take \emph{any} finite Galois field $F$ containing
the CM fields and any nonempty conjugacy invariant $C$ of fixed
CM signs. Let $t_0$ be the number of split coordinates. With the
notation of Theorem~\ref{thm:short}, the error is
\[
 \ll_b\frac{A_C\sqrt X\,L}{\log X}
              (1+\log^+ R)^{t_0+1},\qquad
                    \log^+ R=\max(0,\log R).
\]
\end{corollary}
\begin{proof}
The empty non-CM list in Theorem~\ref{thm:fulltensor} allows
every finite representation. Hence Lemma~\ref{lem:smooth} and
\eqref{eq:blocksum}--\eqref{eq:blockmass} apply with $u=0$.
Use the same $K$. There are $O_b((K+1)^{t_0+1})$ terms with
$v\le2K$. Every stopping term now has $v=2K$, so their total
main mass is $O_b((K+1)^{t_0}\delta H2^{-2K}/\log X)$.
Since $\delta H2^{-2K}\le4A_C\sqrt X\,L$, this proves the claim.
\end{proof}

\subsection{A prime with two prescribed signs}

The smooth estimate also gives an application in which the
symmetric power degrees can vary. For the first powers compare the
conditional sign separation theorem of Bucur, Fit\'e and Kedlaya
\cite[Theorem~1.1]{BFK}. For two fixed positive powers see the
unconditional estimate and the conditional
$O_{u,v,\ve}(\log^{2+\ve}(4N))$ bound for opposite signs in
\cite[Theorem~2.7 and the following discussion]{KKM}.

\begin{corollary}\label{cor:signs}
Take $r=2$, $b=0$ and $F,C$ as in Theorem~\ref{thm:short}.
Let $u,v\ge1$, $\epsilon_1,\epsilon_2\in\{1,-1\}$, and put
$M_*=(u+1)(v+1)$. There is a prime $p\nmid N\Delta_F$ with
$\Frob_p\in C$ and
\[
 \epsilon_1 U_u(\cos\theta_{1,p})>\tfrac12,\qquad
 \epsilon_2 U_v(\cos\theta_{2,p})>\tfrac12,\qquad
 p\ll\left(\frac{A_C}{\delta} M_*\log(2ND_F M_*)\right)^2 .
\]
In particular for any $(a,q)=1$ the two signs can be prescribed
at a prime $p\equiv a\bmod q$ satisfying
$p\ll(\varphi(q)M_*\log(2NqM_*))^2$. The constants are absolute.
\end{corollary}
\begin{proof}
Choose $0\le G\le1$ smooth of compact support in $(0,\pi)$ and
equal to one on $[\pi/6,5\pi/6]$. Choose a nonnegative smooth
$2\pi$-periodic function $\psi\le1$ supported where $\sin t>1/2$
and positive at $\pi/2$. On $[0,\pi]$ put
\[
   f_{k,\epsilon}(\theta)
           =G(\theta)\psi\big(\epsilon(k+1)\theta\big)
\]
and extend evenly. Its support gives the required inequality for
$u_k$. Its $\mu$-integral is bounded below by an absolute positive
constant for $k\ge1$: for $k+1\ge3$ use the complete periods
inside the middle interval, and for $k=1$ use neighborhoods of
$\pi/4$ and $3\pi/4$ for the two signs. Moreover,
\[
 \sum_{m\ge0}(m+1)|c_m(f_{k,\epsilon})|
           \big(\log(m+2)\big)^a
          \ll(k+1)\big(\log(k+2)\big)^a,\qquad a=0,1 .
\]
Indeed expand $\psi$ in its Fourier series. Its $h$th frequency
leads in \eqref{eq:chebcoef} to the Fourier transform of
$G(\theta)\sin\theta$ at $\pm(m+1)-\epsilon h(k+1)$.
Rapid decay gives a bound
$O((1+|h|(k+1))\log^a(2+|h|(k+1)))$ for the weighted sum
before multiplication by the rapidly decreasing coefficient of
$\psi$.

Use the two tests with a nonzero fixed smooth weight $W(t/X)$
between zero and one supported in $1<t/X<2$. Expand $\one_C$ and
apply Lemma~\ref{lem:smooth} with $D=X$. The preceding coefficient
bounds give an error
\[
 \ll A_C M_*\sqrt X\log(2ND_FM_*)/\log X
\]
against a main term $\gg\delta X/\log X$. Take $X$ a sufficiently
large absolute multiple of the bound for $p$ in the corollary.
The weighted sum is positive. The specialization to a cyclotomic
field gives the assertion on progressions.
\end{proof}

\end{document}